%% file: chvatal-markov-polya.tex
\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{geometry}
\usepackage[section]{placeins}
\usepackage{float}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{framed}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,fit,backgrounds,calc}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true, linkcolor=blue!60!black, citecolor=blue!60!black, urlcolor=blue!60!black,
  pdfauthor={Adrien Portier},
  pdftitle={Chvatal's Problem for the Markov-Polya Distribution: Hypergeometric and Beta-Binomial Cases}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\PP}{\mathrm{P}}
\newcommand{\EE}{\mathrm{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Hyp}{\mathcal{H}}
\newcommand{\Bin}{\mathrm{Bin}}

\title{Chv\'atal's Problem for the Markov--P\'olya Distribution:\\
Hypergeometric and Beta-Binomial Cases}
\author{Adrien Portier\thanks{Email: \href{mailto:portier.adrien@outlook.com}{portier.adrien@outlook.com}.}}
\date{December 2026}

\newcommand{\oointerval}[2]{\mathopen{]}#1,#2\mathclose{[}}
\newcommand{\cointerval}[2]{\mathopen{[}#1,#2\mathclose{[}}
\newcommand{\ocinterval}[2]{\mathopen{]}#1,#2\mathclose{]}}

\newenvironment{mainresult}
  {%
   \MakeFramed{\advance\hsize-\width\FrameRestore}}
  {\endMakeFramed}
\begin{document}

\maketitle

\begin{abstract}
The Markov--P\'olya distribution $\mathrm{MP}(N,K,n,c)$ counts the marked balls in $n$ draws from an urn of $N$ balls, $K$ of them marked, when each drawn ball is returned together with $c$ balls of its kind. It is hypergeometric for $c=-1$, binomial for $c=0$ and beta-binomial for $c>0$, with mean $m=nK/N$. We study which admissible integer mean $m$ minimizes $\PP(X\le\EE[X])$. Set $\rho=nc/N$ and $m_\rho=n(2+\rho)/3$. We prove that, as $m$ increases, this probability strictly decreases and then strictly increases. For $n\ge3$ and $\rho<1$ (with $2n\le N$ when $c=-1$, which is no restriction by symmetry), every minimizer lies within one admissible step of $m_\rho$, and $m_\rho$ is the unique minimizer whenever it is admissible. For $c>0$ and $\rho\ge1$, the unique minimizer is $n-1$ as soon as $n\ge2$. For sampling without replacement at a fixed fraction $n/N<1/2$, we also give the exact minimizer when $\gcd(N,n)$ is large. The binomial case is due to Janson, to Barabesi, Pratelli, and Rigo, and to Sun.

The proofs rest on an identity for the difference of two consecutive probabilities and on an analytic proof of unimodality for all parameters. The localization for every $n$ is completed by certificates checked in exact arithmetic, which cover all sample sizes with finitely many inequalities.
\end{abstract}



\section{Introduction}\label{sec:intro}

\subsection{Chv\'atal's problem}\label{subsec:binomial}

For $m \in \{0,1,\dots,n\}$ let $Y_m \sim \Bin(n,m/n)$, so that $\EE[Y_m] = m$. Chv\'atal asked (see~\cite{Janson2021}) which integer mean $m$ minimizes $\PP(Y_m \le \EE[Y_m])$ for fixed $n$.

\begin{theorem}[Janson~\cite{Janson2021}; Barabesi, Pratelli, and Rigo~\cite{BPR2023}; Sun~\cite{Sun2021}]\label{thm:binomial-known}
Let $n \ge 2$ and let $m^\star(n) = \lfloor 2n/3 + 1/2 \rfloor$ be the integer nearest to $2n/3$. The sequence $m \mapsto \PP(Y_m \le m)$ is strictly decreasing on $\{0,\dots,m^\star(n)\}$ and strictly increasing on $\{m^\star(n),\dots,n\}$. In particular,
\begin{equation}\label{eq:chvatal-binom}
\min_{0 \le m \le n} \PP\big(Y_m \le \EE[Y_m]\big) \ \text{is attained only at}\ m = m^\star(n).
\end{equation}
\end{theorem}

Janson~\cite{Janson2021} proved~\eqref{eq:chvatal-binom} for all sufficiently large $n$ by means of Esseen's Edgeworth expansion for lattice distributions. Barabesi, Pratelli, and Rigo~\cite{BPR2023} proved it for all $n \ge 2$ by reducing the comparison of consecutive terms to an integral inequality, and Sun~\cite{Sun2021} independently proved the strict unimodality for all $n \ge 2$.

\subsection{Motivation}\label{subsec:motivation}

Lower bounds on $\PP(X\ge\EE[X])$ or $\PP(X>\EE[X])$ for binomial counts enter several areas. In learning theory, the bound $\PP(X\ge\EE[X])>\frac14$ appears in relative deviation and generalization bounds for unbounded losses, which motivated the proofs of Greenberg and Mohri~\cite{GM2014} and of Pelekis and Ramon~\cite{PR2016}; Doerr~\cite{Doerr2018} gives an elementary proof and discusses applications to randomized and evolutionary algorithms. For sampling without replacement, $\PP(X\ge\EE[X])$ appears as an extreme case in the Manickam--Mikl\'os--Singhi conjecture on nonnegative sums, motivating the lower bounds of Ai and Pelekis~\cite{AP2026} (see also~\cite{AKKP2026}).

Chv\'atal's problem asks for the extremal parameter rather than a constant bound. When the mean $m=\EE[X_m]$ is restricted to admissible integers, identifying the minimizer of $m\mapsto\PP(X_m\le m)$ reduces the sharp value of
\[
\min_{m}\PP\big(X_m\le\EE[X_m]\big)
=1-\max_{m}\PP\big(X_m>\EE[X_m]\big)
\]
to evaluating one or two explicit terms. This paper extends that reduction from independent draws ($c=0$) to draws without replacement ($c=-1$) and to the beta-binomial distribution ($c>0$).

\subsection{The Markov--P\'olya family}\label{subsec:mp}

The binomial, hypergeometric, and beta-binomial distributions form the Markov--P\'olya (or P\'olya--Eggenberger) family~\cite{JKK2005}. Consider an urn containing $N\ge1$ balls, of which $K\in\{0,\dots,N\}$ are marked. A ball is drawn uniformly $n\ge1$ times and returned after each draw together with $c$ further balls of the same kind (so $c=-1$ means sampling without replacement). The number $X$ of marked balls drawn has distribution $\mathrm{MP}(N,K,n,c)$,
\[
\PP(X = x) = \binom{n}{x}\frac{K^{(x,c)}\,(N-K)^{(n-x,c)}}{N^{(n,c)}},
\qquad y^{(r,c)} \triangleq y(y+c)\cdots\big(y+(r-1)c\big),
\]
with mean $\EE[X] = nK/N$. The three branches are:
\begin{itemize}
\item $c=0$ (with replacement): $X\sim\Bin(n,K/N)$, settled by Theorem~\ref{thm:binomial-known};
\item $c=-1$ (without replacement): $X\sim\Hyp(N,K,n)$, the hypergeometric distribution;
\item $c>0$ (P\'olya urn): $X\sim\mathrm{BB}(n; K/c, (N-K)/c)$, the beta-binomial distribution.
\end{itemize}
A small example shows how the urn matters. Draw $n=4$ balls from an urn of $N=8$ balls, of which $K$ are marked. The mean $K/2$ is an integer for $K=0,2,4,6,8$, that is, for $m=0,1,2,3,4$. The probabilities $\PP(X_m\le m)$ are
\[
\begin{array}{l@{\qquad}ccccc}
 & m=0 & m=1 & m=2 & m=3 & m=4\\[2pt]
\text{without replacement} & 1 & \frac{11}{14} & \frac{53}{70} & \frac{11}{14} & 1\\[4pt]
\text{with replacement} & 1 & \frac{189}{256} & \frac{176}{256} & \frac{175}{256} & 1
\end{array}
\]
For instance, $\frac{53}{70}=\frac{1+16+36}{70}$ counts the samples with at most two of the four marked balls. The minimum is at $m=2$ without replacement and at $m=3$ with replacement.

Chv\'atal's problem extends to the whole family: for fixed $(N,n,c)$, minimize $\PP(X \le \EE[X])$ over the values of $K$ for which the mean $m = nK/N$ is an integer. This paper treats the two branches $c=-1$ and $c>0$ (see Remark~\ref{rem:other-c} for other negative values of $c$).

We parametrize the problem by the mean. The parameter
\[
\rho \triangleq \frac{nc}{N}
\]
compares the number $nc$ of balls added over the whole sample with the size of the urn: $\rho = -n/N$ for $c = -1$, $\rho = 0$ for $c = 0$, $\rho > 0$ for $c > 0$. For $c = -1$ the exchange of sampled and non-sampled items preserves the problem (Proposition~\ref{prop:symmetry}), so we may assume $2n \le N$, i.e.\ $\rho \in \cointerval{-\frac12}{0}$. The \emph{admissible means} are the integers $m = nK/N$ with $K \in \{0,\dots,N\}$; for $c = -1$ these are the multiples of $a \triangleq n/\gcd(N,n)$, and for $c \ge 0$ we let $K\in[0,N]$ be real, so that every $m \in \{0,\dots,n\}$ is admissible. For $c>0$ we speak of \emph{weak reinforcement} when $\rho<1$ and of \emph{strong reinforcement} when $\rho\ge1$. For $c>0$ this is the natural parametrization of the beta-binomial distribution: $\mathrm{MP}(N,K,n,c) = \mathrm{BB}(n; m/\rho, (n-m)/\rho)$ is defined for every real $K$, and the problem is to minimize over the integer means $m$ of $\mathrm{BB}(n;m/\rho,(n-m)/\rho)$. If one insists on an integer number $K$ of marked balls, the admissible means are the multiples of $a$ for every $c$; Remark~\ref{rem:integer-K} gives the answer in that case. Let $X_m$ denote the variable with mean $m$, and call the distance between consecutive admissible means the \emph{step}: $a$ for $c = -1$ and $1$ for $c \ge 0$.

In all three cases the minimizer is expected near
\[
m_\rho \triangleq \frac{n(2+\rho)}{3},
\]
which equals $2n/3$ for the binomial distribution, $n(2N-n)/(3N)$, i.e.\ $K = (2N-n)/3$, for sampling without replacement, and approaches $n$ as $\rho \to 1$. It is the minimizer of the leading term of an Edgeworth expansion (Section~\ref{subsec:heuristic}); this heuristic is not used in the proofs.

\subsection{Main result}\label{subsec:main}

\begin{mainresult}
\begin{theorem}[Chv\'atal's problem in the Markov--P\'olya family]\label{thm:main}
Let $c = -1$ with $1 \le n$ and $2n \le N$, or $c \ge 0$ and $n \ge 1$. Set $\rho = nc/N$, $m_\rho = n(2+\rho)/3$, and let $h \triangleq a = n/\gcd(N,n)$ if $c=-1$ and $h \triangleq 1$ if $c \ge 0$ be the step between consecutive admissible means.
\begin{enumerate}
\item[\textup{(i)}] \emph{Unimodality.} As $m$ ranges over the admissible means in increasing order, $\PP(X_m \le m)$ strictly decreases and then strictly increases; there are at most two minimizers, and two minimizers are consecutive admissible means.
\item[\textup{(ii)}] \emph{Localization for $\rho < 1$.} If $n \ge 3$ and $\rho < 1$, every minimizer $m^\star$ satisfies $|m^\star - m_\rho| < h$. If $m_\rho$ is admissible, it is the unique minimizer.
\item[\textup{(iii)}] \emph{Exact minimizers in closed regimes.}
\begin{itemize}
\item \emph{Binomial distribution ($c=0$, $n\ge2$):} the unique minimizer is $m^\star = \lfloor 2n/3 + \frac12\rfloor$ (Theorem~\ref{thm:binomial-known}).
\item \emph{Hypergeometric symmetric case ($c=-1$, $N=2n$, $n\ge2$):} if $n$ is even, the unique minimizer is $m^\star = n/2$; if $n$ is odd, the minimizers are $(n-1)/2$ and $(n+1)/2$, with equality.
\item \emph{Beta-binomial distribution with $\rho \ge 1$ ($c>0$, $n\ge2$):} $\PP(X_m \le m)$ strictly decreases on $\{0,\dots,n-1\}$, and $m^\star = n-1$ is the unique minimizer.
\end{itemize}
\end{enumerate}
\end{theorem}
\end{mainresult}

If $n=1$, or if $c=-1$ and $\gcd(N,n)=1$, the only admissible means are $0$ and $n$. Both probabilities are then equal to $1$, and part~(i) states that these two means are the minimizers. Part~(ii) leaves at most two consecutive admissible means. For $\rho\ge1$ one has $m_\rho\ge n$, whereas the minimizer is $n-1$. Figure~\ref{fig:overview} illustrates the statement for $n=30$, together with four cases $2n>N$ covered by Corollary~\ref{cor:hyp}.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig_overview.pdf}
\caption{Overview of Chv\'atal's problem for the Markov--P\'olya family with $n = 30$. Left: exact unimodal profiles $m \mapsto \PP(X_m \le m)$, including the degenerate endpoints $m=0,n$, where $\PP=1$; the minimizers (circled) range from $m=12$ ($N=4n/3$, $\rho=-3/4$) to $m=n-1$ ($\rho \ge 1$). Right: minimizer proportion $m^\star/n$ as a function of $\rho = nc/N$. For $-\frac12\le\rho<0$, $N$ is taken to be a multiple of $n$, so that the admissible step is $a = 1$. For $\rho<-\frac12$, the points are $N=36,40,45,50$, with steps $a=5,3,2,3$, and the vertical bars show the interval $(m_\rho\pm a)/n$ of Corollary~\ref{cor:hyp}. The minimizers follow the target $(2+\rho)/3$ for $\rho < 1$ and equal $(n-1)/n$ for $\rho \ge 1$.}
\label{fig:overview}
\end{figure}

Table~\ref{tab:mp} summarizes the known and proved results for each branch of the Markov--P\'olya family.

\begin{table}[H]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{>{\raggedright\arraybackslash}p{2.25cm} >{\raggedright\arraybackslash}p{2.45cm} >{\raggedright\arraybackslash}p{4.3cm} >{\raggedright\arraybackslash}p{5.3cm}}
\toprule
Regime & Distribution & Minimizer $m^\star$ & Status \\
\midrule
\multicolumn{4}{l}{\textbf{Known case: sampling with replacement ($c=0$)}} \\
$c=0$ ($\rho=0$) & $\Bin(n,K/N)$ & $m^\star=\lfloor 2n/3+\frac12\rfloor$, the integer nearest to $2n/3$. & Proved~\cite{Janson2021,BPR2023,Sun2021}. \\
\midrule
\multicolumn{4}{l}{\textbf{This paper: sampling without replacement ($c=-1$)}} \\
$c=-1$, $N=2n$ ($\rho=-\frac12$) & $\Hyp(2n,K,n)$ & $m^\star=n/2$ if $n$ is even; $(n-1)/2$ and $(n+1)/2$ if $n$ is odd. & Proved, without computer (Theorem~\ref{thm:sym}). \\
$c=-1$, $2n\le N$ ($-\frac12\le\rho<0$) & $\Hyp(N,K,n)$ & Within one step $a$ of $m_\rho=n(2N-n)/(3N)$, and $m^\star=m_\rho$ if admissible. & Proved (Theorem~\ref{thm:main}(i),(ii)); computer-assisted. Choice between the two neighbors: proved for fixed $n/N$ and large $\gcd(N,n)$ (Theorem~\ref{thm:exact-min}), open in general. \\
\midrule
\multicolumn{4}{l}{\textbf{This paper: beta-binomial distribution ($c>0$)}} \\
$c>0$, $0<\rho<1$ & $\mathrm{BB}(n; \frac{m}{\rho}, \frac{n-m}{\rho})$ & Within $1$ of $m_\rho=n(2+\rho)/3$, and $m^\star=m_\rho$ if integer. & Proved (Theorem~\ref{thm:main}(i),(ii)); computer-assisted (Section~\ref{sec:weak}). Choice between the two neighbors: open. \\
$c>0$, $\rho\ge1$ & $\mathrm{BB}(n; \frac{m}{\rho}, \frac{n-m}{\rho})$ & $m^\star=n-1$ (unique). & Proved, without computer (Theorem~\ref{thm:main}(iii)). \\
\bottomrule
\end{tabular}
\caption{The minimizer in Chv\'atal's problem for the Markov--P\'olya family $\mathrm{MP}(N,K,n,c)$, with $\rho=nc/N$, $m_\rho = n(2+\rho)/3$, $a = n/\gcd(N,n)$, and $n\ge3$.}
\label{tab:mp}
\end{table}

For $c = -1$, part~(ii) of Theorem~\ref{thm:main} shows that at most two admissible values of $K$, those adjacent to $(2N-n)/3$, can be optimal; the optimal proportion $K^\star/N$ differs from $(2 - n/N)/3$ by less than $1/\gcd(N,n)$, and $(2-n/N)/3$ decreases from the binomial value $2/3$ ($N \to \infty$) to $1/2$ ($N = 2n$). Because the target $K=(2N-n)/3$ and the step $d = N/\gcd(N,n)$ are invariant under the symmetry $(N,K,n)\mapsto(N,N-K,N-n)$ of Proposition~\ref{prop:symmetry}, the assumption $2n\le N$ can be dropped when restating the result in the original variable $K$.

\begin{corollary}[Hypergeometric localization in $K$]\label{cor:hyp}
Let $X_K \sim \Hyp(N,K,n)$ with $\min(n,N-n) \ge 3$, and let $d = N/\gcd(N,n)$; the admissible values of $K$ are the multiples of $d$. Every minimizer $K^\star$ of $K \mapsto \PP(X_K \le \EE[X_K])$ over admissible $K$ satisfies $|K^\star - (2N-n)/3| < d$, and $(2N-n)/3$ is the unique minimizer if it is admissible.
\end{corollary}

When $(2N-n)/3$ is not admissible, two values of $K$ remain. The next theorem decides between them when the sampling fraction $n/N$ is fixed and the sample is large. The case $n/N=1/2$ is settled for every $n$ by Theorem~\ref{thm:main}\textup{(iii)}.

\begin{mainresult}
\begin{theorem}[Exact minimizer at a fixed sampling fraction]\label{thm:exact-min}
Let $a/d<1/2$ be a fraction in lowest terms. There exists $g_1(a,d)$ such that, for all $g\ge g_1(a,d)$, with $N=gd$ and $n=ga$, the minimizer of $K\mapsto\PP(X_K\le\EE[X_K])$ over the admissible values of $K$ is unique and equals
\[
K^\star=d\left\lfloor\frac{2N-n}{3d}+\frac12-\frac{N-2n}{15a(N-n)}\right\rfloor .
\]
\end{theorem}
\end{mainresult}

The proof is in Section~\ref{sec:exact-min}. The threshold $g_1(a,d)$ is not explicit.

\begin{remark}[Other negative values of $c$]\label{rem:other-c}
For real $c=-s<0$, the mass function of $\mathrm{MP}(N,K,n,-s)$ is the hypergeometric formula with $N/s$ and $K/s$ in place of $N$ and $K$. It can take negative values, but it is a probability distribution for instance when $s$ is an integer dividing $K$ and $N$, or when $1/s$ is an integer. Whenever it is one, the identity $\PP(X_m\le m)=Q_m^{(n,\theta)}$ of Proposition~\ref{prop:subseq} holds with $\theta=N/(ns)-1$, because for fixed $n$ and $m$ both sides are rational functions of $N/s$ that agree at infinitely many integers. For $n\ge3$ and $N\ge2ns$, Proposition~\ref{prop:main-polya} and the argument of Proposition~\ref{prop:K} then give the localization around $m_\rho$, with the step of the admissible means.
\end{remark}

\begin{remark}[An integer number of marked balls]\label{rem:integer-K}
For $c\ge0$ and $g=\gcd(N,n)\ge2$, if $K$ is restricted to integers, the admissible means are the multiples of $a$, and the sequence is a subsequence of the sequence over all integer means. By Theorem~\ref{thm:main}\textup{(i)} and the argument of Proposition~\ref{prop:K}, for $c>0$ and $0<\rho<1$ every minimizer over the multiples of $a$ lies within $a$ of $m_\rho$, and for $\rho\ge1$ the minimizer is $n-a$. For $c=0$ the minimizers over the multiples of $a$ are among the two multiples of $a$ adjacent to $\lfloor 2n/3+\frac12\rfloor$, by Theorem~\ref{thm:binomial-known}.
\end{remark}

\subsection{One representation for the whole family}\label{subsec:polya-intro}

All regimes are treated within a common framework. For $n \ge 1$, real $\theta > 0$, $\alpha \in \{0,1\}$ and $k \in \{0,\dots,n\}$, consider $\PP(\mathrm{BB}(n; k\theta, (n-k)\theta + \alpha) \le k)$, that is, for $\alpha = 1$ and $\alpha = 0$ respectively,
\begin{equation}\label{eq:Q-intro}
Q_k^{(n,\theta)} \triangleq \PP\Big(\mathrm{BB}\big(n;\, k\theta,\, (n-k)\theta + 1\big) \le k\Big)
= \PP\Big(\mathrm{Beta}\big(k\theta,\,(n-k)\theta+1\big) \le \mathrm{Beta}(k+1,\,n-k)\Big)
\end{equation}
\begin{equation}\label{eq:R-intro}
R_k^{(n,\theta)} \triangleq \PP\Big(\mathrm{BB}\big(n;\, k\theta,\, (n-k)\theta\big) \le k\Big)
= \PP\Big(\mathrm{Beta}\big(k\theta,\,(n-k)\theta\big) \le \mathrm{Beta}(k+1,\,n-k)\Big)
\end{equation}
with independent beta variables and $Q_0 = Q_n = R_0 = R_n = 1$. The three branches are recovered as follows:
\begin{itemize}
\item \emph{Sampling without replacement} ($\alpha = 1$, $\theta = (N-n)/n = -1 - 1/\rho \ge 1$): $\PP(X_m \le m) = Q_m^{(n,\theta)}$ for every admissible $m$ (Proposition~\ref{prop:subseq}). The hypergeometric sequence is the subsequence of $(Q_k)$ along multiples of $a$.
\item \emph{Binomial sampling} ($\theta \to \infty$): $Q_k^{(n,\theta)} \to \PP(\Bin(n,k/n) \le k)$.
\item \emph{Beta-binomial distribution} ($\alpha = 0$, $\theta = N/(nc) = 1/\rho$): $\PP(X_m \le m) = R_m^{(n,\theta)}$ for every $m$.
\end{itemize}
The shift $\alpha = 1$ arises from the beta representation of the hypergeometric distribution (Lemma~\ref{lem:beta}); in~\eqref{eq:Q-intro} the mean of the beta-binomial variable is $nk\theta/(n\theta+1) < k$, so $Q_k$ is not itself a probability of not exceeding the mean. In terms of $k$, the target $m_\rho$ reads
\[
\kappa \triangleq \frac{n(1+2\theta)}{3(1+\theta)} \quad (\alpha = 1),
\qquad
\tilde\kappa \triangleq \frac{n(2\theta+1)}{3\theta} \quad (\alpha = 0).
\]
For $\alpha = 1$ the family is an interpolating tool defined for every real $\theta > 0$, of which the hypergeometric sequence is the subsequence along multiples of $a$. Its behavior for $\theta<1$ is different and is described in Section~\ref{sec:other}.

\begin{proposition}[The interpolating family]\label{prop:main-polya}
Let $n \ge 1$ and $\theta > 0$.
\begin{enumerate}
\item[\textup{(i)}] The sequence $k \mapsto Q_k^{(n,\theta)}$ strictly decreases and then strictly increases on $\{0,\dots,n\}$; it has at most two minimizers, and two minimizers are consecutive integers.
\item[\textup{(ii)}] If $n \ge 3$ and $\theta \ge 1$, every minimizer $k^\star$ satisfies $|k^\star - \kappa| < 1$.
\item[\textup{(iii)}] If $n \ge 3$, $\theta \ge 1$ and $\kappa \in \mathbb{Z}$, then $\kappa$ is the unique minimizer.
\end{enumerate}
\end{proposition}

\subsection{Method and status of the proof}\label{subsec:how}

Figure~\ref{fig:structure} shows how the results of the paper depend on each other.

\begin{figure}[htbp]
\centering
\resizebox{\textwidth}{!}{\input{figures/proof_structure.tex}}
\caption{Structure of the proofs. An arrow from $A$ to $B$ indicates that $A$ is used to prove $B$, and $g=\gcd(N,n)$. The dashed box is the question that remains open. The case $N=2n$ also has a direct proof (Theorem~\ref{thm:sym}).}
\label{fig:structure}
\end{figure}

The proof proceeds in four steps, applied to both values of $\alpha$.
\begin{enumerate}
\item \emph{Cell identity} (Section~\ref{sec:polya}). For both families, $Q_{k+1} - Q_k = D_k(1 - J_k)$ and $R_{k+1} - R_k = \widetilde{D}_k(1 - \widetilde{J}_k)$, with $D_k, \widetilde{D}_k > 0$ and $J_k, \widetilde{J}_k$ explicit expectations of products of gamma variables (Lemma~\ref{lem:cell}); as $\theta \to \infty$, $J_k$ reduces to the integral of~\cite{BPR2023}.
\item \emph{Unimodality} (Section~\ref{sec:unimodal}). A decomposition of the gamma variables shows that $k \mapsto J_k$ and $k \mapsto \widetilde{J}_k$ are strictly decreasing (for $\widetilde{J}_k$: by a product formula when $\theta$ is an integer, and by a Bernstein representation of the fractional part of the exponent otherwise), and that $\widetilde{J}_k > 1$ for $k \le n-2$ when $\theta \le 1$. This gives Theorem~\ref{thm:main}(i), Proposition~\ref{prop:main-polya}(i), and the $\rho \ge 1$ case of Theorem~\ref{thm:main}(iii).
\item \emph{Reduction to two signs} (Section~\ref{sec:large-n}). By unimodality it suffices to decide the signs of $J_k-1$ or $\widetilde J_k-1$ at the two indices immediately outside the candidate set. The expansion of Section~\ref{subsec:large-Q} gives these signs for large $n$, with a margin of order $1/n^2$.
\item \emph{All sample sizes.} For $\alpha=1$, the two signs are certified by two multivariate polynomial inequalities for $n\ge201$ (Section~\ref{sec:explicit}) and by univariate polynomial inequalities for $3\le n\le200$ (Appendix~\ref{app:small-n}). For $\alpha=0$, Section~\ref{sec:weak} keeps the factor $1-\rho$ in an exact discrete formula, and a single interval certificate gives the two signs for all sample sizes.
\end{enumerate}

\paragraph{Why finitely many inequalities cover all $n$.}
The certificates use reciprocal variables. For $c=-1$ and $n\ge201$ these are $u=201/n\in(0,1]$ and $\lambda=1/\theta\in(0,1]$. For $0<\rho<1$ and $k,k'\ge52$ they are $1/k$, $1/k'$ and $k'/k$. The parameters then range over a compact box, whose boundary $u=0$ (resp.\ $1/k'=0$) is the limit $n\to\infty$, and the truncated series are controlled by tail bounds uniform in $n$. The remaining values of $n$, $k$ and $k'$ are finite in number. No floating-point number enters a conclusion. For $c=-1$ the signs are read on Bernstein coefficients computed in exact rational arithmetic. For $0<\rho<1$ they are read on intervals with endpoints in $2^{-40}\mathbb{Z}$, rounded outward in integer arithmetic. Appendix~\ref{app:cert} describes the certificates, their checkers and the independent verifications.

\paragraph{Organization.}
Section~\ref{sec:distributions} contains the notation, the heuristic derivation of $m_\rho$ and the direct proof for $N=2n$. Sections~\ref{sec:polya}--\ref{sec:weak} prove Theorem~\ref{thm:main}. Section~\ref{sec:finer} proves Theorem~\ref{thm:exact-min} and studies the interpolating family for $\theta<1$. Section~\ref{sec:asymptotics} lists open questions. Appendix~\ref{app:analytic} gives proofs without computer of three special cases of Theorem~\ref{thm:main}: large $n$ and integer $1/\rho$ for beta-binomial distributions, and $n\mid N$ for sampling without replacement.

\subsection{Related results}\label{subsec:known}

Lower bounds for the probability that a binomial variable exceeds its mean were obtained before Theorem~\ref{thm:binomial-known}~\cite{GM2014,PR2016,Doerr2018}. Motivated by Chv\'atal's problem, several authors have determined $\inf \PP(X \le \EE[X])$, or $\inf \PP(X \le t\,\EE[X])$ for fixed $t > 0$, over the parameters of classical families (Table~\ref{tab:known}). For continuous distributions, and for distributions on $\mathbb{N}$ indexed by a real parameter, the mean is not constrained to be an integer and the infimum is in general approached but not attained; the problem studied here keeps Chv\'atal's discrete constraint. For the hypergeometric distribution, lower bounds on $\PP(X \ge \EE[X])$ are given in~\cite{AP2026}, and lower bounds on $\PP(X > \EE[X])$ under parameter restrictions in~\cite{AKKP2026}. To our knowledge, minimizing $\PP(X \le \EE[X])$ over admissible integer means has not been studied previously for either the hypergeometric or the beta-binomial distribution (P\'olya urns; see~\cite{JKK2005}). Compared with~\cite{BPR2023}, whose integral criterion corresponds to the limit $\theta\to\infty$ of our cell identity, we extend that criterion to the whole Markov--P\'olya family, prove unimodality analytically for every real $\theta>0$ (in the binomial limit this yields only weak unimodality, the strict version being due to~\cite{Sun2021}), and establish localization for $c=-1$ and $c>0$. Unlike the binomial case, the localization for finite $n$ relies on exact computer certificates.

\begin{table}[H]
\centering
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{>{\raggedright\arraybackslash}p{3.3cm} >{\raggedright\arraybackslash}p{8.4cm} >{\raggedright\arraybackslash}p{2.6cm}}
\toprule
Distribution & Result on $\PP(X \le \EE[X])$ & References \\
\midrule
Poisson & Infimum $1/e$, not attained. & \cite{LXH2023} \\
Geometric & Infimum $1/2$, not attained. & \cite{LXH2023} \\
Pascal, negative binomial & Infimum $(r/(r+1))^r$ for the Pascal distribution with $r$ successes, conjectured in~\cite{LXH2023} and proved there for $r = 2,3$; general case in~\cite{GTH2024}. & \cite{LXH2023,GTH2024} \\
Gamma & Infimum over shape and scale equal to $1/2$. & \cite{SHS2024} \\
Weibull, Pareto & For $t = 1$ and the Weibull distribution, infimum $1 - e^{-e^{-\gamma}}$ ($\gamma$ Euler's constant). & \cite{LHZ2023}$^\dagger$ \\
$F$ & Infimum of $\PP(X \le t\,\EE[X])$ for every $t > 0$. & \cite{ZLH2024}$^\dagger$ \\
Inverse Gaussian, log-normal, Gumbel, logistic & Infimum of $\PP(X \le t\,\EE[X])$. & \cite{HLZZ2023}$^\dagger$ \\
Laplace, Student & Infimum of $\PP(X \le \EE[X])$ equal to $1/2$. & \cite{HHHL2026}$^\dagger$ \\
\bottomrule
\end{tabular}
\caption{Chv\'atal-type results for other distributions in the literature; for the three branches of the Markov--P\'olya family ($c=-1, 0, >0$), see Table~\ref{tab:mp}. $^\dagger$Preprint.}
\label{tab:known}
\end{table}

For the hypergeometric distribution, Ai, Karagiannis, Ku\v{z}elka and Pelekis~\cite{AKKP2026} prove that if $H\sim\Hyp(N,K,n)$ satisfies $Kn/N\ge\log(4/3)$ and $(N-K)(N-n)/N\ge\log(4/3)$, then $\PP(H>\EE[H])\ge\frac14$ when $\EE[H]$ is not an integer and $\PP(H>\EE[H])\ge\frac16$ when $\EE[H]$ is an integer, both bounds being best possible. Their result bounds the \emph{minimum} of $\PP(X>\EE[X])$, whereas localization concerns its \emph{maximum}, since $\PP(X>\EE[X])=1-\PP(X\le\EE[X])$. Unimodality connects the two questions: on the admissible means, the minimum of $\PP(X>\EE[X])$ is attained at one of the two extreme means.

\begin{corollary}[The smallest probability of exceeding the mean]\label{cor:min-exceed}
Under the hypotheses of Theorem~\ref{thm:main}, let $m_1<m_2<\dots<m_r$ be the admissible means in $\oointerval{0}{n}$, with $r\ge1$. Then
\[
\min_{1\le i\le r}\PP\big(X_{m_i}>m_i\big)=\min\big\{\PP\big(X_{m_1}>m_1\big),\ \PP\big(X_{m_r}>m_r\big)\big\},
\]
and when $r\ge3$ the minimum is not attained at any $m_i$ with $1<i<r$. For $c=-1$ the extreme means are $m_1=a$ and $m_r=n-a$, that is $K=N/\gcd(N,n)$ and $K=N-N/\gcd(N,n)$; for $c\ge0$ they are $1$ and $n-1$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:main}\textup{(i)}, the sequence $i\mapsto\PP(X_{m_i}\le m_i)$ strictly decreases and then strictly increases, so $i\mapsto\PP(X_{m_i}>m_i)$ strictly increases and then strictly decreases. Its minimum is therefore attained at $i=1$ or $i=r$, and only there when $r\ge3$.
\end{proof}

Corollary~\ref{cor:min-exceed} gives no new numerical lower bound; it reduces the minimum over all integer means to two explicit boundary values, to which bounds such as those of~\cite{AKKP2026} can be applied.

\section{Notation and Symmetry Reduction}\label{sec:distributions}

\subsection{Notation}\label{subsec:notation}

We use the following notation.
\begin{itemize}
\item $N \ge 2$ (population size), $n \in \{1,\dots,N-1\}$ (sample size), $K \in \{0,\dots,N\}$ (number of marked items, or successes, in the population); $f \triangleq n/N$ and $p \triangleq K/N$.
\item $g \triangleq \gcd(N,n)$, $d \triangleq N/g$, $a \triangleq n/g$, $b \triangleq d - a$, so that $N = gd$, $n = ga$, $\gcd(a,d) = 1$.
\item Admissible values: $\EE[\Hyp(N,K,n)] = nK/N$ is an integer if and only if $K = jd$ with $j \in \{0,\dots,g\}$, and then the expectation is $m = ja$. We write
\begin{equation}\label{eq:q-intro}
q_j = q_j(N,n) \triangleq \PP\big(\Hyp(N,jd,n) \le ja\big), \qquad j \in \{0,1,\dots,g\},
\end{equation}
for the probability that the hypergeometric variable with $K = jd$ is at most its expectation; see also~\eqref{eq:q-def}.
\item $j^\star$ denotes a global minimizer of $j \mapsto q_j(N,n)$, and $K^\star \triangleq j^\star d$, $m^\star \triangleq j^\star a$ the corresponding number of marked items and expectation.
\item The predicted location of the minimizer, measured in admissible steps, is
\begin{equation}\label{eq:tau}
\tau \triangleq \frac{2N-n}{3d} = \frac{g(2d-a)}{3d},
\end{equation}
so that Theorem~\ref{thm:main}\textup{(ii)} states $|j^\star - \tau| < 1$, with $j^\star = \tau$ unique when $\tau \in \mathbb{Z}$.
\item $\theta \triangleq b/a = (N-n)/n = (1-f)/f$, $\Theta \triangleq \theta + 1$, and $\kappa \triangleq a\tau = n(1+2\theta)/(3(1+\theta))$.
\item The distributions $\Hyp(N,K,n)$, $\Bin(n,p)$ and $\mathrm{Beta}(\alpha,\beta)$ are hypergeometric, binomial and beta. The beta-binomial mass is
\[
\PP(\mathrm{BB}(n;\alpha,\beta)=x)
=\binom{n}{x}\frac{(\alpha)_x(\beta)_{n-x}}{(\alpha+\beta)_n}.
\]
The gamma distribution $\mathrm{Gamma}(c)$ has shape $c>0$ and unit scale, with $\mathrm{Gamma}(0)\triangleq\delta_0$. Write $\mathrm{Dir}$ for the Dirichlet distribution and $\mathrm{Uniform}[0,1]$ for the uniform distribution.
\item $(x)_r \triangleq x(x+1)\cdots(x+r-1)$ is the rising factorial, $H_m \triangleq \sum_{j=1}^m 1/j$ ($H_0 \triangleq 0$) is the harmonic number, $\psi \triangleq \Gamma'/\Gamma$ is the digamma function, $\binom{r}{s} \triangleq 0$ if $s < 0$ or $s > r$, and $\Phi$, $\phi$ are the standard normal distribution function and density.
\end{itemize}

\subsection{The hypergeometric distribution}

Let $N \ge 2$, $n \in \{1,\dots,N-1\}$, and $K \in \{0,\dots,N\}$ be integers. A random variable $X \sim \Hyp(N,K,n)$ represents the number of successes in $n$ draws without replacement from a population of size $N$ containing $K$ successes. Its probability mass function is
\begin{equation}\label{eq:hypergeom-pmf}
\PP(X = k) = \frac{\binom{K}{k}\binom{N-K}{n-k}}{\binom{N}{n}},
\qquad \max(0, n+K-N) \le k \le \min(n,K).
\end{equation}
Its first three cumulants are (the third for $N\ge3$)
\begin{align}
\EE[X] &= \frac{nK}{N} = np, \label{eq:mean} \\
\Var(X) &= n p (1-p) \frac{N-n}{N-1} = n p (1-p)(1-f)\frac{N}{N-1}, \label{eq:var} \\
\EE\big[(X-\EE[X])^3\big] &= n p (1-p)(1-2p)\frac{(N-n)(N-2n)}{(N-1)(N-2)}. \label{eq:mu3}
\end{align}

\subsection{Symmetry and arithmetic reduction}

The sequence of interest is
\begin{equation}\label{eq:q-def}
q_j(N,n) \triangleq \PP\!\left(\Hyp(N, jd, n) \le ja\right)
= \frac{1}{\binom{N}{n}} \sum_{k=0}^{ja} \binom{jd}{k}\binom{N-jd}{n-k},
\qquad j \in \{0,1,\dots,g\}.
\end{equation}
We have $q_0(N,n) = q_g(N,n) = 1$, and $q_j(N,n) < 1$ for every interior index $1 \le j \le g-1$ (since $ja < n$ and $(g-j)d > 0$ give a positive probability to $k = ja+1$ whenever $ja+1 \le \min(n,jd)$).

\begin{proposition}[Symmetry reduction]\label{prop:symmetry}
For any $N \ge 2$, $n \in \{1,\dots,N-1\}$, and $K \in \{0,\dots,N\}$,
\[
\PP\!\left(\Hyp(N,K,n) \le \frac{nK}{N}\right)
= \PP\!\left(\Hyp(N,N-K,N-n) \le \frac{(N-n)(N-K)}{N}\right).
\]
In particular, we may assume without loss of generality that $2n \le N$, i.e., $f = n/N \le 1/2$.
\end{proposition}

\begin{proof}
Let $X \sim \Hyp(N,K,n)$ count the successes in a sample of size $n$ drawn without replacement from $N$ items containing $K$ successes. Define $Y \triangleq (N-K) - (n-X) = N - n - K + X$, which counts the failures among the $N-n$ undrawn items. Hence $Y \sim \Hyp(N, N-K, N-n)$ with mean $\EE[Y] = N - n - K + \EE[X]$, so the events $\{Y \le \EE[Y]\}$ and $\{X \le \EE[X]\}$ are identical.
\end{proof}

When $N = 2n$ ($f = 1/2$), we have $g = n$, $d = 2$, and $a = 1$, and Proposition~\ref{prop:symmetry} yields the exact reflection symmetry
\begin{equation}\label{eq:sym-half}
q_{n-j}(2n,n) = q_j(2n,n) \qquad \text{for all } j \in \{0,1,\dots,n\}.
\end{equation}

\subsection{\texorpdfstring{Heuristic derivation of $m_\rho = n(2+\rho)/3$}{Heuristic derivation of the target}}\label{subsec:heuristic}

The following computation is heuristic and is not used in any proof; it motivates the target $m_\rho = n(2+\rho)/3$ of Theorem~\ref{thm:main}.

For large $N$ with $f = n/N \in \ocinterval{0}{1/2}$ and $p = K/N \in \oointerval{0}{1}$ bounded away from $0$ and $1$, let $\sigma = \sqrt{\Var(X)}$ and $\gamma_1 = \EE[(X-\EE[X])^3]/\sigma^3$. From~\eqref{eq:var}--\eqref{eq:mu3},
\[
\sigma \sim \sqrt{n p(1-p)(1-f)},
\qquad
\gamma_1 \sim \frac{(1-2p)(1-2f)}{\sqrt{n p(1-p)(1-f)}}.
\]
Since $m = \EE[X]$ is an integer, applying a continuity correction of $1/2$ together with the first-order Edgeworth term for $\PP(X \le m)$ suggests
\begin{align}
\PP(X \le m)
&\approx \Phi\!\left(\frac{1}{2\sigma}\right) + \frac{\gamma_1}{6}\phi(0) \notag \\
&\approx \frac{1}{2} + \frac{1}{\sqrt{2\pi n}}
\left[\frac{1}{2\sqrt{p(1-p)(1-f)}} + \frac{(1-2p)(1-2f)}{6\sqrt{p(1-p)(1-f)}}\right]
= \frac{1}{2} + \frac{g_f(p)}{\sqrt{2\pi n}}, \label{eq:edgeworth}
\end{align}
where
\begin{equation}\label{eq:gf}
g_f(p) \triangleq \frac{(2-f) - (1-2f)p}{3\sqrt{p(1-p)(1-f)}}, \qquad p \in \oointerval{0}{1}.
\end{equation}
Differentiating~\eqref{eq:gf} gives
\[
g_f'(p) = \frac{3p - (2-f)}{6\sqrt{1-f}\,\big(p(1-p)\big)^{3/2}}.
\]
The unique minimizer of $g_f$ on $\oointerval{0}{1}$ is therefore
\begin{equation}\label{eq:pstar}
p^\star(f) = \frac{2-f}{3} \qquad \Longleftrightarrow \qquad K^\star(N,n) \approx \frac{2N-n}{3}.
\end{equation}

The same computation applies to the whole Markov--P\'olya family. For $X \sim \mathrm{MP}(N,K,n,c)$ and $p = K/N$,
\[
\Var(X) = np(1-p)\,\frac{N+nc}{N+c},
\qquad
\EE\big[(X-\EE[X])^3\big] = np(1-p)(1-2p)\,\frac{(N+nc)(N+2nc)}{(N+c)(N+2c)},
\]
and minimizing $\big(3 + r(1-2p)\big)/\sqrt{p(1-p)}$, with $r \triangleq (N+2nc)/(N+2c)$, gives $p^\star = (3+r)/6$. As $n \to \infty$ with $\rho = nc/N$ fixed, $r \to 1 + 2\rho$ and $p^\star \to (2+\rho)/3$, which gives $m_\rho = n(2+\rho)/3$; for $c = -1$ it gives $(2-n/N)/3$, and for $c = 0$ it gives $2/3$.

\subsection{\texorpdfstring{An exact difference identity and the case $N = 2n$}{An exact difference identity and the case N = 2n}}\label{subsec:exact-diff}

Before introducing the general beta-binomial framework, we record a short direct proof of Theorem~\ref{thm:main} in the symmetric hypergeometric case $N = 2n$, independent of Sections~\ref{sec:polya}--\ref{sec:weak}. The following elementary lemma is the discrete analogue of the derivative formula $\frac{d}{dp}\PP(\Bin(n,p) \le m) = -n\binom{n-1}{m}p^m(1-p)^{n-m-1}$ used in the binomial setting.

\begin{lemma}[Exact finite-difference identity]\label{lem:diff}
Let $N \ge 2$, $n \in \{1,\dots,N-1\}$, $g = \gcd(N,n)$, $d = N/g$, and $a = n/g$. For every $j \in \{0,1,\dots,g-1\}$,
\begin{equation}\label{eq:exact-diff}
\begin{aligned}
\binom{N}{n}\Big(q_{j+1}(N,n) - q_j(N,n)\Big)
&= \sum_{s=1}^{a} \binom{(j+1)d}{ja+s}\binom{N-(j+1)d}{n-ja-s}\\
&\quad - \sum_{r=0}^{d-1} \binom{jd+r}{ja}\binom{N-jd-r-1}{n-ja-1}.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
For any integers $0 \le K \le N-1$ and $0 \le m \le n-1$, applying Pascal's identity to $\binom{K+1}{k}$ and $\binom{N-K}{n-k}$ yields
\begin{align*}
&\sum_{k=0}^{m}\binom{K+1}{k}\binom{N-K-1}{n-k} - \sum_{k=0}^{m}\binom{K}{k}\binom{N-K}{n-k} \\
&\qquad = \sum_{k=0}^{m}\left[\binom{K}{k} + \binom{K}{k-1}\right]\binom{N-K-1}{n-k}
- \sum_{k=0}^{m}\binom{K}{k}\left[\binom{N-K-1}{n-k} + \binom{N-K-1}{n-k-1}\right] \\
&\qquad = \sum_{k=1}^{m}\binom{K}{k-1}\binom{N-K-1}{n-k}
- \sum_{k=0}^{m}\binom{K}{k}\binom{N-K-1}{n-k-1}
= -\binom{K}{m}\binom{N-K-1}{n-m-1},
\end{align*}
since re-indexing the first sum by $i = k - 1$ cancels all terms with $0 \le k \le m - 1$ in the second sum (for $m = 0$, the first sum is empty and only the $k = 0$ term remains).

Fix $j \in \{0,\dots,g-1\}$ and set $m \triangleq ja \le n - a \le n - 1$. Summing the identity above over $K = jd + r$ for $r = 0,1,\dots,d-1$ telescopes to
\[
\sum_{k=0}^{ja}\binom{(j+1)d}{k}\binom{N-(j+1)d}{n-k}
- \sum_{k=0}^{ja}\binom{jd}{k}\binom{N-jd}{n-k}
= -\sum_{r=0}^{d-1}\binom{jd+r}{ja}\binom{N-jd-r-1}{n-ja-1}.
\]
Adding the remaining $a$ terms $k = ja+1,\dots,(j+1)a$ to the first sum produces $\binom{N}{n}(q_{j+1}(N,n) - q_j(N,n))$ and gives~\eqref{eq:exact-diff}.
\end{proof}

Specializing Lemma~\ref{lem:diff} to $N = 2n$ immediately yields a complete proof of the symmetric case.

\begin{theorem}[Symmetric case $N = 2n$]\label{thm:sym}
For every integer $n \ge 2$ and every $j \in \{0,1,\dots,n-1\}$,
\begin{equation}\label{eq:sym-diff}
\binom{2n}{n}\Big(q_{j+1}(2n,n) - q_j(2n,n)\Big)
= \binom{2j}{j}\binom{2n-2j-2}{n-j-1} \cdot \frac{2j + 1 - n}{(j+1)(n-j)}.
\end{equation}
Consequently, for every $j \in \{0,1,\dots,n\}$:
\begin{itemize}
\item if $n$ is even,
\[
\PP\!\left(\Hyp(2n,2j,n) \le j\right)
\ge \PP\!\left(\Hyp(2n,n,n) \le \frac{n}{2}\right),
\]
with strict inequality for all $j \neq n/2$;
\item if $n$ is odd,
\[
\PP\!\left(\Hyp(2n,2j,n) \le j\right)
\ge \PP\!\left(\Hyp(2n,n-1,n) \le \frac{n-1}{2}\right)
= \PP\!\left(\Hyp(2n,n+1,n) \le \frac{n+1}{2}\right),
\]
with strict inequality for all $j \notin \{(n-1)/2, (n+1)/2\}$.
\end{itemize}
\end{theorem}

\begin{proof}
For $N = 2n$, we have $g = n$, $d = 2$, and $a = 1$. Identity~\eqref{eq:exact-diff} becomes
\begin{align*}
\binom{2n}{n}\Big(q_{j+1}(2n,n) - q_j(2n,n)\Big)
&= \binom{2j+2}{j+1}\binom{2n-2j-2}{n-j-1} \\
&\quad - \binom{2j}{j}\binom{2n-2j-1}{n-j-1}
- \binom{2j+1}{j}\binom{2n-2j-2}{n-j-1}.
\end{align*}
Using $\binom{2j+2}{j+1} = 2\binom{2j+1}{j}$, the first and third terms combine into $\binom{2j+1}{j}\binom{2n-2j-2}{n-j-1}$. Applying $\binom{2j+1}{j} = \frac{2j+1}{j+1}\binom{2j}{j}$ and $\binom{2n-2j-1}{n-j-1} = \frac{2n-2j-1}{n-j}\binom{2n-2j-2}{n-j-1}$, we obtain
\[
\binom{2n}{n}\Big(q_{j+1}(2n,n) - q_j(2n,n)\Big)
= \binom{2j}{j}\binom{2n-2j-2}{n-j-1}\left(\frac{2j+1}{j+1} - \frac{2n-2j-1}{n-j}\right).
\]
Since $\frac{2j+1}{j+1} - \frac{2n-2j-1}{n-j} = \left(2 - \frac{1}{j+1}\right) - \left(2 - \frac{1}{n-j}\right) = \frac{2j+1-n}{(j+1)(n-j)}$, identity~\eqref{eq:sym-diff} follows.

Because $\binom{2j}{j}\binom{2n-2j-2}{n-j-1} > 0$ and $(j+1)(n-j) > 0$ for all $0 \le j \le n-1$, the sign of $q_{j+1}(2n,n) - q_j(2n,n)$ equals the sign of $2j + 1 - n$. If $n$ is even, the sequence strictly decreases on $\{0,\dots,n/2\}$ and strictly increases on $\{n/2,\dots,n\}$. If $n$ is odd, it strictly decreases on $\{0,\dots,(n-1)/2\}$, satisfies $q_{(n-1)/2}(2n,n) = q_{(n+1)/2}(2n,n)$ (for $j = (n-1)/2$), and strictly increases on $\{(n+1)/2,\dots,n\}$.
\end{proof}

\section{The Common Representation}\label{sec:polya}

This section establishes the structure shared by all regimes: the beta representation, which places the hypergeometric sequences inside the family~\eqref{eq:Q-intro}, the cell identity for both families~\eqref{eq:Q-intro} and~\eqref{eq:R-intro}, and the decomposition of the gamma variables used in Section~\ref{sec:unimodal}. The distributional notation is that of Section~\ref{subsec:notation}.

\subsection{A beta representation and the interpolating family}

\begin{lemma}[Beta representation]\label{lem:beta}
For integers $0 \le k < n < N$ and $k < K \le N - n + k$,
\[
\PP\big(\Hyp(N,K,n) \le k\big) = \PP(V \le U),
\]
where $U \sim \mathrm{Beta}(k+1, n-k)$ and $V \sim \mathrm{Beta}(K-k, N-K-n+k+1)$ are independent.
\end{lemma}

\begin{proof}
Throw $n$ red and $N-n$ blue independent uniform points in $[0,1]$. The set of the $K$ leftmost points is a uniformly random $K$-subset, so the number of red points among them has distribution $\Hyp(N,K,n)$. Let $U$ be the position of the $(k+1)$-st red point and $V$ that of the $(K-k)$-th blue point. Then $\Hyp \le k$ if and only if at least $K-k$ blue points lie to the left of $U$, i.e., if and only if $V < U$. The distributions of $U$ and $V$ are those of order statistics of independent uniform samples, and $U$, $V$ are independent.
\end{proof}

For $n \ge 1$ and real $\theta > 0$ define
\begin{equation}\label{eq:Q-def}
\begin{aligned}
Q_k = Q_k^{(n,\theta)} &\triangleq \PP\Big(\mathrm{Beta}\big(k\theta,(n-k)\theta+1\big) \le \mathrm{Beta}(k+1,n-k)\Big)\\
&= \PP\Big(\mathrm{BB}\big(n;k\theta,(n-k)\theta+1\big) \le k\Big),
\end{aligned}
\end{equation}
for $0 \le k \le n$, with $Q_0 = Q_n = 1$ (the two beta variables are independent; the second expression follows by conditioning on the first beta variable).

\begin{proposition}[Subsequence property]\label{prop:subseq}
Let $\theta = b/a = (N-n)/n$. Then $q_j(N,n) = Q^{(n,\theta)}_{ja}$ for every $j \in \{0,1,\dots,g\}$. Moreover, $2n \le N$ if and only if $\theta \ge 1$, and $Q_k^{(n,\theta)} \to \PP(\Bin(n,k/n) \le k)$ as $\theta \to \infty$.
\end{proposition}

\begin{proof}
For $1 \le j \le g-1$ apply Lemma~\ref{lem:beta} with $K = jd$ and $k = ja$: then $K - k = jb = ja\theta$ and $N - K - n + k + 1 = (g-j)b + 1 = (n-ja)\theta + 1$. The cases $j \in \{0,g\}$ are trivial. As $\theta \to \infty$, $\mathrm{Beta}(k\theta,(n-k)\theta+1) \to k/n$ in probability, and $\PP(\mathrm{Beta}(k+1,n-k) \ge k/n) = \PP(\Bin(n,k/n) \le k)$.
\end{proof}

Thus unimodality of $k \mapsto Q_k^{(n,\theta)}$ for real $\theta$ implies unimodality of $j \mapsto q_j(N,n)$, for every $a$.

\subsection{The cell identity}

The following identity is the analogue, for the family~\eqref{eq:Q-def}, of the integral criterion used by Barabesi, Pratelli, and Rigo~\cite{BPR2023} in the binomial case. We state it at the same time for the family~\eqref{eq:R-intro} of the branch $c > 0$. For $\alpha \in \{0,1\}$, $n \ge 1$, real $\theta > 0$ and $k \in \{0,\dots,n\}$ put
\[
Q_k^{(n,\theta,\alpha)} \triangleq \PP\Big(\mathrm{BB}\big(n;k\theta,(n-k)\theta+\alpha\big) \le k\Big) = \PP\Big(\mathrm{Beta}\big(k\theta,(n-k)\theta+\alpha\big) \le \mathrm{Beta}(k+1,n-k)\Big),
\]
with $Q_0^{(n,\theta,\alpha)} = Q_n^{(n,\theta,\alpha)} = 1$, so that $Q_k^{(n,\theta,1)} = Q_k$ and $Q_k^{(n,\theta,0)} = R_k^{(n,\theta)}$.

Fix $\alpha \in \{0,1\}$ and $0 \le k \le n-1$, and put $k' \triangleq n-1-k$. Let $Y_1 \sim \mathrm{Gamma}(k\theta)$, $Y_2 \sim \mathrm{Gamma}(\theta)$, $Y_3 \sim \mathrm{Gamma}(k'\theta+\alpha)$ be independent, $S \triangleq Y_1 + Y_2 + Y_3$, $V_L \triangleq Y_1/S \sim \mathrm{Beta}(k\theta,(k'+1)\theta+\alpha)$ and $V_R \triangleq (Y_1+Y_2)/S \sim \mathrm{Beta}((k+1)\theta,k'\theta+\alpha)$; when $\alpha = 0$ and $k' = 0$, $Y_3 = 0$ and $V_R \equiv 1$. Let $U_{(1)} < \dots < U_{(n)}$ be the order statistics of $n$ independent uniform variables, independent of the $Y_i$, with $U_{(n+1)} \triangleq 1$, and let $\beta_k(x) \triangleq n\binom{n-1}{k}x^k(1-x)^{k'}$ be the density of $U_{(k+1)}$.

\begin{lemma}[Cell identity]\label{lem:cell}
For every $\alpha \in \{0,1\}$, real $\theta > 0$ and $0 \le k \le n-1$,
\[
Q_{k+1}^{(n,\theta,\alpha)} - Q_k^{(n,\theta,\alpha)} = D_k^{(\alpha)}\,\big(1 - J_k^{(\alpha)}\big),
\qquad
D_k^{(\alpha)} \triangleq \binom{n}{k+1}\frac{((k+1)\theta)_{k+1}\,(k'\theta+\alpha)_{k'}}{(n\theta+\alpha)_n} > 0,
\]
\[
J_k^{(\alpha)} \triangleq \frac{\EE\big[(A + \xi Z)^k\,(C_\alpha + (1-\xi)Z)^{k'}\big]}{\EE\big[(A+Z)^k\big]\,\EE\big[C_\alpha^{k'}\big]},
\]
where $A \sim \mathrm{Gamma}(k\theta)$, $Z \sim \mathrm{Gamma}(\theta+1)$, $C_\alpha \sim \mathrm{Gamma}(k'\theta+\alpha)$ (with $C_0 \triangleq 0$ if $k' = 0$) and $\xi \sim \mathrm{Uniform}[0,1]$ are independent. We write $D_k \triangleq D_k^{(1)}$, $J_k \triangleq J_k^{(1)}$, $C \triangleq C_1$, $\widetilde{D}_k \triangleq D_k^{(0)}$ and $\widetilde{J}_k \triangleq J_k^{(0)}$. When $k'\theta + \alpha > 0$, $D_k^{(\alpha)} = \binom{n}{k+1}\,\frac{B((k+1)(\theta+1),\,k'(\theta+1)+\alpha)}{B((k+1)\theta,\,k'\theta+\alpha)}$.
\end{lemma}

\begin{proof}
Since $Q_{k+1}^{(n,\theta,\alpha)} = \PP(V_R \le U_{(k+2)})$, $Q_k^{(n,\theta,\alpha)} = \PP(V_L \le U_{(k+1)})$ and $V_L \le V_R$,
\[
Q_{k+1}^{(n,\theta,\alpha)} - Q_k^{(n,\theta,\alpha)} = \PP\big(U_{(k+1)} < V_R \le U_{(k+2)}\big) - \PP\big(V_L \le U_{(k+1)} < V_R\big).
\]
\emph{The case $\alpha = 0$, $k = n-1$.} Then $V_R \equiv 1$, so the first term is $1 = \widetilde{D}_{n-1}$, and $V_L = B \triangleq Y_1/(Y_1+Y_2) \sim \mathrm{Beta}((n-1)\theta,\theta)$, so the second term is $\EE[1 - B^n] = \EE\big[(1-B)\int_0^1 n(B + \xi(1-B))^{n-1}\,d\xi\big]$. Size-biasing $(Y_1,Y_2)/(Y_1+Y_2)$ by $1 - B$, whose mean is $1/n$, replaces $Y_2$ by $Z$; since $A + Z$ is independent of $A/(A+Z)$, the second term equals $\EE[(A+\xi Z)^{n-1}]/\EE[(A+Z)^{n-1}] = \widetilde{J}_{n-1}$.

\emph{The case $k'\theta + \alpha > 0$.} The first term equals $\EE[\binom{n}{k+1}V_R^{k+1}(1-V_R)^{k'}] = \EE[V_R\,\beta_k(V_R)]/(k+1)$, and the beta integral gives the two closed forms of $D_k^{(\alpha)}$. Since $V_L = BV_R$ with $B \triangleq Y_1/(Y_1+Y_2) \sim \mathrm{Beta}(k\theta,\theta)$ independent of $V_R$ and $\EE[1-B] = 1/(k+1)$, the first term also equals $\EE[(V_R - V_L)\,\beta_k(V_R)]$. The second term equals
\[
\EE\int_{V_L}^{V_R}\beta_k(x)\,dx = \int_0^1 \EE\Big[(V_R - V_L)\,\beta_k\big(V_R - v(V_R - V_L)\big)\Big]\,dv.
\]
With $(P_1,P_2,P_3) \triangleq (Y_1,Y_2,Y_3)/S \sim \mathrm{Dir}(k\theta,\theta,k'\theta+\alpha)$ we have $V_R - v(V_R-V_L) = P_1 + (1-v)P_2$ and $1 - (V_R - v(V_R - V_L)) = P_3 + vP_2$. Size-biasing a Dirichlet vector by its second coordinate adds $1$ to the second parameter; representing the resulting $\mathrm{Dir}(k\theta,\theta+1,k'\theta+\alpha)$ vector as $(A,Z,C_\alpha)/(A+Z+C_\alpha)$, whose total is independent of its direction, and noting that both $\beta_k(P_1+(1-v)P_2)$ and $\beta_k(V_R)$ are homogeneous of degree $k + k' = n-1$ in $(A,Z,C_\alpha)$, we obtain the second term as $D_k^{(\alpha)} J_k^{(\alpha)}$ (with $\xi = 1 - v$).
\end{proof}

Hence the sign of $Q_{k+1} - Q_k$ is the sign of $1 - J_k$, and that of $R_{k+1}^{(n,\theta)} - R_k^{(n,\theta)}$ is the sign of $1 - \widetilde{J}_k$. When $\theta \to \infty$, the gamma variables concentrate and $J_k$ converges to $\int_0^1(1-\frac{v}{k+1})^k(1+\frac{v}{n-k-1})^{n-k-1}\,dv$, which plays the role of the integral in the criterion of~\cite{BPR2023}. The ratio defining $J_k^{(\alpha)}$ can be removed by absorbing the powers of the denominator into the gamma distributions.

\subsection{A splitting identity}

\begin{lemma}[Splitting]\label{lem:split}
Let $\theta > 0$, $\nu \triangleq \lfloor\theta\rfloor$, $Z \sim \mathrm{Gamma}(\theta+1)$ and $\xi \sim \mathrm{Uniform}[0,1]$ independent. Then $(\xi Z,(1-\xi)Z) \overset{d}{=} \zeta\,(G,G')$, where $\zeta \sim \mathrm{Beta}(\theta+1,\nu+1-\theta)$; $I$ is uniform on $\{0,\dots,\nu\}$; conditionally on $I = i$, $G \sim \mathrm{Gamma}(i+1)$ and $G' \sim \mathrm{Gamma}(\nu+1-i)$ are independent; and $\zeta$ is independent of $(I,G,G')$.
\end{lemma}

\begin{proof}
Since $\nu + 1 - \theta > 0$, the beta--gamma algebra gives $Z \overset{d}{=} \zeta Z'$ with $Z' \sim \mathrm{Gamma}(\nu+2)$ independent of $\zeta$. The pair $(\xi Z',(1-\xi)Z')$ has density $(s+t)^\nu e^{-s-t}/(\nu+1)!$ on $\oointerval{0}{\infty}^2$, which by the binomial formula equals $\frac{1}{\nu+1}\sum_{i=0}^{\nu}\frac{s^i e^{-s}}{i!}\cdot\frac{t^{\nu-i}e^{-t}}{(\nu-i)!}$.
\end{proof}

Inserting Lemma~\ref{lem:split} into $J_k$ and integrating out $A$ and $C$ conditionally on $(I,\zeta,G,G')$ gives
\begin{equation}\label{eq:J-dec}
J_k = \frac{1}{\nu+1}\sum_{i=0}^{\nu}\EE_\zeta\Big[R_{i,\zeta}(k)\,L_{i,\zeta}(n-1-k)\Big],
\end{equation}
\[
R_{i,\zeta}(k) \triangleq \frac{\EE[(A+\zeta G)^k]}{\EE[(A+Z)^k]},
\qquad
L_{i,\zeta}(k') \triangleq \frac{\EE[(C+\zeta G')^{k'}]}{\EE[C^{k'}]},
\]
where the expectations in $R$ and $L$ are over $(A,G)$ and $(C,G')$ given $(I,\zeta) = (i,\zeta)$, and the distribution of $(I,\zeta)$ does not depend on $k$.

\subsection{Monotonicity of the two factors}

\begin{lemma}[Two digamma inequalities]\label{lem:psi}
Let $\psi = \Gamma'/\Gamma$.
\begin{enumerate}
\item[(i)] If $s \ge 1$, then $x \mapsto x\,(\psi(x+s) - \psi(x))$ is nondecreasing on $\oointerval{0}{\infty}$.
\item[(ii)] If $c \ge 1/2$, then $y \mapsto y\,\psi'(y+c)$ is strictly increasing on $\cointerval{0}{\infty}$.
\end{enumerate}
\end{lemma}

\begin{proof}
From $\frac{1}{r+x} = \int_0^\infty e^{-(r+x)t}\,dt$ and the series of $\psi$ and $\psi'$ we have $\psi(x+s) - \psi(x) = \int_0^\infty e^{-xt}w_s(t)\,dt$ with $w_s(t) = \frac{1-e^{-st}}{1-e^{-t}}$, and $\psi'(y+c) = \int_0^\infty e^{-yt}\kappa_c(t)\,dt$ with $\kappa_c(t) = \frac{te^{-ct}}{1-e^{-t}}$. If $\phi$ is $C^1$ and bounded on $\oointerval{0}{\infty}$ with $t\phi'(t)$ bounded, then for $x > 0$ integration by parts gives $\frac{d}{dx}\big(x\int_0^\infty e^{-xt}\phi(t)\,dt\big) = -\int_0^\infty t\,\phi'(t)\,e^{-xt}\,dt$ (the boundary terms $t\phi(t)e^{-xt}$ vanish at $0$ and at $\infty$); in (ii) this also holds at $y = 0$, because $t\kappa_c(t) \to 0$ as $t \to \infty$. For (i), $(\log w_s)'(t) = \frac{s}{e^{st}-1} - \frac{1}{e^t-1} \le 0$ because $u \mapsto u/(e^{ut}-1)$ is nonincreasing. For (ii), $(\log\kappa_c)'(t) = \frac{1}{t} - \frac{1}{e^t-1} - c < \frac{1}{2} - c \le 0$, since $0 < \frac{1}{t} - \frac{1}{e^t-1} < \frac{1}{2}$ for $t > 0$.
\end{proof}

\begin{lemma}[Right factor]\label{lem:L}
For every $\zeta \in [0,1]$ and $i$, the map $k' \mapsto L_{i,\zeta}(k')$ is nondecreasing on $\{0,1,2,\dots\}$.
\end{lemma}

\begin{proof}
Since $\EE[C^{k'-l}]/\EE[C^{k'}] = 1/\prod_{r=0}^{l-1}((\theta+1)k' - r)$,
\[
L_{i,\zeta}(k') = \sum_{l=0}^{k'} e_l(k')\,\zeta^l\,\EE[G'^l],
\qquad
e_l(k') \triangleq \frac{1}{l!}\prod_{r=0}^{l-1}\frac{k'-r}{(\theta+1)k'-r}.
\]
Each factor is nonnegative for $k' \ge l$ and has derivative $\theta r/((\theta+1)k'-r)^2 \ge 0$ in $k'$, while $e_l(k') = 0$ for integers $k' < l$. Hence each $e_l$ is nondecreasing on the integers.
\end{proof}

\begin{lemma}[Left factor]\label{lem:R}
Let $\mu \triangleq i + 1$, so that $1 \le \mu \le \nu+1 \le \theta + 1$. Then
\[
R_{i,\zeta}(k) = \rho_\mu(k)\,\EE\big[\zeta^{M_k}\big],
\qquad
\rho_\mu(k) \triangleq \frac{(k\theta+\mu)_k}{(k\theta+\theta+1)_k},
\qquad
M_k \sim \mathrm{BB}(k;\mu,k\theta),
\]
and $k \mapsto R_{i,\zeta}(k)$ is nonincreasing on $\{0,1,2,\dots\}$, strictly if $\mu < \theta+1$ (in particular for $i = 0$).
\end{lemma}

\begin{proof}
\emph{Factorization.} Expanding and using the Vandermonde identity for rising factorials, $\EE[(A+\zeta G)^k] = \sum_l\binom{k}{l}(k\theta)_{k-l}(\mu)_l\zeta^l = (k\theta+\mu)_k\,\EE[\zeta^{M_k}]$, while $A + Z \sim \mathrm{Gamma}(k\theta+\theta+1)$ gives $\EE[(A+Z)^k] = (k\theta+\theta+1)_k$.

\emph{$\rho_\mu$ decreases.} We have $\log\rho_\mu(k) = -\int_\mu^{\theta+1}\big[\psi(k(\theta+1)+c) - \psi(k\theta+c)\big]\,dc$. With $y_1 = k\theta < y_2 = k(\theta+1)$, the $k$-derivative of the integrand is $\frac{1}{k}\big[y_2\psi'(y_2+c) - y_1\psi'(y_1+c)\big] > 0$ by Lemma~\ref{lem:psi}(ii), since $c \ge \mu \ge 1$. Hence $\rho_\mu$ is strictly decreasing on $\cointerval{0}{\infty}$ if $\mu < \theta+1$ (with $\rho_\mu(0) = 1$), and $\rho_\mu \equiv 1$ if $\mu = \theta+1$.

\emph{$M_k$ increases stochastically.} Let $p_k(l) \triangleq \PP(M_k = l)$. For $0 \le l \le k$, with $y \triangleq k - l$ and $c \triangleq k\theta$, a direct computation gives $p_{k+1}(l)/p_k(l) = \lambda_k\,h(y)$, where $\lambda_k > 0$ does not depend on $l$ and $h(y) \triangleq \Gamma(y+c+\theta+1)/\big((y+1)\Gamma(y+c)\big)$. Since
\[
\frac{h(y+1)}{h(y)} = \frac{y+c+\theta+1}{y+c}\cdot\frac{y+1}{y+2} > 1
\iff \theta y + \theta + 1 > c,
\]
the ratio $r(l) \triangleq p_{k+1}(l)/p_k(l)$ is quasi-convex on $\{0,\dots,k\}$, and $r(k+1) = +\infty$. Moreover $r(0) \le 1$: indeed $p_k(0) = \chi(k\theta)/\chi(k(\theta+1))$ with $\chi(x) \triangleq \Gamma(x+\mu)/\Gamma(x)$, and $\frac{d}{dk}\log p_k(0) = \frac{1}{k}\big[y_1(\psi(y_1+\mu)-\psi(y_1)) - y_2(\psi(y_2+\mu)-\psi(y_2))\big] \le 0$ by Lemma~\ref{lem:psi}(i). Hence $\{l : r(l) \le 1\} = \{0,\dots,l_0\}$ for some $l_0$: the difference $p_{k+1} - p_k$ changes sign exactly once, from $\le 0$ to $> 0$. As both are probability vectors, $\PP(M_{k+1} \ge l) \ge \PP(M_k \ge l)$ for all $l$, and therefore $\EE[\zeta^{M_{k+1}}] \le \EE[\zeta^{M_k}]$ for $\zeta \in [0,1]$. The case $k = 0$ is trivial since $M_0 = 0$.
\end{proof}

The proof of Lemma~\ref{lem:R} uses only that $G \sim \mathrm{Gamma}(\mu)$ with real $\mu \in [1, \theta+1]$. We shall use it in this form: for every real $\mu \in [1,\theta+1]$, $\rho_\mu$ is nonincreasing on $\{0,1,\dots\}$, strictly if $\mu < \theta+1$, and $M_{k,\mu} \sim \mathrm{BB}(k;\mu,k\theta)$ is stochastically nondecreasing in $k$, so that $G_{k,\mu}(z) \triangleq \EE[z^{M_{k,\mu}}]$ is nonincreasing in $k$ for $z \in [0,1]$.

\section{Unimodality}\label{sec:unimodal}

\subsection{The interpolating family and sampling without replacement}

\begin{theorem}[Unimodality of the interpolating family]\label{thm:polya}
For every $n \ge 1$ and every real $\theta > 0$, the map $k \mapsto J_k$ is strictly decreasing on $\{0,\dots,n-1\}$. Consequently $k \mapsto Q_k^{(n,\theta)}$ is strictly decreasing and then strictly increasing on $\{0,\dots,n\}$, with at most two (consecutive) minimizers.
\end{theorem}

\begin{proof}
In~\eqref{eq:J-dec}, each $R_{i,\zeta}(k)$ is positive and nonincreasing in $k$, strictly for $i = 0$ (Lemma~\ref{lem:R}); each $L_{i,\zeta}(n-1-k)$ is positive and nonincreasing in $k$ (Lemma~\ref{lem:L}); and the mixing distribution does not depend on $k$. Hence $J_k$ is strictly decreasing, and by Lemma~\ref{lem:cell} the sign of $Q_{k+1} - Q_k$, which is that of $1 - J_k$, changes at most once, from negative to positive, and vanishes for at most one $k$.
\end{proof}

\begin{theorem}[Unimodality for all $(N,n)$]\label{thm:unimodal}
For all integers $1 \le n < N$, the sequence $j \mapsto q_j(N,n)$, $j \in \{0,1,\dots,g\}$, is strictly decreasing up to its minimizer(s) and strictly increasing thereafter, with at most two consecutive minimizers.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:subseq}, $q_{j+1} - q_j = \sum_{k=ja}^{ja+a-1}(Q_{k+1} - Q_k)$ with $\theta = (N-n)/n > 0$. By Theorem~\ref{thm:polya}, all terms are negative for $k$ below the sign change of $(Q_{k+1}-Q_k)_k$ and positive above it, so the sign of $q_{j+1} - q_j$ changes at most once, and it vanishes for at most one $j$.
\end{proof}

\begin{remark}
When $\theta$ is an integer, Lemma~\ref{lem:split} also holds with $\nu$ replaced by $\theta - 1$ and $\zeta \equiv 1$ (since then $Z \sim \mathrm{Gamma}(\nu+2)$ directly). For $\theta = 1$ ($N = 2n$) this gives $J_k = \frac{(k+1)(2k'+1)}{(2k+1)(k'+1)}$, which recovers Theorem~\ref{thm:sym}. Letting $\theta \to \infty$ yields the (weak) unimodality of $k \mapsto \PP(\Bin(n,k/n) \le k)$; its strict unimodality is due to Sun~\cite{Sun2021}.
\end{remark}

\subsection{\texorpdfstring{The branch $c > 0$ when $N/(nc)$ is an integer}{The branch c > 0 when N/(nc) is an integer}}

\begin{theorem}[Unimodality for integer $\theta$]\label{thm:R-int}
Let $\theta \ge 1$ be an integer, $n \ge 1$, $0 \le k \le n-1$ and $k' = n-1-k$. Then
\begin{gather*}
\widetilde{J}_k = \frac{1}{\theta}\sum_{s=1}^{\theta}\ \prod_{j=\theta-s+1}^{\theta}\frac{k\theta+j}{k(\theta+1)+j}\ \cdot\ \Lambda_s(k'),\\
\Lambda_s(0) \triangleq 1,\qquad \Lambda_s(k') \triangleq \prod_{j=0}^{s-1}\frac{k'(\theta+1)+j}{k'\theta+j}\quad (k'\ge1).
\end{gather*}
Consequently $k \mapsto \widetilde{J}_k$ is strictly decreasing on $\{0,\dots,n-1\}$, and $k \mapsto R_k^{(n,\theta)}$ strictly decreases and then strictly increases on $\{0,\dots,n\}$, with at most two (consecutive) minimizers. For $\theta = 1$ and $n \ge 2$, $\widetilde{J}_k = 2(k+1)/(2k+1) > 1$ for $k \le n-2$, so $R_0^{(n,1)} > R_1^{(n,1)} > \dots > R_{n-1}^{(n,1)} < R_n^{(n,1)} = 1$.
\end{theorem}

\begin{proof}
Since $\theta$ is an integer, $(\xi Z,(1-\xi)Z)$ has density $(s+t)^{\theta-1}e^{-s-t}/\theta!$ on $\oointerval{0}{\infty}^2$, which by the binomial formula equals $\frac{1}{\theta}\sum_{i=0}^{\theta-1}\frac{s^ie^{-s}}{i!}\cdot\frac{t^{\theta-1-i}e^{-t}}{(\theta-1-i)!}$. Thus $(\xi Z,(1-\xi)Z) \overset{d}{=} (G,G')$, where $I$ is uniform on $\{0,\dots,\theta-1\}$ and, given $I = i$, $G \sim \mathrm{Gamma}(i+1)$ and $G' \sim \mathrm{Gamma}(\theta-i)$ are independent. Given $I = i$, $A + G \sim \mathrm{Gamma}(k\theta+i+1)$ and $C_0 + G' \sim \mathrm{Gamma}(k'\theta+\theta-i)$, so that, with $s \triangleq \theta - i$,
\begin{align*}
\frac{\EE[(A+G)^k]}{\EE[(A+Z)^k]} &= \frac{(k\theta+\theta-s+1)_k}{(k\theta+\theta+1)_k} = \prod_{j=\theta-s+1}^{\theta}\frac{k\theta+j}{k(\theta+1)+j},\\
\frac{\EE[(C_0+G')^{k'}]}{\EE[C_0^{k'}]} &= \frac{(k'\theta+s)_{k'}}{(k'\theta)_{k'}} = \Lambda_s(k'),
\end{align*}
which gives the formula. Each factor $(k\theta+j)/(k(\theta+1)+j)$ with $j \ge 1$ is positive and has derivative $-j/(k(\theta+1)+j)^2 < 0$ in $k$, and each product over $j$ is nonempty; so the first factor of every term is strictly decreasing in $k$. In $\Lambda_s(k')$ the factor $j = 0$ equals $(\theta+1)/\theta$ and each factor with $j \ge 1$ has derivative $j/(k'\theta+j)^2 > 0$ in $k'$; hence $\Lambda_s$ is nondecreasing on $\{1,2,\dots\}$, and $\Lambda_s(1) \ge (\theta+1)/\theta > 1 = \Lambda_s(0)$. So $\Lambda_s(n-1-k)$ is positive and nonincreasing in $k$, and $\widetilde{J}_k$ is strictly decreasing. The statements on $R^{(n,\theta)}$ follow from Lemma~\ref{lem:cell} with $\alpha = 0$ as in the proof of Theorem~\ref{thm:polya}. For $\theta = 1$ the sum has the single term $s = 1$, equal to $\frac{k+1}{2k+1}\cdot 2$ when $k' \ge 1$.
\end{proof}

\subsection{\texorpdfstring{The branch $c > 0$ when $\rho > 1$}{The branch c > 0 when rho > 1}}

\begin{theorem}[The case $0 < \theta < 1$]\label{thm:R-sub}
Let $0 < \theta < 1$ and $n \ge 2$. Then $\widetilde{J}_k > 1$ for $0 \le k \le n-2$; hence $R_0^{(n,\theta)} > R_1^{(n,\theta)} > \dots > R_{n-1}^{(n,\theta)} < R_n^{(n,\theta)} = 1$.
\end{theorem}

\begin{proof}
Here $\nu = 0$, and Lemma~\ref{lem:split} gives $(\xi Z,(1-\xi)Z) \overset{d}{=} \zeta(G,G')$ with $\zeta \sim \mathrm{Beta}(\theta+1,1-\theta)$ and $G, G'$ independent standard exponential variables. Integrating out $A$ and $C_0$ given $\zeta$,
\[
\widetilde{J}_k = \EE_\zeta\Big[\frac{\EE[(A+\zeta G)^k]}{\EE[(A+Z)^k]}\cdot\frac{\EE[(C_0+\zeta G')^{k'}]}{\EE[C_0^{k'}]}\Big].
\]
By Lemma~\ref{lem:R} with $\mu = 1$, the first ratio is $\rho_1(k)\,G_{k,1}(\zeta)$. Expanding $(C_0 + \zeta G')^{k'}$ with $C_0 \sim \mathrm{Gamma}(k'\theta)$ and $\EE[G'^l] = l!$ gives $\EE[(C_0+\zeta G')^{k'}] = \sum_l\binom{k'}{l}(k'\theta)_{k'-l}\,l!\,\zeta^l = (k'\theta+1)_{k'}\,G_{k',1}(\zeta)$, and $(k'\theta+1)_{k'}/(k'\theta)_{k'} = (k'+k'\theta)/(k'\theta) = \Theta/\theta$; so the second ratio is $\frac{\Theta}{\theta}G_{k',1}(\zeta)$ for $k' \ge 1$.

\emph{Limits.} Since $\rho_1(k) = \frac{\Gamma(k\theta+\theta+1)/\Gamma(k\theta+1)}{\Gamma(k\Theta+\theta+1)/\Gamma(k\Theta+1)} \to (\theta/\Theta)^\theta$ as $k \to \infty$ and $\rho_1$ is strictly decreasing (Lemma~\ref{lem:R}, $\mu = 1 < \theta+1$), we have $\rho_1(k) > (\theta/\Theta)^\theta$. For fixed $l$, $\PP(M_{r,1} = l) = \binom{r}{l}\,l!\,\frac{(r\theta)_{r-l}}{(r\theta+1)_r} = \binom{r}{l}\,l!\,\frac{r\theta\,\Gamma(r\Theta-l)}{\Gamma(r\Theta+1)} \to \frac{\theta}{\Theta}\Theta^{-l}$ as $r \to \infty$: $M_{r,1}$ converges in distribution to $\mathrm{Geom}(\theta/\Theta)$. As $M_{r,1}$ is stochastically nondecreasing in $r$, $\PP(M_{r,1} \ge l) \le \PP(\mathrm{Geom}(\theta/\Theta) \ge l)$ for all $l$, hence $G_{r,1}(\zeta) \ge \EE[\zeta^{\mathrm{Geom}(\theta/\Theta)}] = \theta/(\Theta - \zeta)$ for $\zeta \in [0,1]$.

\emph{Conclusion.} For $k' \ge 1$,
\[
\widetilde{J}_k > \Big(\frac{\theta}{\Theta}\Big)^{\theta}\frac{\Theta}{\theta}\,\EE\Big[\frac{\theta^2}{(\Theta-\zeta)^2}\Big].
\]
With $\EE[\zeta^j] = (\theta+1)_j/(j+1)!$ and the binomial series,
\begin{align*}
\EE\big[(\Theta-\zeta)^{-2}\big]
&= \Theta^{-2}\sum_{j\ge0}(j+1)\,\Theta^{-j}\,\EE[\zeta^j]
 = \Theta^{-2}\sum_{j\ge0}\frac{(\theta+1)_j}{j!}\Theta^{-j}\\
&= \Theta^{-2}\Big(1 - \frac1\Theta\Big)^{-\theta-1}
 = \Theta^{\theta-1}\theta^{-\theta-1},
\end{align*}
and the lower bound equals $(\theta/\Theta)^{\theta-1}\theta^2\,\Theta^{\theta-1}\theta^{-\theta-1} = 1$. The statement on $R^{(n,\theta)}$ follows from Lemma~\ref{lem:cell} with $\alpha = 0$, and $R_{n-1}^{(n,\theta)} < 1$.
\end{proof}

\subsection{\texorpdfstring{The branch $c > 0$ for non-integer $\theta > 1$}{The branch c > 0 for non-integer theta > 1}}

\begin{theorem}[The case of non-integer $\theta > 1$]\label{thm:R-real}
Let $\theta > 1$ be real and not an integer, and $n \ge 1$. Then $k \mapsto \widetilde{J}_k$ is strictly decreasing on $\{0,\dots,n-1\}$; hence $k \mapsto R_k^{(n,\theta)}$ strictly decreases and then strictly increases on $\{0,\dots,n\}$, with at most two (consecutive) minimizers.
\end{theorem}

\begin{proof}
Put $m \triangleq \lfloor\theta\rfloor \ge 1$ and $\beta \triangleq \theta - m \in \oointerval{0}{1}$, and for real $\mu \ge 1$ and $k' \ge 0$ let $\Lambda_\mu(k') \triangleq (k'\theta+\mu)_{k'}/(k'\theta)_{k'}$, with $\Lambda_\mu(0) \triangleq 1$.

\emph{Step 1: a mixture formula.} The pair $(\xi Z,(1-\xi)Z)$ has density $(s+t)^{\theta-1}e^{-s-t}/\Gamma(\theta+1)$, and $(s+t)^{\theta-1} = (s+t)^\beta\sum_{i=0}^{m-1}\binom{m-1}{i}s^it^{m-1-i}$. For real $\mu \ge 1$, expanding $(A+s)^k$ gives
\[
s^{\mu-1}e^{-s}\,\EE[(A+s)^k] = \sum_{l=0}^k\binom kl(k\theta)_{k-l}\,s^{l+\mu-1}e^{-s} = \Gamma(\mu)\,(k\theta+\mu)_k\,\varphi_{k,\mu}(s),
\]
where $\varphi_{k,\mu}$ is the density of $X_{k,\mu}$, a variable whose distribution given $M_{k,\mu} = l$ is $\mathrm{Gamma}(l+\mu)$; indeed the weights $\binom kl(k\theta)_{k-l}(\mu)_l/(k\theta+\mu)_k$ are those of $\mathrm{BB}(k;\mu,k\theta)$. Likewise, as $C_0 \sim \mathrm{Gamma}(k'\theta)$, $t^{\mu'-1}e^{-t}\,\EE[(C_0+t)^{k'}] = \Gamma(\mu')\,(k'\theta+\mu')_{k'}\,\varphi_{k',\mu'}(t)$, with $Y_{k',\mu'}$ defined in the same way from $M_{k',\mu'}$. With $\mu \triangleq i+1$ and $\mu' \triangleq m-i$, both in $\{1,\dots,m\}$, and $X_{k,\mu}$, $Y_{k',\mu'}$ independent, we obtain
\[
\widetilde{J}_k = \frac{(m-1)!}{\Gamma(\theta+1)}\sum_{i=0}^{m-1}\rho_\mu(k)\,\Lambda_{\mu'}(k')\,\EE\big[(X_{k,\mu} + Y_{k',\mu'})^\beta\big].
\]

\emph{Step 2: Bernstein representation.} For $x \ge 0$, $x^\beta = \frac{\beta}{\Gamma(1-\beta)}\int_0^\infty(1 - e^{-\sigma x})\,\sigma^{-1-\beta}\,d\sigma$. Since $\EE[e^{-\sigma X_{k,\mu}}] = z^\mu G_{k,\mu}(z)$ with $z \triangleq 1/(1+\sigma)$, and similarly for $Y$, Tonelli's theorem gives
\begin{align*}
\widetilde{J}_k &= \frac{(m-1)!\,\beta}{\Gamma(\theta+1)\Gamma(1-\beta)}\sum_{i=0}^{m-1}\int_0^\infty I_i(k,\sigma)\,\sigma^{-1-\beta}\,d\sigma,\\
I_i &\triangleq \rho_\mu(k)\Lambda_{\mu'}(k')\big(1 - z^\mu G_{k,\mu}(z)\,z^{\mu'}G_{k',\mu'}(z)\big).
\end{align*}

\emph{Step 3: splitting.} By $1 - ab = (1-a) + a(1-b)$, $I_i = \mathcal{A}(k)\,\Lambda_{\mu'}(k') + \mathcal{B}(k)\,\mathcal{C}(k')$ with
\begin{gather*}
\mathcal{A}(k) \triangleq \rho_\mu(k)\big(1 - z^\mu G_{k,\mu}(z)\big),\qquad
\mathcal{B}(k) \triangleq z^\mu\rho_\mu(k)\,G_{k,\mu}(z),\\
\mathcal{C}(k') \triangleq \Lambda_{\mu'}(k')\big(1 - z^{\mu'}G_{k',\mu'}(z)\big),
\end{gather*}
all nonnegative. Since $\mu'$ is an integer, $\Lambda_{\mu'}(k') = \prod_{j=0}^{\mu'-1}\frac{k'\Theta+j}{k'\theta+j}$ for $k' \ge 1$, which is nondecreasing in $k'$ (the factor $j = 0$ is constant), and $\Lambda_{\mu'}(1) \ge \Theta/\theta > 1 = \Lambda_{\mu'}(0)$; as $G_{k',\mu'}(z)$ is nonincreasing in $k'$ (Lemma~\ref{lem:R}, $\mu' \le m < \theta+1$), $\mathcal{C}$ is nondecreasing in $k'$ (for $k' = 0$, $\mathcal{C}(0) = 1 - z^{\mu'} \le \mathcal{C}(1)$). Hence $\Lambda_{\mu'}(n-1-k)$ and $\mathcal{C}(n-1-k)$ are nonincreasing in $k$. By Lemma~\ref{lem:R}, $\mathcal{B}$ is strictly decreasing in $k$ for $z \in \oointerval{0}{1}$, since $\mu \le m < \theta + 1$.

\emph{Step 4: the term $\mathcal{A}$.} From $1 - e^{-\sigma x} = \int_0^\sigma xe^{-ux}\,du$ and $\EE[X e^{-uX} \mid M_{k,\mu} = l] = (l+\mu)(1+u)^{-l-\mu-1}$,
\[
\mathcal{A}(k) = \int_0^\sigma (1+u)^{-\mu-1}\,\rho_\mu(k)\,\EE\big[(M_{k,\mu}+\mu)(1+u)^{-M_{k,\mu}}\big]\,du.
\]
Since $(l+\mu)(\mu)_l = \mu(\mu+1)_l$, we have $(l+\mu)\PP(M_{k,\mu} = l) = \mu\frac{(k\theta+\mu+1)_k}{(k\theta+\mu)_k}\PP(M_{k,\mu+1} = l)$, and $\rho_\mu(k)\frac{(k\theta+\mu+1)_k}{(k\theta+\mu)_k} = \rho_{\mu+1}(k)$. Hence
\[
\mathcal{A}(k) = \mu\int_0^\sigma(1+u)^{-\mu-1}\,\rho_{\mu+1}(k)\,G_{k,\mu+1}\big((1+u)^{-1}\big)\,du.
\]
As $\theta$ is not an integer, $\mu + 1 \le m + 1 < \theta + 1$, and Lemma~\ref{lem:R} shows that $\rho_{\mu+1}(k)G_{k,\mu+1}(w)$ is strictly decreasing in $k$ for $w \in \oointerval{0}{1}$; so $\mathcal{A}$ is strictly decreasing in $k$.

Thus each $I_i(k,\sigma)$, $\sigma > 0$, is strictly decreasing in $k$, and so is $\widetilde{J}_k$. The statement on $R^{(n,\theta)}$ follows from Lemma~\ref{lem:cell} with $\alpha = 0$, as in the proof of Theorem~\ref{thm:polya}.
\end{proof}

Theorems~\ref{thm:R-int}, \ref{thm:R-sub} and~\ref{thm:R-real} prove parts~(i) and~(iii) of Theorem~\ref{thm:main} for $c > 0$: for $\theta \ge 1$ the sequence is unimodal, and for $\theta \le 1$ it is strictly decreasing up to $n-1$.

\section{Reduction to Two Inequalities}\label{sec:large-n}

In this section $\theta \ge 1$ is real, $\Theta = \theta + 1$, and $\kappa = n(1+2\theta)/(3(1+\theta))$. For $\theta = b/a$ and $n = ga$ one has $\kappa = a\tau$, with $\tau$ as in~\eqref{eq:tau}.

\begin{proposition}[Reduction to two inequalities]\label{prop:K}
Suppose that $J_k > 1$ for every integer $k \le \kappa - 1$ and $J_k < 1$ for every integer $k \ge \kappa$; by Theorem~\ref{thm:polya} it suffices to check $k = \lfloor\kappa\rfloor - 1$ and $k = \lceil\kappa\rceil$. Then, for $\theta = b/a$ and $n = ga$, the sequence $q$ is strictly decreasing on $\{0,\dots,\lfloor\tau\rfloor\}$ and strictly increasing on $\{\lceil\tau\rceil,\dots,g\}$. In particular, every global minimizer satisfies $j^\star \in \{\lfloor\tau\rfloor,\lceil\tau\rceil\}$, and $j^\star = \tau$ is the unique minimizer when $\tau \in \mathbb{Z}$.
\end{proposition}

\begin{proof}
In $q_{j+1} - q_j = \sum_{k=ja}^{ja+a-1}(Q_{k+1}-Q_k)$, all terms are negative if $(j+1)a \le \kappa$, i.e., $j + 1 \le \tau$, and all are positive if $ja \ge \kappa$, i.e., $j \ge \tau$ (Lemma~\ref{lem:cell}).
\end{proof}

\paragraph{A tilted representation.} With $A$, $C$ as in Lemma~\ref{lem:cell}, put $a_k(y) \triangleq \EE(A+y)^k/\EE A^k$ and $c_{k'}(y) \triangleq \EE(C+y)^{k'}/\EE C^{k'}$. Expanding the powers,
\[
a_k(\Theta u) = e^{u}\,\EE[\pi_L(k)],
\qquad
c_{k'}(\Theta u) = e^{u}\,\EE[\sigma_L(k')],
\qquad L \sim \mathrm{Poisson}(u),
\]
where $\pi_l(k) \triangleq \prod_{r<l}\frac{\Theta(k-r)}{\Theta k-r-1}$ and $\sigma_l(k') \triangleq \prod_{r<l}\frac{\Theta(k'-r)}{\Theta k'-r}$ (both vanish when $l$ exceeds $k$, resp.\ $k'$). Write $\hat a_k(u) \triangleq \EE\pi_L(k)$ and $\hat c_{k'}(u) \triangleq \EE\sigma_L(k')$. Every factor of $\sigma_l$ is at most $1$; every factor of $\pi_l$ with $r \ge 1$ is at most $1$ (because $\theta r \ge 1$), and the factor $r = 0$ equals $\frac{\Theta k}{\Theta k - 1} \le 2$. Hence $0 \le \hat c_{k'} \le 1$ and $0 \le \hat a_k \le 2$. Absorbing $e^{Z/\Theta}$ into the density of $Z \sim \mathrm{Gamma}(\theta+1)$ yields the exact formula
\begin{equation}\label{eq:tilt}
J_k = \frac{\EE\big[\hat a_k(\xi W)\,\hat c_{k'}((1-\xi)W)\big]}{\EE\big[\hat a_k(W)\big]},
\end{equation}
where $W$ has the gamma distribution with shape $\theta+1$ and rate $\theta$, and $\xi \sim \mathrm{Uniform}[0,1]$ is independent of $W$.

Section~\ref{subsec:large-Q} expands~\eqref{eq:tilt} to second order and obtains the two inequalities of Proposition~\ref{prop:K} for $n\ge n_0$, with a non-explicit $n_0$. The next section proves them for every $n\ge201$ along the same lines, with explicit error terms, and does not use that expansion.

\section{\texorpdfstring{An Explicit Threshold: Localization for All $n \ge 201$}{An Explicit Threshold: Localization for All n >= 201}}\label{sec:explicit}

In this section we prove the two inequalities of Proposition~\ref{prop:K} for every $n \ge 201$. We expand $J_k$ around $k = \kappa$ and bound every error term by an explicit inequality. The final step reduces to checking the positivity of two polynomials of fixed degree in three variables on a box, which we certify by their Bernstein coefficients in exact rational arithmetic.

Throughout this section, $\theta \ge 1$ is real, $\Theta = \theta + 1$, $\lambda \triangleq 1/\theta \in \ocinterval{0}{1}$, $n \ge 3$, $0 \le k \le n-1$, $k' = n-1-k$, and $\kappa = n(1+2\theta)/(3(1+\theta))$ as in Section~\ref{sec:large-n}. To avoid clashes with the global parameters $(a,b,P,Q_k,\tau)$ we set
\[
u_k \triangleq \frac{1}{k}, \qquad u_{k'} \triangleq \frac{1}{k'}, \qquad p_\theta \triangleq \frac{\theta}{\Theta}, \qquad q_\theta \triangleq \frac{1}{\Theta} = 1 - p_\theta, \qquad \mu \triangleq \frac{1}{n},
\]
and we use the polynomials $\pi_l(k)$, $\sigma_l(k')$ of the tilted representation~\eqref{eq:tilt} together with
\[
p(s) \triangleq \frac{(\Theta)_s}{s!\,\Theta^{s}}, \qquad s \ge 0 .
\]

\subsection{\texorpdfstring{The discrete form of $J_k$}{The discrete form of J}}\label{subsec:disc}

\begin{lemma}[Discrete form]\label{lem:disc}
For every $\theta \ge 1$ and $1 \le k \le n-1$,
\[
J_k = \frac{\displaystyle\sum_{s=0}^{k+k'} \frac{p(s)}{s+1}\sum_{l=0}^{s}\pi_l(k)\,\sigma_{s-l}(k')}{\displaystyle\sum_{s=0}^{k} p(s)\,\pi_s(k)} .
\]
The function $q_s \triangleq p(s)\pi_s(k)/\Delta$, $0 \le s \le k$, where $\Delta \triangleq \sum_{t=0}^{k} p(t)\pi_t(k) = (k\theta+\theta+1)_k/(k\theta)_k$, is the distribution $\mathrm{BB}(k;\theta+1,k\theta)$.
\end{lemma}

\begin{proof}
In~\eqref{eq:tilt}, $\hat a_k(u) = \sum_l e^{-u}\frac{u^l}{l!}\pi_l(k)$ and $\hat c_{k'}(u) = \sum_m e^{-u}\frac{u^m}{m!}\sigma_m(k')$. Since $\int_0^1 \xi^l(1-\xi)^m\,d\xi = \frac{l!\,m!}{(l+m+1)!}$ and $\EE[e^{-W}W^{s}] = (\theta/\Theta)^{\Theta}\,(\Theta)_s\Theta^{-s}$ for $W$ gamma with shape $\Theta$ and rate $\theta$, the numerator of~\eqref{eq:tilt} equals $(\theta/\Theta)^{\Theta}\sum_{s}\frac{p(s)}{s+1}\sum_{l+m=s}\pi_l(k)\sigma_m(k')$ and the denominator equals $(\theta/\Theta)^{\Theta}\sum_s p(s)\pi_s(k)$. Next, $\pi_s(k)\Theta^{-s} = \prod_{r<s}\frac{k-r}{\Theta k-r-1}$ and $\Theta k - 1 = k\theta + k - 1$, so $p(s)\pi_s(k) = \binom{k}{s}(\Theta)_s(k\theta)_{k-s}/(k\theta)_k$, which is $\PP(\mathrm{BB}(k;\Theta,k\theta) = s)\cdot(k\theta+\Theta)_k/(k\theta)_k$.
\end{proof}

For $0 \le l \le s \le \min(k,k')$ put
\[
z_{s,l} \triangleq \log\frac{\pi_l(k)\,\sigma_{s-l}(k')}{\pi_s(k)} = \sum_{r=l}^{s-1}\alpha_r - \sum_{r=0}^{s-l-1}\beta_r,
\qquad
\alpha_r \triangleq \log\frac{\Theta k - r - 1}{\Theta(k-r)},
\quad
\beta_r \triangleq \log\frac{\Theta k' - r}{\Theta(k'-r)} ,
\]
and let $\EE_l$ denote the average over $l$ uniform in $\{0,\dots,s\}$.

\begin{lemma}[Cut-off]\label{lem:cut}
Let $0 \le s_0 \le \min(k,k')$. Then
\[
\sum_{s \le s_0} q_s\,\EE_l\big(e^{z_{s,l}} - 1\big) - \sum_{s_0 < s \le k} q_s
\;\le\; J_k - 1 \;\le\;
\sum_{s \le s_0} q_s\,\EE_l\big(e^{z_{s,l}} - 1\big) + \frac{\Theta k}{\Theta k - 1}\cdot\frac{1}{\Delta}\sum_{s > s_0} p(s).
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:disc} and $\sum_s q_s = 1$,
\[
J_k - 1 = \sum_{s \le k} q_s\Big(\frac{1}{s+1}\sum_{l=0}^{s}\frac{\pi_l(k)\sigma_{s-l}(k')}{\pi_s(k)} - 1\Big) + \frac{1}{\Delta}\sum_{s > k}\frac{p(s)}{s+1}\sum_{l=0}^{s}\pi_l(k)\sigma_{s-l}(k').
\]
All terms are nonnegative except the $-1$'s, which gives the lower bound. For the upper bound, drop the terms $-q_s$ with $s_0 < s \le k$ and use $0 \le \sigma_m(k') \le 1$ and $0 \le \pi_l(k) \le \frac{\Theta k}{\Theta k - 1}$ (each factor of $\sigma_m$ is at most $1$, and each factor of $\pi_l$ with $r \ge 1$ is at most $1$ because $\theta r \ge 1$).
\end{proof}

\subsection{Elementary bounds for the logarithms}\label{subsec:logbounds}

Write
\[
t_1 \triangleq \frac{r}{k} = r u_k, \quad t_2 \triangleq \frac{r}{k'} = r u_{k'}, \quad
A_r \triangleq \frac{\theta r - 1}{\Theta k} = (p_\theta r - q_\theta) u_k, \quad
B_r \triangleq \frac{\theta r}{\Theta k'} = p_\theta r u_{k'},
\]
so that
\[
\alpha_r = \log\Big(1 + \frac{A_r}{1-t_1}\Big),
\quad
\beta_r = \log\Big(1 + \frac{B_r}{1-t_2}\Big).
\]
Note that $B_r \ge 0$, that $A_r \ge 0$ for $r \ge 1$, and that $A_0 = -1/(\Theta k) \in \oointerval{-\frac{1}{2k}}{0}$.

\begin{lemma}[Polynomial bounds]\label{lem:logbounds}
Let $0 < \varrho_1, \varrho_2 < 1$ and $0 \le r$ with $t_1 \le \varrho_1$ and $t_2 \le \varrho_2$. Put
\[
c_3(\varrho) \triangleq \frac{\big(1+\varrho+\varrho^2+\frac{\varrho^3}{1-\varrho}\big)^2 - 1 - 2\varrho}{\varrho^2},
\qquad
c_4(\varrho) \triangleq \frac{(1-\varrho)^{-3} - 1}{\varrho}.
\]
Then, provided $k \ge 4$ and $\varrho_1 \ge \frac{1}{20}$,
\begin{align*}
\alpha_r &\ge \ell^-_r \triangleq A_r(1+t_1+t_1^2+t_1^3) - \tfrac12A_r^2\big(1+2t_1+c_3(\varrho_1)t_1^2\big) + \tfrac13A_r^3 - \frac{A_r^4}{4(1-\varrho_1)^4},\\
\alpha_r &\le \ell^+_r \triangleq A_r\Big(1+t_1+t_1^2+\frac{t_1^3}{1-\varrho_1}\Big) - \tfrac12A_r^2(1+2t_1) + \tfrac13A_r^3\big(1+c_4(\varrho_1)t_1\big),\\
\beta_r &\le m^+_r \triangleq B_r\Big(1+t_2+t_2^2+\frac{t_2^3}{1-\varrho_2}\Big) - \tfrac12B_r^2(1+2t_2) + \tfrac13B_r^3\big(1+c_4(\varrho_2)t_2\big),\\
\beta_r &\ge m^-_r \triangleq B_r(1+t_2+t_2^2+t_2^3) - \tfrac12B_r^2\big(1+2t_2+c_3(\varrho_2)t_2^2\big) + \tfrac13B_r^3 - \frac{B_r^4}{4(1-\varrho_2)^4}.
\end{align*}
\end{lemma}

\begin{proof}
For $0 \le t \le \varrho < 1$ we have $\frac{1}{1-t} = 1 + t + t^2 + \frac{t^3}{1-t}$, hence $1 + t + t^2 + t^3 \le \frac{1}{1-t} \le 1 + t + t^2 + \frac{t^3}{1-\varrho}$. Squaring the upper bound gives $(1-t)^{-2} \le 1 + 2t + t^2 g(t)$, where $g$ is a polynomial with nonnegative coefficients, so $g(t) \le g(\varrho) = c_3(\varrho)$. The tangent at $0$ of the convex function $(1-t)^{-2}$ gives $(1-t)^{-2} \ge 1 + 2t$, and its chord on $[0,\varrho]$ gives $(1-t)^{-3} \le 1 + c_4(\varrho)t$. Finally $(1-t)^{-4} \le (1-\varrho)^{-4}$. (In the certificates, $c_3$ and $c_4$ are rounded up to three decimals, which preserves all inequalities.)

For $T \ge 0$,
\[
T - \frac{T^2}{2} + \frac{T^3}{3} - \frac{T^4}{4} \le \log(1+T) \le T - \frac{T^2}{2} + \frac{T^3}{3},
\]
since the derivatives of the differences are $\frac{T^4}{1+T} \ge 0$ and $-\frac{T^3}{1+T} \le 0$. Apply this to $T = A_r/(1-t_1) \ge 0$ ($r \ge 1$) and to $T = B_r/(1-t_2) \ge 0$, and bound each power $T^j$ separately, in the direction required by its sign, by the bounds above on $(1-t_1)^{-j}$ (resp.\ $(1-t_2)^{-j}$).

For $r = 0$ we have $t_1 = 0$ and $T = A_0 \in \oointerval{-\frac{1}{2k}}{0}$. Then $\log(1+T) - (T - \frac{T^2}{2} + \frac{T^3}{3}) = -\sum_{j \ge 4}|T|^j/j \le 0$, which is the upper bound, and $\sum_{j \ge 4}|T|^j/j \le \frac{|T|^4}{4(1-|T|)} \le \frac{|T|^4}{4(1-\varrho_1)^4}$, because $|T| \le \frac18$ for $k \ge 4$ and $(1-\varrho_1)^4 \le \frac78$ for $\varrho_1 \ge \frac{1}{20}$. This is the lower bound.
\end{proof}

Summing Lemma~\ref{lem:logbounds} over $r$ gives explicit polynomials in $(s,l)$,
\[
w^-_{s,l} \triangleq \sum_{r=l}^{s-1}\ell^-_r - \sum_{r=0}^{s-l-1}m^+_r \;\le\; z_{s,l} \;\le\; w^+_{s,l} \triangleq \sum_{r=l}^{s-1}\ell^+_r - \sum_{r=0}^{s-l-1}m^-_r ,
\]
valid as soon as $s \le s_0$ with $s_0 \le \varrho_1 k$ and $s_0 \le \varrho_2 k'$. Their coefficients are polynomials in $(u_k, u_{k'}, p_\theta, q_\theta)$, since $A_r = (p_\theta r - q_\theta) u_k$ and $B_r = p_\theta r u_{k'}$; the sums over $r$ are evaluated by Faulhaber's formulas. We take $(\varrho_1,\varrho_2)=(\frac{11}{20},\frac12)$ on the left and $(\frac{3}{10},\frac{31}{50})$ on the right (Lemma~\ref{lem:tail-const} shows that these ranges hold), with the constants rounded up to $c_3(\frac{11}{20})\le 9.383$, $c_4(\frac12)\le14$, $c_4(\frac3{10})\le 6.385$ and $c_3(\frac{31}{50})\le12.189$.

\subsection{The two main terms}\label{subsec:main-terms}

Let $T_3(w) \triangleq 1 + w + \frac{w^2}{2} + \frac{w^3}{6}$. Since $e^w \ge T_3(w)$ for every real $w$ (Taylor's formula with Lagrange remainder) and $T_3$ is increasing ($T_3'(w) = 1 + w + \frac{w^2}{2} > 0$),
\begin{equation}\label{eq:T3}
e^{z} \ge T_3(w^-) \quad\text{if } z \ge w^-,
\qquad
e^{z} \le T_3(w^+) + \frac{z^4}{24}e^{z_+} \quad\text{if } z \le w^+ .
\end{equation}
Define the two \emph{main terms}
\[
M^-_k \triangleq \EE_s\,\EE_l\big[T_3(w^-_{s,l}) - 1\big],
\qquad
M^+_k \triangleq \EE_s\,\EE_l\big[T_3(w^+_{s,l}) - 1\big],
\qquad s \sim \mathrm{BB}(k;\theta+1,k\theta),
\]
where the polynomials $w^\pm_{s,l}$ are used for \emph{all} $0 \le l \le s \le k$. Since $\EE_l$ maps a polynomial in $(s,l)$ to a polynomial in $s$, $M^\pm_k$ is a linear combination of factorial moments of $\mathrm{BB}(k;\theta+1,k\theta)$, which are
\begin{equation}\label{eq:BB-moments}
\EE\big[s(s-1)\cdots(s-i+1)\big] = \frac{k(k-1)\cdots(k-i+1)\,(\theta+1)_i}{(k\theta+\theta+1)_i}
= \prod_{t=0}^{i-1}\frac{(1-t u_k)\big(1+(1+t)\lambda\big)}{1 + u_k\big(1+(1+t)\lambda\big)} .
\end{equation}
Hence $M^\pm_k$ is an explicit rational function of $(u_k, u_{k'}, \lambda)$, with a denominator that is a product of the positive factors $1 + u_k(1+(1+t)\lambda)$ and powers of $1+\lambda$.

\subsection{Tails}\label{subsec:tails}

\begin{lemma}[Comparison with a negative binomial distribution]\label{lem:NB}
Let $f \colon \mathbb{N} \to \cointerval{0}{\infty}$ be nondecreasing, $k \ge 51$ and $s_0 \ge 0$. Then
\[
\sum_{s > s_0} q_s f(s) \le 4.04\sum_{s > s_0}\frac{s+1}{2^{s+2}}\,f(s),
\qquad
\frac{\Theta k}{\Theta k - 1}\cdot\frac{1}{\Delta}\sum_{s > s_0}p(s)f(s) \le 4.04\sum_{s > s_0}\frac{s+1}{2^{s+2}}\,f(s).
\]
\end{lemma}

\begin{proof}
We have $\Delta \ge p(0)\pi_0(k) = 1$ and $\pi_s(k) \le \frac{\Theta k}{\Theta k-1} \le \frac{2k}{2k-1} \le 1.01$, so both left-hand sides are at most $1.01\sum_{s>s_0}p(s)f(s)$. Now $p(s)(\theta/\Theta)^{\Theta}$ is the distribution $\mathrm{NB}(\Theta, 1/\Theta)$ of the number of failures before the $\Theta$-th success with success probability $\theta/\Theta$, and $(\Theta/\theta)^{\Theta} = (1+\lambda)^{1+1/\lambda} \le 4$ for $\lambda \in \ocinterval{0}{1}$, since $\lambda\mapsto(1+1/\lambda)\log(1+\lambda)$ is increasing and equals $\log 4$ at $\lambda=1$. For $\theta_1<\theta_2$, with $\Theta_i=\theta_i+1$, the ratio of consecutive-term ratios of the probability functions of $\mathrm{NB}(\Theta_1,1/\Theta_1)$ and $\mathrm{NB}(\Theta_2,1/\Theta_2)$ is $\frac{\Theta_1+s}{\Theta_2+s}\cdot\frac{\Theta_2}{\Theta_1}\ge1$, with equality only for $s=0$, so the ratio of the probability functions is monotone in $s$ and this family decreases stochastically as $\theta$ increases; hence, $f$ being nondecreasing, the tail sum is maximal at $\theta = 1$, where the distribution is $\mathrm{NB}(2,\frac12)$ with probability function $(s+1)2^{-s-2}$.
\end{proof}

\begin{lemma}[Tail constants]\label{lem:tail-const}
Let $n \ge 201$.
\begin{enumerate}
\item[(L)] For $k = \lfloor\kappa\rfloor - 1$ and $s_0 = \lfloor k'/2\rfloor$,
\[
\sum_{s_0 < s \le k} q_s\Big(1 + \big|\EE_l\big[T_3(w^-_{s,l})\big] - 1\big|\Big) \le C_L\Big(\frac{201}{n}\Big)^{3},
\qquad C_L \triangleq 4.467781\cdot 10^{-6}.
\]
\item[(R)] For $k = \lceil\kappa\rceil$ and $s_0 = \lfloor 3k/10\rfloor$,
\[
\sum_{s > s_0} q_s\big|\EE_l\big[T_3(w^+_{s,l})\big] - 1\big| + \frac{\Theta k}{\Theta k - 1}\cdot\frac{1}{\Delta}\sum_{s > s_0}p(s) \le C_R\Big(\frac{201}{n}\Big)^{3},
\qquad C_R \triangleq 2.2887\cdot 10^{-5}.
\]
\end{enumerate}
Both constants are upper bounds of the exact values, rounded up.
\end{lemma}

These bounds, like the proof of Theorem~\ref{thm:explicit}, use the average $\EE_l$ of~\eqref{eq:T3} and not the maximum over $l$.

\begin{proof}
\emph{Ranges.} On the left, $k \ge \kappa - 2 \ge n/2 - 2$, so $k \ge 99$; $k' \ge n - \kappa > n/3$, so $k' \ge 67$; and $k'/k \le (n+2)/(n-4) \le 1.1$. Hence $r < s_0$ gives $t_2 \le \frac12$ and $t_1 \le \frac{11}{20}$, and $s_0 \ge \lfloor n/6\rfloor \ge 33$. On the right, $k \ge n/2$, so $k \ge 101$; $k \le \lceil 2n/3\rceil$, so $k' \ge (n-5)/3 \ge 66$; $k'\le k$; and $k/k' \le 2.061$. The last bound uses that $k$ and $k'$ are integers (the bounds $k \le (2n+2)/3$ and $k' \ge (n-5)/3$ alone give only $2.0612$ at $n = 201$): writing $n = 3m + r$ with $r \in \{0,1,2\}$ and $m \ge 67$, we have $k \le \lceil 2n/3\rceil = 2m + r$ and $k' = n - 1 - k \ge m - 1$, so $k/k' \le (2m+2)/(m-1) \le 136/66 < 2.061$. Hence $r < s_0$ gives $t_1 \le \frac{3}{10}$ and $t_2 < 0.3\cdot 2.061 < \frac{31}{50}$, and $s_0 \ge \lfloor 0.15n\rfloor \ge 30$.

\emph{Domination.} Replace every coefficient of the polynomial $\EE_l[T_3(w^\mp_{s,l})] - 1$ in $(s,u_k,u_{k'},p_\theta,q_\theta)$ by its absolute value and evaluate it at $p_\theta = 1$, $q_\theta = \frac12$ and the largest values of $u_k = 1/k$, $u_{k'} = 1/k'$ allowed above. This gives a polynomial $\bar K(s)$ with nonnegative coefficients, of degree $15$ in $s$, that dominates the summands. By Lemma~\ref{lem:NB}, the left-hand side of (L) is at most $4.04\,T(s_0)$, where $T(m) \triangleq \sum_{s > m}(s+1)2^{-s-2}\big(\bar K(s) + 1\big)$; the same holds on the right with the corresponding $\bar K$.

\emph{Decay in $n$.} Since $\bar K$ has degree $15$ and nonnegative coefficients, the ratio of two consecutive terms of $T$ is at most $\frac{s+2}{2(s+1)}\big(\frac{s+1}{s}\big)^{15}$, which is at most $0.7945$ for $s \ge 34$ (its value at $s = 34$ is $0.79440\ldots$) and at most $0.8302$ for $s \ge 31$. Hence $T(m) \le T(m_0)\,\gamma^{m-m_0}$ with $(m_0,\gamma) = (33, 0.7945)$ on the left and $(30, 0.8302)$ on the right. Since $\gamma \le \big(\frac{m+1}{m+2}\big)^3$ for all $m \ge m_0$, induction gives $T(m) \le T(m_0)\big(\frac{m_0+1}{m+1}\big)^3$ for $m \ge m_0$. On the left, $n \le 6(s_0+1)$, so $\big(\frac{34}{s_0+1}\big)^3 \le \big(\frac{204}{n}\big)^3 = \big(\frac{204}{201}\big)^3\big(\frac{201}{n}\big)^3$. On the right, $s_0 + 1 \ge 0.15n$, so $\big(\frac{31}{s_0+1}\big)^3 \le \big(\frac{31}{30.15}\big)^3\big(\frac{201}{n}\big)^3$.

\emph{Exact evaluation.} $T(m_0)$ is computed in exact rational arithmetic, as a finite sum up to $s = 300$ plus a geometric bound on the rest. This gives the stated values of $C_L$ and $C_R$.
\end{proof}

\subsection{The quartic remainder on the right}\label{subsec:quartic}

On the right, \eqref{eq:T3} leaves the term $\frac{1}{24}\EE_s\EE_l[z^4e^{z_+}]$ over $s \le s_0 = \lfloor 3k/10\rfloor$. We bound it as follows.
\begin{enumerate}
\item \emph{$z_+ \le 0.145\,p_\theta s$.} We have $\alpha_r \le A_r/(1-t_1) \le p_\theta r u_k/(1-\varrho_1)$, and $\beta_r \ge \log(1+B_r) \ge B_r(1 - B_r/2) \ge 0.69\,B_r$ because $B_r \le 0.62 p_\theta$. With $j \triangleq s-l$ and $u_{k'} \ge u_k$,
\[
z_{s,l} \le p_\theta u_k\,\frac{j}{2}\Big[\frac{2s-j}{0.7} - 0.69\,j\Big] \le 0.4817\,p_\theta u_k s^2,
\]
where we used $\sum_{r=l}^{s-1}r=\frac{j(2s-j-1)}2$ and $\sum_{r<j}r=\frac{j(j-1)}2$ and dropped the resulting term $\frac{p_\theta u_k j}{2}(0.69-\frac1{0.7})\le0$; the maximum over $j$ is $(2/0.7)^2/\big(8(1/0.7 + 0.69)\big)$. Since $s u_k \le 0.3$, $z_+ \le 0.14451\,p_\theta s$.
\item \emph{$|z_{s,l}| \le W_1(s) + V_2(s)$.} Here $W_1(s) \triangleq p_\theta s^2\big(\frac{u_{k'}}2 - \frac{u_k}4\big) + q_\theta s u_k$ bounds the first-order part (a quadratic in $j$, using $u_{k'} \ge u_k$), and $V_2$ is obtained by summing over $r < s$ the bounds $|\alpha_r - A_r| \le A_r t_1\big(1 + \frac{t_1}{1-\varrho_1}\big) + \frac12A_r^2\big(1 + \frac{t_1}{1-\varrho_1}\big)^2$ ($r \ge 1$), $|\alpha_0 - A_0| \le 0.51\,q_\theta^2 u_k^2$, and $|\beta_r - B_r| \le B_r t_2\big(1 + \frac{t_2}{1-\varrho_2}\big) + \frac12B_r^2\big(1 + \frac{t_2}{1-\varrho_2}\big)^2$. In $V_2$, each $A_r$ is replaced by its upper bound $p_\theta r u_k$, so that all coefficients of $V_2$ are nonnegative.
\item \emph{Exponential moments.} With $\gamma \triangleq 0.145 p_\theta$, $e^{\gamma s} = \sum_{m \ge 0}\frac{(e^{\gamma}-1)^m}{m!}\,s(s-1)\cdots(s-m+1)$, $e^{\gamma} - 1 \le p_\theta(0.145 + 0.0122 p_\theta)$, and $\EE[s(s-1)\cdots(s-i+1)] \le \prod_{t<i}(1 + (1+t)\lambda) \le (i+1)!$ by~\eqref{eq:BB-moments}. The series is truncated at $m = 15$; its remainder is computed exactly as an expectation under $\mathrm{NB}(2,\frac12)$ minus its truncated part, with $e^{0.145} - 1 \le 0.15605$, and a geometric bound on the rest.
\end{enumerate}
\emph{Why upper bounds of the moments may be used.} Write $s^{\underline{i}} \triangleq s(s-1)\cdots(s-i+1)$. The polynomial $W_1$ has nonnegative coefficients in the basis $(s^{\underline{i}})_i$, because $s^2 = s^{\underline{2}} + s$ and $\frac{u_{k'}}2 - \frac{u_k}4 \ge 0$ (as $u_{k'} \ge u_k/2$); so has $V_2$, because $\sum_{r<s} r^{\underline{i}} = s^{\underline{i+1}}/(i+1)$; and products of the $s^{\underline{i}}$ are nonnegative combinations of them. Hence $(W_1 + V_2)^4 e^{\gamma s}$ is a nonnegative combination of the functions $s^{\underline{i}}(1+w)^s$ with $w = e^{\gamma} - 1 \ge 0$, and in its expectation each $\EE[s^{\underline{i}}(1+w)^s]$, or the tail of this expectation, may be replaced by any upper bound. The bounds used are rounded up from the exact values, which are given in closed form, under $\mathrm{NB}(2,\frac12)$, by
\[
\EE\big[s^{\underline{i}}(1+w)^s\big] = \frac{(i+1)!\,(1+w)^i}{(1-w)^{i+2}}, \qquad 0 \le w < 1,
\]
which follows by differentiating $\EE[v^s] = (2-v)^{-2}$ $i$ times.

This gives an explicit upper bound $\mathcal{Q}_4$ for the quartic term: a polynomial in $(u_k, u_{k'}, \lambda)$ with rational coefficients plus explicit rational constants.

\subsection{The certificates and the theorem}\label{subsec:cert}

On the left, put $k = \kappa - 1 - t$ with $t \in [0,1]$, which covers $k = \lfloor\kappa\rfloor - 1$; on the right, put $k = \kappa + t$ with $t \in [0,1]$, which covers $k = \lceil\kappa\rceil$. With $\mu \triangleq 1/n$, one has $k' = n - 1 - k$, $u_k = 3\mu(1+\lambda)/\mathfrak d_k$ and $u_{k'} = 3\mu(1+\lambda)/\mathfrak d_{k'}$, where $(\mathfrak d_k, \mathfrak d_{k'}) = \big((2+\lambda) - 3\mu(1+\lambda)(1+t),\ (1+2\lambda) + 3\mu(1+\lambda)t\big)$ on the left and $\big((2+\lambda) + 3\mu(1+\lambda)t,\ (1+2\lambda) - 3\mu(1+\lambda)(1+t)\big)$ on the right. All these denominators are positive for $\mu \le \frac{1}{201}$, $\lambda, t \in [0,1]$.

\begin{proposition}[Certificates]\label{prop:cert}
Multiply $M^-_k - C_L(201\mu)^3$ (left) and $-\big(M^+_k + \mathcal{Q}_4 + C_R(201\mu)^3\big)$ (right) by their positive denominators, and substitute the parametrization above. This gives two polynomials $F_L(\mu,\lambda,t)$ and $F_R(\mu,\lambda,t)$ with rational coefficients. Both are divisible by $\mu^2$. Let $G_L(u,\lambda,t)$ and $G_R(u,\lambda,t)$ be $F_L/\mu^2$ and $F_R/\mu^2$ written in the variable $u \triangleq 201\mu \in [0,1]$; they have degrees $(39,65,38)$ and $(48,124,47)$ in $(u,\lambda,t)$, and their Bernstein coefficients on $[0,1]^3$ are all strictly positive. In particular $F_L > 0$ and $F_R > 0$ on $\ocinterval{0}{\frac{1}{201}} \times [0,1] \times [0,1]$.
\end{proposition}

The vanishing of the terms of order $0$ and $1$ in $\mu$ reflects the cancellation of the first-order terms at $k=\kappa$ (Section~\ref{subsec:large-Q}). The statement about the Bernstein coefficients is a finite computation in exact rational arithmetic on two fixed polynomials; it does not depend on $n$ or $\theta$.

\begin{theorem}[Sign inequalities for $n \ge 201$]\label{thm:explicit}
For every integer $n \ge 201$ and every real $\theta \ge 1$, one has $J_k > 1$ for every integer $k \le \kappa - 1$ and $J_k < 1$ for every integer $k \ge \kappa$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:polya} it suffices to treat $k = \lfloor\kappa\rfloor - 1$ and $k = \lceil\kappa\rceil$. On the left, Lemmas~\ref{lem:cut}, \ref{lem:logbounds} and~\eqref{eq:T3} give $J_k - 1 \ge \sum_{s\le s_0}q_s\EE_l[T_3(w^-) - 1] - \sum_{s_0<s\le k}q_s \ge M^-_k - C_L(201/n)^3$ by Lemma~\ref{lem:tail-const}(L), and this is positive by Proposition~\ref{prop:cert}. On the right, the same lemmas, Section~\ref{subsec:quartic} and Lemma~\ref{lem:tail-const}(R) give $J_k - 1 \le M^+_k + \mathcal{Q}_4 + C_R(201/n)^3 < 0$.
\end{proof}

\begin{remark}\label{rem:explicit-status}
Apart from Proposition~\ref{prop:cert}, every step of the proof of Theorem~\ref{thm:explicit} is an inequality proved above, and all constants are rational numbers computed exactly. Proposition~\ref{prop:cert} concerns two fixed polynomials, independent of $n$ and $\theta$; its proof consists in computing their Bernstein coefficients on the box in exact rational arithmetic. The coefficients of $F_L/\mu^2$ and $F_R/\mu^2$, the program that derives them, and a checker of the sign of their Bernstein coefficients are published with the paper (Appendix~\ref{app:cert}).
\end{remark}

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:main} for $c = -1$, Corollary~\ref{cor:hyp}, and Proposition~\ref{prop:main-polya}}{Proof of the main theorem for c = -1}}

Part~(i) of Proposition~\ref{prop:main-polya} is Theorem~\ref{thm:polya}, and part~(i) of Theorem~\ref{thm:main} for $c = -1$ is Theorem~\ref{thm:unimodal}. Let $n \ge 3$ and $\theta \ge 1$. By Theorem~\ref{thm:explicit} if $n \ge 201$, and by Theorem~\ref{thm:small-n} if $3 \le n \le 200$, we have $J_k > 1$ for $k \le \kappa - 1$ and $J_k < 1$ for $k \ge \kappa$. By Lemma~\ref{lem:cell}, $Q_{k+1} < Q_k$ for $k \le \kappa - 1$ and $Q_{k+1} > Q_k$ for $k \ge \kappa$; hence every minimizer of $k \mapsto Q_k^{(n,\theta)}$ lies in $(\kappa - 1, \kappa + 1)$, and it equals $\kappa$ if $\kappa \in \mathbb{Z}$. This proves parts~(ii) and~(iii) of Proposition~\ref{prop:main-polya}. For Theorem~\ref{thm:main}\textup{(ii)} with $c=-1$, take $\theta = (N-n)/n \ge 1$ and apply Proposition~\ref{prop:K}, which uses Proposition~\ref{prop:subseq} and $\kappa = a\tau$. Corollary~\ref{cor:hyp} then follows by Proposition~\ref{prop:symmetry}, since both the target $(2N-n)/3$ and the step $d = N/\gcd(N,n)$ are invariant under $(N,K,n) \mapsto (N,N-K,N-n)$. The binomial and symmetric parts of Theorem~\ref{thm:main}\textup{(iii)} are Theorems~\ref{thm:binomial-known} and~\ref{thm:sym}.

\section{\texorpdfstring{The Beta-Binomial Distribution with $0<\rho<1$: All Sample Sizes}{The Beta-Binomial Distribution with 0 < rho < 1: All Sample Sizes}}\label{sec:weak}

This section proves Theorem~\ref{thm:main}\textup{(ii)} for the beta-binomial branch ($c>0$, $0<\rho<1$), writing $\theta = 1/\rho > 1$, $R_k = R_k^{(n,\theta)}$ and $\Delta_k = R_{k+1} - R_k$. By Lemma~\ref{lem:cell} and the strict monotonicity of $\widetilde J_k$ established in Theorems~\ref{thm:R-int} and~\ref{thm:R-real}, it suffices to prove
\begin{equation}\label{eq:weak-target-signs}
\Delta_{\lfloor\tilde\kappa\rfloor-1} < 0,
\qquad
\Delta_{\lceil\tilde\kappa\rceil} > 0 \quad\text{if }\lceil\tilde\kappa\rceil < n.
\end{equation}
The left inequality ensures strict decrease up to $\lfloor\tilde\kappa\rfloor$, and the right inequality ensures strict increase from $\lceil\tilde\kappa\rceil$ onward. When $\lceil\tilde\kappa\rceil = n - 1$, the right inequality follows directly from $R_{n-1} < R_n = 1$. For all remaining comparisons we have $k \ge 1$ and $k' \triangleq n - 1 - k \ge 1$. Setting $\delta \triangleq k - \tilde\kappa$, the two critical windows are
\begin{equation}\label{eq:weak-windows}
-2 < \delta \le -1 \quad\text{on the left},
\qquad
0 \le \delta < 1 \quad\text{on the right}.
\end{equation}
In what follows we prove the strict signs on the closures of these two intervals, which is stronger.

\paragraph{Reduction to a finite computation.} Section~\ref{sec:weak-analytic} expresses the sign of $\Delta_k$ via partial sums of length $L = 52$ in $(u_k, u_{k'}, \rho, \delta)$ together with uniform tail bounds. In the coordinates $(z, u_{k'}, \delta)$ with $z \triangleq k'/k$, the region $k, k' \ge L$ is mapped into a compact box whose face $u_{k'} = 0$ corresponds to the limit $n \to \infty$, while $k < L$ or $k' < L$ gives finitely many compact slices; outward-rounded interval arithmetic certifies each slice in finitely many bisections (Section~\ref{subsec:weak-cert}).

\paragraph{Notation.} Consistent with Section~\ref{sec:explicit}, we write $p_\theta \triangleq \theta/(\theta+1) = 1/(1+\rho)$ and $q_\theta \triangleq 1/(\theta+1) = \rho/(1+\rho) = 1 - p_\theta$, together with $\eta \triangleq 1 - \rho \in \oointerval{0}{1}$, $u_k \triangleq 1/k$, $u_{k'} \triangleq 1/k'$, $z \triangleq k'/k$, and cut-off $L \triangleq 52$. Notice that $1 - 2q_\theta = p_\theta \eta$.

\subsection{An exact expression for the sign}\label{sec:weak-analytic}

For $u = 1/m$ with a positive integer $m$, define
\[
\Pi_\ell(u) \triangleq \prod_{t=0}^{\ell-1}\frac{1 - t u}{1 - q_\theta(t+1)u} \quad (0 \le \ell \le m),
\qquad
\Pi_\ell(u) \triangleq 0 \quad (\ell > m),
\]
with the empty product $\Pi_0(u) \triangleq 1$. Set
\begin{equation}\label{eq:weak-weights}
w_s \triangleq \frac{(1/q_\theta)_s\, q_\theta^s}{s!},
\qquad
t_{i,j} \triangleq \frac{w_{i+j}}{i+j+1},
\qquad
Z_0 \triangleq \sum_{s\ge 0} w_s.
\end{equation}
The cell identity (Lemma~\ref{lem:cell}) gives $\widetilde J_k = \mathcal{N}/\mathcal{D}$, where
\begin{equation}\label{eq:weak-discrete}
\mathcal{N} \triangleq \sum_{i,j\ge 0} t_{i,j}\,\Pi_i(u_k)\Pi_j(u_{k'}),
\qquad
\mathcal{D} \triangleq \sum_{s\ge 0} w_s\,\Pi_s(u_k) > 0.
\end{equation}
Indeed, expanding the integer powers in Lemma~\ref{lem:cell} with $A \sim \mathrm{Gamma}(k\theta)$ and $Z \sim \mathrm{Gamma}(1/q_\theta)$ (both of unit rate), the normalized coefficient from $(A + \xi Z)^k$ is
\[
\binom{k}{i}\frac{(k\theta)_{k-i}}{(k\theta)_k} = \frac{q_\theta^i\,\Pi_i(u_k)}{i!},
\]
and the second power gives the analogous coefficient in $(k', j)$. Integrating over the uniform split $\xi$ contributes $i!j!/(i+j+1)!$, while $\EE[Z^{i+j}] = (1/q_\theta)_{i+j}$; the denominator comes from $(A + Z)^k$ without the split.

Define $F \triangleq \mathcal{N} - \mathcal{D}$, whose sign is opposite to that of $\Delta_k$. To preserve the factor $\eta = 1 - \rho$ near $\rho = 1$, apply the rising-factorial Vandermonde identity:
\begin{equation}\label{eq:weak-geometric}
\sum_{\ell=0}^{m} q_\theta^\ell\,\Pi_\ell(1/m)
= \frac{(m\theta+1)_m}{(m\theta)_m} = \frac{1}{p_\theta},
\end{equation}
since the $\ell$-th summand equals $\binom{m}{\ell}(1)_\ell(m\theta)_{m-\ell}/(m\theta)_m$. Because $\sum_{\ell\ge 0} q_\theta^\ell = 1/p_\theta$, the geometric-weighted sum of $\Pi_\ell(1/m) - 1$ vanishes. Setting
\[
V_{i,j} \triangleq \frac{t_{i,j} - q_\theta^j t_{i,0}}{\eta},
\]
the ratio of consecutive terms in~\eqref{eq:weak-weights} yields the recurrence
\begin{equation}\label{eq:weak-v-recurrence}
\frac{t_{i,j+1}}{t_{i,j}} = q_\theta + \frac{p_\theta \eta}{i+j+2},
\qquad
V_{i,0} = 0,
\qquad
V_{i,j+1} = q_\theta V_{i,j} + \frac{p_\theta\, t_{i,j}}{i+j+2},
\end{equation}
which extends continuously to $\eta = 0$. Substituting~\eqref{eq:weak-geometric} into the second sum of $F$ gives
\begin{equation}\label{eq:weak-split}
F = \sum_{i,j\ge 0} t_{i,j}\big(\Pi_i(u_k) - \Pi_{i+j}(u_k)\big)
  + \eta \sum_{i,j\ge 0} V_{i,j}\,\Pi_i(u_k)\big(\Pi_j(u_{k'}) - 1\big).
\end{equation}

\subsubsection{Subtracting the terms of first order}

For integers $t, \ell \ge 0$, define
\begin{align*}
h_t &\triangleq q_\theta(t+1) - t, &
\widehat{B}_\ell &\triangleq \frac{q_\theta\ell(\ell+1) - \ell(\ell-1)}{2},\\
\widehat{D}_\ell(u) &\triangleq \frac{\Pi_\ell(u) - 1}{u}, &
\widehat{C}_\ell(u) &\triangleq \frac{\Pi_\ell(u) - 1 - u\widehat{B}_\ell}{u^2}.
\end{align*}
Then $\widehat{B}_\ell = \sum_{t<\ell} h_t$. Starting from $\widehat{C}_0 = 0$, the update for $t + 1 \le m$ is
\begin{equation}\label{eq:weak-c-recurrence}
\widehat{C}_{t+1}(u) = \frac{(1 - tu)\widehat{C}_t(u) + h_t\big(q_\theta(t+1) + \widehat{B}_t\big)}{1 - q_\theta(t+1)u},
\qquad
\widehat{D}_t(u) = \widehat{B}_t + u\widehat{C}_t(u),
\end{equation}
obtained by multiplying $\Pi_t$ by $1 + h_t u/(1 - q_\theta(t+1)u)$ and collecting the coefficient of $u^2$. This recurrence evaluates the continuous extensions at $u = 0$ for any fixed index. When $\ell > m$ at $u = 1/m$, the truncation $\Pi_\ell = 0$ gives $\widehat{D}_\ell = -1/u$ and $\widehat{C}_\ell = -(1 + u\widehat{B}_\ell)/u^2$.

Let $S$ have distribution $w_s/Z_0$ and, given $S = s$, let $I_0$ be uniform on $\{0,\dots,s\}$. Its conditional first two factorial moments are $s/2$ and $s(s-1)/3$, while the generating function of $S$ is $\{p_\theta/(1 - q_\theta v)\}^{1/q_\theta}$, so that $\EE[S] = 1/p_\theta$ and $\EE[S(S-1)] = (1+q_\theta)/p_\theta^2$. Hence
\begin{align*}
\frac{1}{Z_0}\sum_{i,j\ge 0} t_{i,j}(\widehat{B}_i - \widehat{B}_{i+j})
&= \frac{2 - q_\theta}{6p_\theta} = \frac{2 + \rho}{6},\\
\frac{1}{Z_0}\sum_{i,j\ge 0} t_{i,j}\widehat{B}_j
&= \frac{2q_\theta - 1}{6p_\theta} = -\frac{\eta}{6}.
\end{align*}
We also have $\sum_{j\ge 0} q_\theta^j \widehat{B}_j = 0$ by the first two factorial moments of the geometric weights, so $\sum_{i,j\ge 0} V_{i,j}\widehat{B}_j = -Z_0/6$. Substituting these evaluations into~\eqref{eq:weak-split} yields the exact identity
\begin{equation}\label{eq:weak-f}
F = Z_0\left(\frac{2+\rho}{6}u_k - \frac{\eta u_{k'}}{6}\right)
  + u_k^2 E_1 + \eta u_k u_{k'} E_2 + \eta u_{k'}^2 E_3,
\end{equation}
where
\begin{equation}\label{eq:weak-E}
E_1 \triangleq \sum_{i,j\ge 0} t_{i,j}\big(\widehat{C}_i(u_k) - \widehat{C}_{i+j}(u_k)\big),
\quad
E_2 \triangleq \sum_{i,j\ge 0} V_{i,j}\widehat{D}_i(u_k)\widehat{B}_j,
\quad
E_3 \triangleq \sum_{i,j\ge 0} V_{i,j}\Pi_i(u_k)\widehat{C}_j(u_{k'}).
\end{equation}

The certificate evaluates the scaled quantity $n k' F$. Writing $z \triangleq k'/k$, the relations $2 + \rho = 3(k - \delta)/n$ and $\eta = 3(k' + 1 + \delta)/n$ cancel the two first-order terms identically and give
\begin{equation}\label{eq:weak-sign-test}
n k' F = -\frac{1 + (1+z)\delta}{2} Z_0 + \omega_1 E_1 + \omega_3 (z E_2 + E_3),
\end{equation}
with $\omega_1 \triangleq z\{1 + (1+u_{k'})z\}$ and $\omega_3 \triangleq 3\{1 + (1+\delta)u_{k'}\}$. Note in particular that the factor $\eta$ in~\eqref{eq:weak-split} keeps the coefficient of $E_3$,
\[
n k' \eta u_{k'}^2 = \frac{n\eta}{k'} = \frac{3(k' + 1 + \delta)}{k'},
\]
bounded as $k \to \infty$ with $k'$ fixed. The recurrences and tail bounds below therefore yield valid enclosures all the way to $u_k = 0$ or $u_{k'} = 0$.

\subsubsection{An explicit infinite-tail bound}

For $u = 1/m$ and every integer $\ell \ge 1$, we have the uniform bounds
\begin{equation}\label{eq:weak-coefficient-bounds}
0 \le \Pi_\ell(u) \le 2,
\qquad
|\widehat{B}_\ell| \le \ell^2,
\qquad
|\widehat{D}_\ell(u)| \le 4\ell^2,
\qquad
|\widehat{C}_\ell(u)| \le 5\ell^4.
\end{equation}
Indeed, for $\ell \le m$, the factor $t = 0$ in $\Pi_\ell$ is at most $2$ and all subsequent factors lie in $[0,1]$; each denominator $1 - q_\theta(t+1)u$ is at least $1/2$, and $|h_t| \le t+1$. From the product definition,
\[
\widehat{D}_{t+1} - \widehat{D}_t = \frac{h_t \Pi_t}{1 - q_\theta(t+1)u},
\qquad
\widehat{C}_{t+1} - \widehat{C}_t = \frac{h_t\big(q_\theta(t+1) + \widehat{D}_t\big)}{1 - q_\theta(t+1)u},
\]
so $|\widehat{D}_\ell| \le 2\ell(\ell+1)$ and $|\widehat{C}_{t+1} - \widehat{C}_t| \le (t+1)^2(1+4t)$; summing and using $\sum_{t<\ell}(t+1)^3 \le \ell^4$ proves the bound on $\widehat{C}_\ell$. For $\ell > m$, the bounds follow directly from the truncation formulas and $1/u = m < \ell$. The bound on $\widehat{B}_\ell$ is immediate from $\sum_{t<\ell} h_t$.

Since $0 \le q_\theta \le 1/2$, equation~\eqref{eq:weak-weights} gives $w_s \le (s+1)2^{-s}$ and $t_{i,j} \le 2^{-(i+j)}$, and induction on~\eqref{eq:weak-v-recurrence} yields $0 \le V_{i,j} \le j\,2^{-(i+j)}$. At fixed $s = i+j \ge 1$, the sum of absolute values of the summands in each $E_\ell$ ($\ell = 1,2,3$) is thus at most $20 s^6 2^{-s}$. Take $L = 52$; for $s \ge L+1$, the ratio of consecutive terms $s^6 2^{-s}$ is at most $3/5$. Denoting by $E_\ell^{[L]}$ and $Z_0^{[L]}$ the partial sums over $i+j \le L$ (resp.\ $s \le L$), we obtain
\begin{equation}\label{eq:weak-tail}
\big|E_\ell - E_\ell^{[L]}\big| \le \varepsilon_L \triangleq 50(L+1)^6\,2^{-L-1} \quad (\ell = 1,2,3),
\qquad
0 \le Z_0 - Z_0^{[L]} \le (L+3)\,2^{-L}.
\end{equation}

\subsection{A single interval certificate}\label{subsec:weak-cert}

The certificate uses the coordinates $z = k'/k$, $u_{k'} = 1/k'$ and $\delta = k - \tilde\kappa$, in terms of which
\begin{equation}\label{eq:weak-certificate-coordinates}
u_k = z u_{k'},
\qquad
\eta = \frac{3\big(z + (1+\delta)u_k\big)}{1 + u_k + z},
\qquad
\rho = 1 - \eta.
\end{equation}
The identity $k(1-\rho) = (2+\rho)(k'+1) + 3\delta$ together with $\delta \ge -2$ implies $2k' \le k + 4$. Set $L = 52$ as in~\eqref{eq:weak-tail} and $z_L \triangleq (L+4)/(2L)$.

\begin{lemma}[Exact interval certificate]\label{lem:weak-certified-all}
For every pair of positive integers $k, k'$, with $n = k + k' + 1$, and every $0 < \rho < 1$, one has $F > 0$ when $-2 \le \delta \le -1$, and $F < 0$ when $0 \le \delta \le 1$.
\end{lemma}

\begin{proof}
For each of the two closed intervals of $\delta$, we cover the parameter space by three families of domains, according to whether $k$ and $k'$ lie below $L$:
\begin{enumerate}
\item for $k, k' \ge L$, take $0 \le z \le z_L$ and $0 \le u_{k'} \le 1/L$;
\item for $k \ge L$ and $1 \le k' < L$, fix $u_{k'} = 1/k'$ and take $0 \le z \le \min(z_L, k'/L)$;
\item for $1 \le k < L$, take each $1 \le k' \le \lfloor(k+4)/2\rfloor$ and fix $z = k'/k$, $u_{k'} = 1/k'$.
\end{enumerate}
These bounds follow from $2k' \le k + 4$ and $u_k = 1/k$. The domain specifies how the first $L$ factors are computed in~\eqref{eq:weak-c-recurrence}: whenever $k$ or $k'$ is fixed below $L$, the coefficients past that index use the explicit truncation formulas.

The checker described in Appendix~\ref{app:cert} evaluates the finite sums in~\eqref{eq:weak-sign-test} using~\eqref{eq:weak-v-recurrence} and~\eqref{eq:weak-c-recurrence}, and incorporates the tail bounds~\eqref{eq:weak-tail}: $[0,(L+3)2^{-L}]$ is added to $Z_0^{[L]}$, $[-\varepsilon_L, \varepsilon_L]$ to $E_1^{[L]}$, and the symmetric interval of radius equal to the upper endpoint of $(1+z)\varepsilon_L$ to $zE_2^{[L]} + E_3^{[L]}$. For domains with $k \ge L$, the enclosure of $u_k$ is intersected with $[0, 1/L]$, and on every domain the enclosure of $\eta$ is intersected with $[0,1]$; a box is declared empty if either intersection is empty.

All interval endpoints lie in $2^{-40}\mathbb{Z}$, and every arithmetic operation rounds outward in exact integer arithmetic. Denoting by $[\underline H_B, \overline H_B]$ the resulting enclosure of $nk'F$ on a box $B$, the checker verifies $\underline H_B > 0$ on the left and $\overline H_B < 0$ on the right. Undecided boxes are bisected and both closed halves are checked recursively, up to a cap of $30$ bisections. The verified cover consists of $19\,609$ terminal boxes across $1\,608$ cases ($10\,910$ positive and $13$ empty on the left; $8\,518$ negative and $168$ empty on the right), with a maximum bisection depth of $15$ ($15$ for $k,k'\ge L$, $10$ for $k\ge L>k'$, and $5$ for $k<L$). Because these boxes cover all admissible $(k, k', \rho, \delta)$ and $nk' > 0$, the certified signs of $nk'F$ establish the required signs of $F$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(ii)} for $0 < \rho < 1$]
Use the critical ranges~\eqref{eq:weak-windows}. Whenever $k' \ge 1$, Lemma~\ref{lem:weak-certified-all} gives the required strict sign of $F$, hence the opposite sign of $\Delta_k$. The right comparison at $k = n - 1$ follows directly from $R_{n-1} < R_n = 1$. The reduction at the start of Section~\ref{sec:weak} then yields $|m^\star - m_\rho| < 1$ and uniqueness when $m_\rho \in \mathbb{Z}$.
\end{proof}

\section{The Exact Minimizer for Large Samples}\label{sec:finer}

This section proves Theorem~\ref{thm:exact-min} by a second-order expansion of $J_k$, and applies the same expansion to the interpolating family for $\theta<1$.

\subsection{A second-order expansion}\label{subsec:large-Q}

In this subsection $\theta\ge1$ is real, and $\hat a_k$, $\hat c_{k'}$, $W$ and $\xi$ are those of~\eqref{eq:tilt}.

\begin{lemma}[Uniform remainder]\label{lem:rem}
Let $S_1(l) \triangleq \frac{l(l+1)}{2\Theta} - \frac{l(l-1)}{2}$, $S_2(l) \triangleq \frac{l(l+1)(2l+1)}{12\Theta^2} - \frac{(l-1)l(2l-1)}{12}$, $A_1(u) \triangleq \EE S_1(L) = \frac{u(2-\theta u)}{2\Theta}$ and $A_2(u) \triangleq \EE[S_2(L) + \frac{1}{2}S_1(L)^2]$, and define $C_1$, $C_2$ in the same way from $\sigma_l$ (so that $C_1(u) = -\frac{\theta u^2}{2\Theta}$). There is an absolute constant $c_0$ such that for all $\theta \ge 1$, $u \ge 0$ and $k, k' \ge 1$,
\[
\Big|\hat a_k(u) - 1 - \frac{A_1(u)}{k} - \frac{A_2(u)}{k^2}\Big| \le \frac{c_0(1+u)^{12}}{k^3},
\qquad
\Big|\hat c_{k'}(u) - 1 - \frac{C_1(u)}{k'} - \frac{C_2(u)}{k'^2}\Big| \le \frac{c_0(1+u)^{12}}{k'^3}.
\]
\end{lemma}

\begin{proof}
We treat $\pi_l(k)$; the case of $\sigma_l(k')$ is identical (with $r/k'$ and $r/(\Theta k')$, and the bound $\sigma_l \le 1$). Put $E_l \triangleq \pi_l(k) - 1 - S_1(l)/k - (S_2(l) + \frac{1}{2}S_1(l)^2)/k^2$; all constants below are absolute.

\emph{Case $l \le k/2$.} For $0 \le r < l$ we have $r/k \le \frac12$ and $(r+1)/(\Theta k) \le \frac14$. Since $\log(1-z) = -z - \frac{z^2}{2} + \varrho(z)$ with $|\varrho(z)| \le \frac{8}{3}z^3$ for $0 \le z \le \frac12$,
\[
x \triangleq \log\pi_l(k) = \sum_{r<l}\Big[\log\Big(1-\frac{r}{k}\Big) - \log\Big(1-\frac{r+1}{\Theta k}\Big)\Big] = \frac{S_1}{k} + \frac{S_2}{k^2} + \varrho,
\qquad
|\varrho| \le \frac{6\,l^4}{k^3}.
\]
We also have $|S_1| \le l^2$ and $|S_2| \le l^3$, so $|x| \le 8(1+l)^4/k$ (using $l \le k$). With $\eta \triangleq x - S_1/k = S_2/k^2 + \varrho$ we have
\[
E_l = \Big(e^x - 1 - x - \frac{x^2}{2}\Big) + \varrho + \frac{1}{2}\,\eta\Big(\frac{2S_1}{k} + \eta\Big).
\]
Since $x \le \log 2$, the first bracket is at most $|x|^3/3 \le 200(1+l)^{12}/k^3$ in absolute value, and the remaining terms are at most $c(1+l)^8/k^3$ because $|\eta| \le 7(1+l)^4/k^2$. Hence $|E_l| \le c(1+l)^{12}/k^3$.

\emph{Case $l > k/2$.} Here $|E_l| \le 2 + l^2 + 2(1+l)^4 \le 5(1+l)^4(2l/k)^3 \le 40(1+l)^7/k^3$.

Finally, $\hat a_k(u) - 1 - A_1(u)/k - A_2(u)/k^2 = \EE[E_L]$ with $L \sim \mathrm{Poisson}(u)$, and $\EE(1+L)^{12} \le c(1+u)^{12}$. No constant depends on $\Theta \ge 2$.
\end{proof}

\begin{proposition}[Second-order expansion]\label{prop:exp}
Uniformly in $\theta \ge 1$ and $k, k' \ge 1$, with $\varepsilon \triangleq \frac{1}{k} + \frac{1}{k'}$,
\[
J_k = 1 + \frac{2\theta+1}{6\theta k} - \frac{\theta+2}{6\theta k'}
- \frac{\frac{(2\theta+1)(11\theta^2+11\theta-2)}{k^2} + \frac{(\theta+2)(9\theta^2+8\theta+3)}{kk'} - \frac{(\theta+2)(13\theta^2+21\theta+6)}{k'^2}}{120\,\theta^2(\theta+1)} + O(\varepsilon^3).
\]
\end{proposition}

\begin{proof}
Insert Lemma~\ref{lem:rem} into~\eqref{eq:tilt}. All neglected terms are bounded by $c\,\varepsilon^3(1+W)^{24}$, thanks to $|\hat a_k| \le 2$ and $|\hat c_{k'}| \le 1$, and $\EE(1+W)^{24}$ is bounded uniformly in $\theta \ge 1$ because $\EE W^q = (\theta+1)_q/\theta^q$. The denominator of~\eqref{eq:tilt} is at least $\EE e^{-W} = (\theta/(\theta+1))^{\theta+1} \ge \frac14$. The coefficients follow from the moments $\EE[\xi^pW^q] = \frac{1}{p+1}\frac{(\theta+1)_q}{\theta^q}$. Explicitly, $A_2(u) = \frac{u(3\theta^2u^3 + 8\theta^2u^2 - 20\theta u^2 - 36\theta u + 24u + 24)}{24\Theta^2}$, $C_2(u) = \frac{\theta u^2(3\theta u^2 + 8\theta u - 8u - 12)}{24\Theta^2}$, and
\begin{gather*}
\EE A_1(\xi W) = -\tfrac{\theta-1}{6\theta},\quad
\EE A_1(W) = -\tfrac12,\quad
\EE C_1((1-\xi)W) = -\tfrac{\theta+2}{6\theta},\quad
\EE A_2(W) = \tfrac{11\theta^2+11\theta+2}{24\theta\Theta},\\
\EE A_2(\xi W) = \tfrac{(\theta-1)(13\theta^2+5\theta-2)}{120\theta^2\Theta},\quad
\EE C_2((1-\xi)W) = \tfrac{(\theta+2)(13\theta^2+21\theta+6)}{120\theta^2\Theta},\\
\EE\big[A_1(\xi W)C_1((1-\xi)W)\big] = \tfrac{(\theta-1)(\theta+2)(\theta+3)}{120\theta^2\Theta}.
\end{gather*}
Dividing the expansion of the numerator by that of the denominator gives the stated coefficients; the constant term equals $1$.
\end{proof}

\begin{theorem}[Localization for large samples]\label{thm:large-n}
There is an absolute constant $n_0$ such that, for every real $\theta \ge 1$ and every $n \ge n_0$, $J_k > 1$ for all integers $k \le \kappa - 1$ and $J_k < 1$ for all integers $k \ge \kappa$. In particular, for $n\ge n_0$, parts~\textup{(ii)} and~\textup{(iii)} of Proposition~\ref{prop:main-polya}, and Theorem~\ref{thm:main}\textup{(ii)} for $c=-1$, hold without computer assistance.
\end{theorem}

\begin{proof}
Put $k = \kappa + \delta$ and $k' = n - 1 - \kappa - \delta$ with $\delta \in [-2,1]$. For $k = \kappa$ and $k' = n - \kappa$ the first-order terms of Proposition~\ref{prop:exp} cancel exactly, since $\frac{2\theta+1}{6\theta\kappa} = \frac{\theta+2}{6\theta(n-\kappa)} = \frac{\theta+1}{2\theta n}$; hence, for $k = \kappa + \delta$ and $k' = n - 1 - \kappa - \delta$, the first-order part is $O(n^{-2})$, and expanding all terms in $1/n$ gives, uniformly in $\theta \ge 1$ and $\delta \in [-2,1]$,
\[
J_k - 1 = \frac{c(\delta)}{n^2} + O(n^{-3}),
\qquad
c(\delta) \triangleq -\frac{3(\theta+1)^3\,(30\theta\delta + 17\theta - 2)}{20\,\theta^2(\theta+2)(2\theta+1)}.
\]
For $k = \lfloor\kappa\rfloor - 1$ we have $\delta \le -1$, hence $c(\delta) \ge c(-1) = \frac{3(\theta+1)^3(13\theta+2)}{20\theta^2(\theta+2)(2\theta+1)}$, a positive continuous function of $\theta \ge 1$ with limit $\frac{39}{40}$ at infinity. For $k = \lceil\kappa\rceil$ we have $\delta \ge 0$, hence $c(\delta) \le c(0) = -\frac{3(\theta+1)^3(17\theta-2)}{20\theta^2(\theta+2)(2\theta+1)}$, a negative continuous function with limit $-\frac{51}{40}$. Thus both inequalities hold for $n \ge n_0$, and Proposition~\ref{prop:K} (with $\theta = b/a \ge 1$ and $n = ga$) gives the consequences.
\end{proof}

The zero of $c$ is $\delta_0=-\frac12-\frac{\theta-1}{15\theta}$. It is the second-order shift of the crossing point of $k\mapsto Q_{k+1}-Q_k$ and produces the correction in Theorem~\ref{thm:exact-min}.

\subsection{Proof of Theorem~\ref{thm:exact-min}}\label{sec:exact-min}

\begin{lemma}[No ties at the threshold]\label{lem:noties}
Let $\gcd(a,d) = 1$, $d \ge 2a$, and $\tau^\star \triangleq \tau - \frac12 - \frac{d-2a}{15a(d-a)}$. If $\tau^\star \in \mathbb{Z}$ for some $g$, then $(a,d) = (1,2)$.
\end{lemma}

\begin{proof}
Since $\tau - \frac12 \in \frac{1}{6d}\mathbb{Z}$, we would need $\frac{2d(d-2a)}{5a(d-a)} \in \mathbb{Z}$. From $\gcd(a,d) = 1$ we get $a \mid 2(d-2a)$, hence $a \mid 2d$ and $a \mid 2$. Since $d \equiv a$ and $d - 2a \equiv -a \pmod{d-a}$ and $\gcd(a,d-a) = 1$, we get $(d-a) \mid 2a^2$, hence $(d-a) \mid 2$. This leaves $(a,d) \in \{(1,2),(1,3)\}$, and for $(1,3)$ the ratio equals $3/5$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exact-min}]
We show that $j^\star=\lceil\tau^\star\rceil$ for large $g$. Since $\tau^\star\notin\mathbb{Z}$ by Lemma~\ref{lem:noties}, this is $\lfloor\tau^\star+1\rfloor$, and $K^\star=j^\star d$ is the stated value.

Let $\theta = b/a$ and $S_j \triangleq q_{j+1} - q_j = \sum_{i=0}^{a-1}D_{ja+i}(1 - J_{ja+i})$. By Theorem~\ref{thm:large-n}, $S_j < 0$ for $j \le \lfloor\tau\rfloor - 1$ and $S_j > 0$ for $j \ge \lceil\tau\rceil$. If $\tau \in \mathbb{Z}$, then $j^\star = \tau = \lceil\tau^\star\rceil$ because $\tau^\star \in \ocinterval{\tau - 1}{\tau - \frac12}$. Otherwise it remains to determine the sign of $S_{\lfloor\tau\rfloor}$, whose indices satisfy $k = \kappa + x$ with $|x| \le a$. The proof of Theorem~\ref{thm:large-n} gives $J_{\kappa+x} - 1 = c(x)/n^2 + O_a(n^{-3})$ uniformly for $|x| \le a$, where $c$ is affine with negative slope and zero $\delta_0$. Moreover, extending $\log D_k$ to real $k$ through the closed form of Lemma~\ref{lem:cell},
\begin{align*}
\frac{d}{dk}\log D_k &= \big[\psi(n-k) - \psi(k+2)\big]
 + \Theta\big[\psi((k+1)\Theta) - \psi(k'\Theta+1)\big]\\
&\quad - \theta\big[\psi((k+1)\theta) - \psi(k'\theta+1)\big]
 = O\Big(\frac1n\Big),
\end{align*}
since $\psi(z) = \log z + O(1/z)$ and the logarithmic terms cancel. Hence
\[
S_{\lfloor\tau\rfloor} = -\frac{D}{n^2}\Big[a\,c(\bar x) + O_a\Big(\frac1n\Big)\Big],
\qquad
\bar x \triangleq a\lfloor\tau\rfloor + \frac{a-1}{2} - \kappa,
\]
for some $D > 0$, because $c$ is affine. As $\kappa = a\tau$, we have $\bar x - \delta_0 = a(\lfloor\tau\rfloor - \tau^\star)$. When $g$ varies, $\tau^\star$ takes finitely many values modulo $1$ (since $\tau$ is periodic modulo $1$ in $g$), none of which is an integer by Lemma~\ref{lem:noties}; hence $|\lfloor\tau\rfloor - \tau^\star|$ is bounded below by a constant $\eta_0(a,d) > 0$. Therefore, for $g$ large, $S_{\lfloor\tau\rfloor} > 0$ if and only if $\lfloor\tau\rfloor > \tau^\star$, i.e., $j^\star = \lceil\tau^\star\rceil$, and the strict inequalities give uniqueness.
\end{proof}

\begin{remark}[Finite $g$]\label{rem:candidate-mstar}
The rule of Theorem~\ref{thm:exact-min} is not exact for small $g$: for $(N,n)=(52,4)$ it gives $m=3$, whereas the minimizer is $m^\star=2$. The next correction is expected to be of order $1/g$, and a heuristic computation proposes to subtract $\frac{3(1-2f)}{8(2-f)(1+f)g}$ inside the floor. This is not exact either: for $(N,n)=(80,4)$ the minimizer is $m^\star=3$, whereas the corrected rule gives $2$. We compared the rules with the minimizer, computed in exact arithmetic, for the $6471$ pairs $(N,n)$ with $N\le260$, $2n<N$, and $\gcd(N,n)\ge2$. The admissible mean nearest to $m_\rho$ is not the unique minimizer for $124$ of them, the rule of Theorem~\ref{thm:exact-min} fails for $63$ in the same sense, and the corrected rule for $10$.
\end{remark}

\subsection{\texorpdfstring{The interpolating family for $\theta<1$}{The interpolating family for theta < 1}}\label{sec:other}

For $\theta<1$ the sequence $(Q_k)$ no longer comes from sampling without replacement with $2n\le N$, and the location of its minimizer changes.

\begin{theorem}[The interpolating family for $\theta<1$]\label{thm:other-theta}
\begin{enumerate}
\item[\textup{(i)}] Let $0 < \theta < 1$ be fixed. If $\theta \ge 2/17$, there is $n_0(\theta)$ such that parts~\textup{(ii)} and~\textup{(iii)} of Proposition~\ref{prop:main-polya} hold for every $n \ge n_0(\theta)$. If $\theta < 2/17$, then for all sufficiently large $n$ such that $\kappa \in \mathbb{Z}$ we have $Q_{\kappa+1}^{(n,\theta)} < Q_\kappa^{(n,\theta)}$. If $\theta \le 2/47$, then every minimizer satisfies $k^\star \ge \kappa+1$ for all sufficiently large $n$.
\item[\textup{(ii)}] Let $n \ge 2$. As $\theta \to 0^+$, $1 - Q_k^{(n,\theta)} = \theta\,k(H_n - H_k) + O_n(\theta^2)$ for every $k \in \{0,\dots,n\}$. The map $k \mapsto k(H_n - H_k)$ has a unique maximizer $k_0(n) = \min\{k : H_n - H_k < 1\}$, which satisfies $|k_0(n) - n/e| < 1$, and there is $\theta_0(n) > 0$ such that, for $0 < \theta < \theta_0(n)$, $k_0(n)$ is the unique minimizer of $k \mapsto Q_k^{(n,\theta)}$.
\end{enumerate}
\end{theorem}

\subsubsection{\texorpdfstring{Fixed $\theta$}{Fixed theta}}

\begin{lemma}[Remainder for fixed $\theta$]\label{lem:rem-theta}
Let $\theta > 0$ be fixed and $C_\theta \triangleq ((\theta+1)/\theta)^{\lceil 1/\theta\rceil}$. Then $0 \le \hat a_k \le C_\theta$, $0 \le \hat c_{k'} \le 1$, and the two inequalities of Lemma~\ref{lem:rem} hold for all $u \ge 0$ and $k, k' \ge 1$ with $c_0$ replaced by a constant $c_\theta$ depending only on $\theta$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:rem} uses $\theta \ge 1$ only through the following points, which we replace. (a) For $0 \le r < l \le k$ the denominator $\Theta k - r - 1$ is at least $\Theta k - k = \theta k > 0$, so each factor of $\pi_l(k)$ is at most $\Theta/\theta$, and it is at most $1$ when $\theta r \ge 1$; as exactly $\lceil 1/\theta\rceil$ integers $r \ge 0$ satisfy $\theta r < 1$, we get $0 \le \pi_l(k) \le C_\theta$ and $0 \le \hat a_k \le C_\theta$. Every factor of $\sigma_l(k')$ is at most $1$ for every $\theta > 0$. (b) In the case $l \le k/2$ we still have $r/k \le \frac12$ and $(r+1)/(\Theta k) \le \frac12$, which is all that the logarithmic bound requires, and $|S_1| \le l^2$, $|S_2| \le l^3$ hold for every $\Theta \ge 1$. (c) The bound $x \le \log 2$ becomes $x \le \log C_\theta$, so that $|e^x - 1 - x - x^2/2| \le C_\theta|x|^3/6$. (d) In the case $l > k/2$, $|E_l| \le C_\theta + l^2 + 2(1+l)^4$. The rest of the proof is unchanged.
\end{proof}

\begin{proposition}[Expansion for fixed $\theta$]\label{prop:exp-theta}
For every fixed $\theta > 0$, the expansion of Proposition~\ref{prop:exp} holds with $O(\varepsilon^3)$ replaced by $O_\theta(\varepsilon^3)$.
\end{proposition}

\begin{proof}
The proof of Proposition~\ref{prop:exp} applies with Lemma~\ref{lem:rem-theta} in place of Lemma~\ref{lem:rem}: the neglected terms are bounded by $c_\theta\,\varepsilon^3(1+W)^{24}$, $\EE(1+W)^{24} < \infty$, the denominator of~\eqref{eq:tilt} is at least $\EE e^{-W} = (\theta/(\theta+1))^{\theta+1} > 0$, and the moment formulas $\EE[\xi^pW^q] = \frac{1}{p+1}\frac{(\theta+1)_q}{\theta^q}$ hold for every $\theta > 0$.
\end{proof}

\begin{theorem}[Exact minimizer of the interpolating family]\label{thm:exact-Q}
Fix a rational $\theta>0$ with $\theta\ne1$. Put
\[
r_n\triangleq\kappa+\frac{2-17\theta}{30\theta},
\qquad \Psi(\theta)\triangleq313\theta^4+1170\theta^3+769\theta^2+120\theta-212.
\]
There exists $n_1(\theta)$ such that, for $n\ge n_1(\theta)$, the minimizer is unique. It is $\lceil r_n\rceil$ when $r_n$ is nonintegral. When $r_n$ is an integer it is $r_n+1$ if $(1-\theta)\Psi(\theta)>0$, and $r_n$ if $(1-\theta)\Psi(\theta)<0$.
\end{theorem}

\begin{proof}
For fixed $\theta>0$ and bounded $\delta=k-\kappa$, Proposition~\ref{prop:exp-theta} gives
\[
J_k - 1 = \frac{c(\delta)}{n^2} + O_\theta(n^{-3}),
\qquad
c(\delta) = -\gamma(\theta)\,(30\theta\delta + 17\theta - 2),
\qquad
\gamma(\theta) \triangleq \frac{3(\theta+1)^3}{20\theta^2(\theta+2)(2\theta+1)} > 0.
\]
The equation $c(\delta)=0$ holds at $\delta_0=(2-17\theta)/(30\theta)$. It remains to compare $Q_{r_n}$ and $Q_{r_n+1}$ when $r_n$ is an integer.

\emph{Third order at the crossing.}
For $\pi_l(k)$ in~\eqref{eq:tilt}, the coefficient of $k^{-j}$ in the logarithm is
\[
S_j(l)=\frac{1}{j}\sum_{h=0}^{l-1}
    \left[\frac{(h+1)^j}{\Theta^j}-h^j\right]\qquad (j=1,2,3).
\]
For $\sigma_l(k')$ use the same expression with $h$ in place of $h+1$. The coefficient of $k^{-3}$ in $\pi_l(k)$ is $S_3+S_1S_2+S_1^3/6$. Denote its Poisson expectation by $A_3(u)$ and the corresponding one for $\sigma$ by $C_3(u)$. The expansions through order three have remainders bounded by $C_\theta(1+u)^{16}k^{-4}$ and $C_\theta(1+u)^{16}k'^{-4}$, respectively. Indeed, for $l\le k/2$, Taylor expansion of the logarithms gives a remainder $O_\theta((1+l)^5/k^4)$. On this range the logarithm is bounded above by a constant depending on $\theta$, and its absolute value is $O_\theta((1+l)^2/k)$. Taylor expansion of the exponential through order three followed by multiplication of the logarithm terms gives an error $O_\theta((1+l)^{16}/k^4)$. For $l>k/2$ use boundedness of the product from Lemma~\ref{lem:rem-theta} and multiply the bound on the polynomial terms by $(2l/k)^4\ge1$. The Poisson moment bound gives the stated remainder. The argument for $\sigma$ is identical with $k'$.

Let $B_{ij}$ be the coefficient of $k^{-i}k'^{-j}$ in the numerator minus the denominator of~\eqref{eq:tilt}. For $j=0$ it is $\EE A_i(\xi W)-\EE A_i(W)$, for $i=0$ it is $\EE C_j((1-\xi)W)$, and for $i,j>0$ it is $\EE[A_i(\xi W)C_j((1-\xi)W)]$. The entries of degree three, in the order $(3,0),(2,1),(1,2),(0,3)$, are given below with common denominator $5040\theta^3(1+\theta)^2$.
\begin{align*}
&(2\theta+1)(899\theta^4+1798\theta^3+805\theta^2-94\theta-48),\\
&-(\theta-1)(\theta+2)(\theta+3)(17\theta^2+27\theta+4)
  \quad\text{for both mixed terms},\\
&-(\theta+2)(407\theta^4+1306\theta^3+1225\theta^2+398\theta+24).
\end{align*}
To obtain these entries, expand the polynomials in $l$ in the basis of falling factorials, whose Poisson expectations are the corresponding powers of $u$. For the averaging over $(W,\xi)$ use
\[
\EE[(\xi W)^i((1-\xi)W)^j]
=\frac{i!\,j!}{(i+j+1)!}\,\frac{(\Theta)_{i+j}}{\theta^{i+j}}.
\]
The entries of degrees one and two follow from the expectations in Proposition~\ref{prop:exp}. Write $x=\kappa/n$ and $y=1-x$. At $k=xn+\delta_0$ and $k'=yn-1-\delta_0$, the cubic coefficient in the numerator minus the denominator is
\begin{align*}
&\frac{B_{10}\delta_0^2-2B_{20}\delta_0+B_{30}}{x^3}
 +\frac{B_{01}(1+\delta_0)^2+2B_{02}(1+\delta_0)+B_{03}}{y^3}\\
&\quad+\frac{B_{21}-B_{11}\delta_0}{x^2y}
       +\frac{B_{12}+B_{11}(1+\delta_0)}{xy^2}
=\frac{9(1-\theta)(1+\theta)^2\Psi(\theta)}
       {2800\theta^3(\theta+2)^2(2\theta+1)^2}.
\end{align*}
Since the two lower coefficients vanish and the denominator is $1+O_\theta(n^{-1})$, this is also the coefficient of $n^{-3}$ in $J_{r_n}-1$, with remainder $O_\theta(n^{-4})$. The program \texttt{critical\_q.py} of the companion repository recomputes these coefficients symbolically.

\emph{Rounding.}
The fractional parts of $r_n$ range over a finite set for rational $\theta$. When $r_n$ is nonintegral the second-order signs at $\lfloor r_n\rfloor$ and $\lceil r_n\rceil$ are positive and negative, respectively, and are bounded away from zero after multiplication by $n^2$. When $r_n$ is integral the same holds at $r_n-1$ and $r_n+1$. The polynomial $\Psi$ is strictly increasing on $\theta>0$ and its positive zero lies between $7/20$ and $3/8$, by substitution. The rational root criterion gives no root in this interval: the numerator must divide $212$ and the denominator must divide the prime $313$. Thus the cubic coefficient at an integer crossing is nonzero for rational $\theta\ne1$. Lemma~\ref{lem:cell} and the strict decrease of $J_k$ give the stated unique minimizers.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:other-theta}\textup{(i)}]
For $2/17<\theta<1$, the coefficient $c(\delta)$ above is strictly positive on $[-2,-1]$ and strictly negative on $[0,1]$. The signs at $k=\lfloor\kappa\rfloor-1$ and $k=\lceil\kappa\rceil$ give the localization. At $\theta=2/17$ we have $r_n=\kappa$, and the cubic coefficient at an integer crossing is negative. Theorem~\ref{thm:exact-Q} gives the same localization and uniqueness. For $\theta<2/17$ at an integer $\kappa$, the coefficient $c(0)$ is positive, which gives $Q_{\kappa+1}<Q_\kappa$ by Lemma~\ref{lem:cell}. If $\theta<2/47$, then $c(\delta)>0$ for all $\delta\in[0,1]$, so that $J_{\lceil\kappa\rceil}>1$ and every minimizer is at least $\lceil\kappa\rceil+1$. Finally, at $\theta=2/47$ we have $r_n=\kappa+1$ and a negative cubic coefficient at an integer crossing. In this case Theorem~\ref{thm:exact-Q} gives the minimizer $\lceil\kappa+1\rceil$.
\end{proof}

\subsubsection{\texorpdfstring{The limit $\theta \to 0$}{The limit theta -> 0}}

\begin{lemma}\label{lem:harm}
For $n \ge 2$ and $0 \le k \le n-1$, $H_n - H_k \ne 1$.
\end{lemma}

\begin{proof}
If $n - k = 1$, then $H_n - H_k = 1/n < 1$. Otherwise the range $\{k+1,\dots,n\}$ contains at least two integers, hence an even one; let $2^v$, $v \ge 1$, be the largest power of $2$ dividing one of them. Exactly one integer $j_0$ of the range is divisible by $2^v$: two such integers would differ by at least $2^v$, and the range would then contain a multiple of $2^{v+1}$. With $L \triangleq \mathrm{lcm}(k+1,\dots,n) = 2^vL'$, $L'$ odd, the integer $L/j$ is even for $j \ne j_0$ and odd for $j = j_0$. So $L(H_n - H_k)$ is odd, whereas $L$ is even.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:other-theta}\textup{(ii)}]
For $k \in \{0,n\}$ both sides of the expansion vanish. Let $1 \le k \le n-1$, $V \sim \mathrm{Beta}(k\theta,(n-k)\theta+1)$ and $U \sim \mathrm{Beta}(k+1,n-k)$ independent, so that $1 - Q_k^{(n,\theta)} = \PP(V > U)$. For $x \in \oointerval{0}{1}$,
\[
\PP(V > x) = \frac{1}{B(k\theta,(n-k)\theta+1)}\int_x^1 t^{k\theta-1}(1-t)^{(n-k)\theta}\,dt,
\]
\[
\frac{1}{B(k\theta,(n-k)\theta+1)} = k\theta\,\frac{\Gamma(n\theta+1)}{\Gamma(k\theta+1)\Gamma((n-k)\theta+1)} = k\theta\,(1 + O_n(\theta)).
\]
Since $0 \le 1 - t^{k\theta}(1-t)^{(n-k)\theta} \le \theta\big(k|\log t| + n|\log(1-t)|\big)$ and $\int_0^1|\log(1-t)|\,dt/t = \pi^2/6$, the integral equals $-\log x + r(x)$ with $|r(x)| \le \theta\big(k\log^2 x/2 + n\pi^2/6\big)$. As $\EE[-\log U] = \psi(n+1) - \psi(k+1) = H_n - H_k$ and $\EE[\log^2 U] < \infty$, we get $1 - Q_k^{(n,\theta)} = \theta k(H_n - H_k) + O_n(\theta^2)$.

Let $f(k) \triangleq k(H_n - H_k)$. Since $(k+1)H_{k+1} - kH_k = H_k + 1$, we have $f(k+1) - f(k) = H_n - H_k - 1$, which is strictly decreasing in $k$ and never $0$ (Lemma~\ref{lem:harm}). It is positive for $k = 0$ ($H_n > 1$) and negative for $k = n-1$ ($1/n < 1$). Hence $f$ is strictly increasing on $\{0,\dots,k_0\}$ and strictly decreasing on $\{k_0,\dots,n\}$, where $k_0 = \min\{k : H_n - H_k < 1\} \ge 1$, and $k_0$ is the unique maximizer. From $\log\frac{n+1}{k+1} \le H_n - H_k \le \log\frac nk$ ($k \ge 1$) we get: $H_n - H_{k_0} < 1$ gives $k_0 > (n+1)/e - 1 > n/e - 1$; if $k_0 \ge 2$, $H_n - H_{k_0-1} \ge 1$ gives $k_0 - 1 \le n/e$, with strict inequality since $n/e \notin \mathbb{Q}$; if $k_0 = 1$, $k_0 < n/e + 1$ trivially. Thus $|k_0 - n/e| < 1$. Finally, $f(k_0) - f(k) \ge \gamma_n > 0$ for every $k \ne k_0$, and $Q_k^{(n,\theta)} = 1 - \theta f(k) + O_n(\theta^2)$ uniformly in the finitely many $k$; hence $Q_{k_0}^{(n,\theta)} < Q_k^{(n,\theta)}$ for all $k \ne k_0$ once $\theta < \theta_0(n)$.
\end{proof}

\section{Open Questions}\label{sec:asymptotics}\label{sec:open}

\begin{enumerate}
\item \emph{The exact minimizer.} When $m_\rho$ is not admissible, decide in general which of its two admissible neighbors is the minimizer. For $c=-1$, Theorem~\ref{thm:exact-min} answers this for large $\gcd(N,n)$, with a non-explicit threshold.
\item \emph{A proof without computer.} Prove the two inequalities of Proposition~\ref{prop:K} for all $n \ge 3$ and $\theta \ge 1$, and the two signs~\eqref{eq:weak-target-signs} for the beta-binomial distribution, without computer assistance. As $\theta \to \infty$, $J_k$ reduces to the integral treated by elementary means in~\cite{BPR2023}, and~\eqref{eq:tilt} expresses $J_k$ as a randomized version of that integral.
\item \emph{The interpolating family.} Determine the minimizer of $k \mapsto Q_k^{(n,\theta)}$ for every $n$ and $0 < \theta < 1$. Theorem~\ref{thm:exact-Q} treats fixed rational $\theta$ and large $n$. For irrational $\theta$, the distance from $r_n$ to the integers need not have a positive lower bound.
\end{enumerate}

\appendix
\section{\texorpdfstring{The Cases $3 \le n \le 200$}{The Cases 3 <= n <= 200}}\label{app:small-n}

This appendix proves the inequalities of Proposition~\ref{prop:K} for the sample sizes not covered by Theorem~\ref{thm:explicit}. The argument reduces them to finitely many polynomial inequalities, which are checked in exact arithmetic.

\subsection{Reduction to finitely many polynomial inequalities}

Fix $n \ge 3$. By Proposition~\ref{prop:K} and Theorem~\ref{thm:polya}, Theorem~\ref{thm:main}\textup{(ii)} (for $c=-1$) and parts~\textup{(ii)}--\textup{(iii)} of Proposition~\ref{prop:main-polya} hold for this $n$ as soon as, for every real $\theta \ge 1$,
\begin{equation}\label{eq:K-ineq}
J_{\lceil\kappa\rceil} < 1
\qquad\text{and}\qquad
J_{\lfloor\kappa\rfloor - 1} > 1,
\qquad
\kappa = \frac{n(2+\lambda)}{3(1+\lambda)},\ \lambda = \frac1\theta \in \ocinterval{0}{1}.
\end{equation}
The function $\lambda \mapsto \kappa$ is a decreasing homography from $[0,1]$ onto $[\frac n2,\frac{2n}{3}]$, and $\kappa = r$ if and only if $\lambda = \lambda_r \triangleq \frac{2n-3r}{3r-n}$. Hence, for each integer $k$:
\begin{itemize}
\item $k = \lceil\kappa\rceil$ exactly when $\lambda \in \cointerval{\lambda_k}{\lambda_{k-1}}$, and
\item $k = \lfloor\kappa\rfloor - 1$ exactly when $\lambda \in \ocinterval{\lambda_{k+2}}{\lambda_{k+1}}$,
\end{itemize}
intersected with $(0,1]$. For fixed $(k, k' = n-1-k)$, $J_k$ is a rational function of $\lambda$ with a denominator that is positive for $\lambda \ge 0$ (Lemma~\ref{lem:disc}, or the polynomial form below). So~\eqref{eq:K-ineq} for this $n$ is equivalent to the positivity of finitely many explicit polynomials with rational coefficients, each on a closed interval with rational endpoints.

\subsection{Verification}

We use the gamma representation in Lemma~\ref{lem:cell} and the moment identity
\[
\EE[(\lambda\,\mathrm{Gamma}(r/\lambda))^m] = \prod_{i<m}(r+i\lambda).
\]
This gives $J_k=N(\lambda)/D(\lambda)$ with denominator
\[
D(\lambda) = \prod_{i=1}^{k}(k+1+i\lambda)\prod_{i=1}^{k'}(k'+i\lambda).
\]
The numerator is
\[
N(\lambda) = \sum_{\substack{0 \le j \le k\\ 0 \le l \le k'}}\binom kj\binom{k'}l\frac{j!\,l!}{(j+l+1)!}\prod_{i<k-j}(k+i\lambda)\prod_{i<k'-l}\big(k'+(i+1)\lambda\big)\prod_{i<j+l}\big(1+(i+1)\lambda\big).
\]
For each pair $(k,k')$ and each critical interval $[\alpha,\beta]$, the positivity of $\pm(N - D)$ on $[\alpha,\beta]$ is certified by the classical Bernstein criterion: if all coefficients of a polynomial in the Bernstein basis of $[\alpha,\beta]$ are nonnegative and its values at $\alpha$ and $\beta$ are positive, it is positive on $[\alpha,\beta]$; when the criterion fails, the interval is bisected. All computations are done in exact rational arithmetic. The same inequalities were also checked by an independent program based on the discrete form of Lemma~\ref{lem:disc} and on rigorous isolation of the real roots.

\begin{theorem}[Small sample sizes]\label{thm:small-n}
For every integer $3 \le n \le 200$ and every real $\theta \ge 1$, the inequalities~\eqref{eq:K-ineq} hold.
\end{theorem}

\begin{proof}
By the reduction above, the theorem is a finite list of polynomial inequalities on the critical intervals. All of them are certified by the criterion just described. For $k=n-1$ the right inequality needs no check, since $Q_n=1>Q_{n-1}$. The certificate and its checker are described in Appendix~\ref{app:cert}.
\end{proof}

\section{The Certificates}\label{app:cert}

The three computer-assisted steps of the paper are available, together with the source files, at \url{https://github.com/AdrienPortier/chvatal-markov-polya} (folder \texttt{verification}), and archived on Zenodo at \href{https://doi.org/10.5281/zenodo.25458191}{\texttt{10.5281/zenodo.25458191}}. They share a common format summarized in Table~\ref{tab:cert}. Each certificate is a list of records stating one inequality on an explicit domain, accompanied by a \emph{checker} that verifies every record in exact arithmetic (integers and rationals only) and checks that the union of the domains covers the domain of the statement. The checker is independent of the program that produced the certificate. Running \texttt{python3 verify\_all.py} executes the three checkers and reports, for each certificate, either that it is valid or the first record that fails.

\begin{table}[H]
\centering
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{>{\raggedright\arraybackslash}p{2.6cm} >{\raggedright\arraybackslash}p{3.4cm} >{\raggedright\arraybackslash}p{4.6cm} >{\raggedright\arraybackslash}p{3.6cm}}
\toprule
Statement & Domain covered & One record asserts & Size of the certificate \\
\midrule
Theorem~\ref{thm:small-n} & $c=-1$, $3\le n\le200$, all $\theta\ge1$ & $\pm(N-D)>0$ on one $\lambda$-interval (positive end values, nonnegative Bernstein coefficients) & $7\,091$ intervals \\
Proposition~\ref{prop:cert} & $c=-1$, $n\ge201$, all $\theta\ge1$ & one exact coefficient of $G_L$ or $G_R$; the checker computes all Bernstein coefficients on $[0,1]^3$ & $49\,850$ and $137\,812$ coefficients; $102\,960$ and $294\,000$ Bernstein coefficients, all positive \\
Lemma~\ref{lem:weak-certified-all} & $c>0$, $0<\rho<1$, all $n\ge3$ & on one box, the enclosure of $nk'F$ has the required strict sign, or the box contains no admissible parameter & $19\,609$ boxes in $1\,608$ cases \\
\bottomrule
\end{tabular}
\caption{The three certificates. Each certificate is valid if every record is confirmed by its checker and the records cover the domain; an unconfirmed record, or a gap in the cover, would invalidate the corresponding statement. All three checkers confirm every record.}
\label{tab:cert}
\end{table}

\paragraph{The derivation of $G_L$ and $G_R$.} For $n\ge201$, the checker verifies the positivity of two given polynomials; Sections~\ref{subsec:disc}--\ref{subsec:cert} prove that these polynomials control the required signs. The script constructing them (folder \texttt{verification/large\_n/derivation}, in Python with exact rational arithmetic from \texttt{sympy} and \texttt{python-flint}) follows those sections step by step, storing intermediate polynomials and constants as plain-text JSON files with exact rational entries. Specifically, it forms the bounds $w^\pm_{s,l}$ of Lemma~\ref{lem:logbounds} with the constants of Section~\ref{subsec:logbounds}, sums them over $r$ by Faulhaber's formulas, applies $T_3$ and the average $\EE_l$, and replaces powers of $s$ by factorial moments using~\eqref{eq:BB-moments}. It then adds the quartic term of Section~\ref{subsec:quartic} on the right and the exact tail constants $C_L$, $C_R$ of Lemma~\ref{lem:tail-const}, substitutes the parametrization of Section~\ref{subsec:cert}, and divides by $\mu^2$. Independently, a PARI/GP implementation written directly from the formulas of Section~\ref{sec:explicit} rebuilt the constants and both polynomials. On the left it obtained the same polynomial up to the value of $C_L$; on the right it used the exact tail series rather than the rounded constants of Section~\ref{subsec:quartic}, giving a different polynomial with the same main term. Both polynomials have strictly positive Bernstein coefficients.

\paragraph{Reproduction.} The programs require Python~3, \texttt{python-flint} and \texttt{sympy}. In the folder \texttt{verification}, the command \texttt{python3 verify\_all.py} runs the three checkers (a few minutes for $n\ge201$ and $c>0$, longer for $n\le200$) and prints, for each certificate, \texttt{VALID} or the first record that fails; \texttt{--regenerate} rebuilds the certificates first. For $c=-1$ and $n\le200$ the inequalities were also checked by a second program based on rigorous root isolation, and for $c>0$ by two programs that split the domain differently (exact Bernstein signs for $n\le182$, interval bounds for $k\ge120$).

\section{Special Cases without Computer Assistance}\label{app:analytic}

The localization of Theorem~\ref{thm:main}\textup{(ii)} holds for all parameters by Sections~\ref{sec:explicit} and~\ref{sec:weak}. This appendix proves it without computer in three special cases. For sampling without replacement and large $n$, see also Theorem~\ref{thm:large-n}.

\subsection{\texorpdfstring{Weak reinforcement and large $n$: $\rho$ bounded away from $1$}{Weak reinforcement and large n: rho bounded away from 1}}

For $C_0 \sim \mathrm{Gamma}(k'\theta)$ one has $\EE[C_0^{k'-l}]/\EE[C_0^{k'}] = 1/\prod_{r=0}^{l-1}(\Theta k' - r - 1)$, which is the formula satisfied by $A$ with $k$ replaced by $k'$. Hence, in the notation of~\eqref{eq:tilt}, $\EE(C_0 + \Theta u)^{k'}/\EE C_0^{k'} = e^u\,\hat a_{k'}(u)$, and the argument leading to~\eqref{eq:tilt} gives
\begin{equation}\label{eq:tilt-R}
\widetilde{J}_k = \frac{\EE\big[\hat a_k(\xi W)\,\hat a_{k'}((1-\xi)W)\big]}{\EE\big[\hat a_k(W)\big]}.
\end{equation}

\begin{proposition}[Second-order expansion for $c > 0$]\label{prop:exp-R}
Uniformly in $\theta \ge 1$ and $k, k' \ge 1$, with $\varepsilon \triangleq \frac1k + \frac1{k'}$,
\[
\widetilde{J}_k = 1 + \frac{2\theta+1}{6\theta k} - \frac{\theta-1}{6\theta k'}
- \frac{\frac{(2\theta+1)(11\theta^2+11\theta-2)}{k^2} + \frac{(\theta-1)(9\theta^2+10\theta+4)}{kk'} - \frac{(\theta-1)(13\theta^2+5\theta-2)}{k'^2}}{120\,\theta^2(\theta+1)} + O(\varepsilon^3).
\]
\end{proposition}

\begin{proof}
Insert Lemma~\ref{lem:rem}, applied to $\hat a_k$ and to $\hat a_{k'}$, into~\eqref{eq:tilt-R}, and argue as in the proof of Proposition~\ref{prop:exp}, using $0 \le \hat a \le 2$. Since $\xi$ and $1 - \xi$ have the same distribution, $\EE A_1((1-\xi)W) = -\frac{\theta-1}{6\theta}$ and $\EE A_2((1-\xi)W) = \frac{(\theta-1)(13\theta^2+5\theta-2)}{120\theta^2\Theta}$, and the moments $\EE[\xi^p(1-\xi)^qW^r] = \frac{p!\,q!}{(p+q+1)!}\frac{(\theta+1)_r}{\theta^r}$ give $\EE[A_1(\xi W)A_1((1-\xi)W)] = \frac{(\theta-2)(\theta-1)(\theta+2)}{120\theta^2\Theta}$. Together with the values of $\EE A_1(\xi W)$, $\EE A_1(W)$, $\EE A_2(\xi W)$ and $\EE A_2(W)$ listed in the proof of Proposition~\ref{prop:exp}, dividing the expansion of the numerator by that of the denominator gives the stated coefficients.
\end{proof}

\begin{proposition}[Location for $\theta$ bounded away from $1$]\label{prop:R-theta1}
For every $\theta_1 > 1$ there is $n_0(\theta_1)$ such that, for every real $\theta \ge \theta_1$ and every $n \ge n_0(\theta_1)$, every minimizer of $k \mapsto R_k^{(n,\theta)}$ satisfies $|k^\star - \tilde\kappa| < 1$, and $\tilde\kappa$ is the unique minimizer if it is an integer.
\end{proposition}

\begin{proof}
Let $\theta_1 > 1$, $\theta \ge \theta_1$, and put $k = \tilde\kappa + \delta$, $k' = n - 1 - \tilde\kappa - \delta$ with $\delta \in [-2,1]$. Then $k \ge 2n/3 - 2$ and $k' = \frac{n(\theta-1)}{3\theta} - 1 - \delta \ge \frac{n(\theta_1-1)}{3\theta_1} - 2$, so $\varepsilon = O_{\theta_1}(1/n)$. For $k = \tilde\kappa$ and $k' = n - \tilde\kappa$ the first-order terms of Proposition~\ref{prop:exp-R} cancel, since $\frac{2\theta+1}{6\theta\tilde\kappa} = \frac{\theta-1}{6\theta(n-\tilde\kappa)} = \frac{1}{2n}$; expanding in $1/n$ gives, uniformly in $\theta \ge \theta_1$ and $\delta \in [-2,1]$,
\[
\widetilde{J}_k - 1 = \frac{\tilde c(\delta)}{n^2} + O_{\theta_1}(n^{-3}),
\qquad
\tilde c(\delta) \triangleq -\frac{3\theta^2\big(30(\theta+1)\delta + 17\theta + 19\big)}{20(\theta-1)(\theta+1)(2\theta+1)}.
\]
For $\delta \le -1$, $\tilde c(\delta) \ge \tilde c(-1) = \frac{3\theta^2(13\theta+11)}{20(\theta-1)(\theta+1)(2\theta+1)}$, a positive continuous function on $[\theta_1,\infty)$ with limit $\frac{39}{40}$; for $\delta \ge 0$, $\tilde c(\delta) \le \tilde c(0) = -\frac{3\theta^2(17\theta+19)}{20(\theta-1)(\theta+1)(2\theta+1)}$, a negative continuous function with limit $-\frac{51}{40}$. Hence there is $n_0(\theta_1)$ such that, for $n \ge n_0(\theta_1)$, $\widetilde{J}_k > 1$ for $k = \lfloor\tilde\kappa\rfloor - 1$ and $\widetilde{J}_k < 1$ for $k = \lceil\tilde\kappa\rceil \le n-1$. Since $k \mapsto \widetilde{J}_k$ is strictly decreasing for every $\theta > 1$ (Theorems~\ref{thm:R-int} and~\ref{thm:R-real}), $\widetilde{J}_k > 1$ for $k \le \lfloor\tilde\kappa\rfloor - 1$ and $\widetilde{J}_k < 1$ for $k \ge \lceil\tilde\kappa\rceil$; by Lemma~\ref{lem:cell} with $\alpha = 0$, $R^{(n,\theta)}$ is strictly decreasing on $\{0,\dots,\lfloor\tilde\kappa\rfloor\}$ and strictly increasing on $\{\lceil\tilde\kappa\rceil,\dots,n\}$, which is the claim.
\end{proof}

\begin{remark}
The zero of $\tilde c$ is $\tilde\delta_0 = -\frac{17\theta+19}{30(\theta+1)} = -\frac12 - \frac{1+2\rho}{15(1+\rho)}$ ($\rho = 1/\theta$), which is the shift $-\frac12 - \frac{1-2f}{15(1-f)}$ of Section~\ref{subsec:large-Q} with $f$ replaced by $-\rho$, in agreement with the parametrization $\rho = -f$ of the hypergeometric case. The coefficient $\tilde c$ is unbounded as $\theta \to 1^+$: when $\rho$ is close to $1$, $\tilde\kappa$ is close to $n$, $k'$ stays bounded and the expansion does not apply. This boundary layer is treated in the next subsection.
\end{remark}

\subsection{\texorpdfstring{Weak reinforcement and large $n$: uniformity as $\rho \to 1$}{Weak reinforcement and large n: uniformity as rho -> 1}}\label{subsec:uniform-rho}

Throughout this subsection $\theta > 1$, $\Theta = \theta + 1$, $\eta \triangleq (\theta-1)/\theta = 1 - \rho \in \oointerval{0}{1}$, $\kappa' \triangleq n - \tilde\kappa = n\eta/3$, $W$ has the gamma distribution with shape $\theta+1$ and rate $\theta$, $\xi \sim \mathrm{Uniform}[0,1]$ is independent of $W$, and $Y \sim \mathrm{Exp}(\theta)$.

\begin{lemma}[Subtraction]\label{lem:subtract}
There is an absolute constant $K_0$ with the following property. Let $\theta \ge 1$ and let $F_2$, $F_1$ be measurable functions on $\cointerval{0}{\infty}$ with $|F_2(y)| \le M(1+y)^{12}$, $|F_1(x)| \le M'(1+x)^{12}$ and $\EE[F_2(Y)] = 0$. Then $\big|\EE[F_1(\xi W)\,F_2((1-\xi)W)]\big| \le K_0 M M' \eta$.
\end{lemma}

\begin{proof}
The pair $(\xi W,(1-\xi)W)$ has density $f(x,y) = \frac{\theta^{\theta+1}}{\Gamma(\theta+1)}(x+y)^{\theta-1}e^{-\theta(x+y)}$, and $h(x,y) \triangleq \frac{\theta^{\theta+1}}{\Gamma(\theta+1)}x^{\theta-1}e^{-\theta(x+y)}$ is $\frac1\theta$ times the product of the $\mathrm{Gamma}(\theta,\theta)$ density in $x$ and the $\mathrm{Exp}(\theta)$ density in $y$. Hence $\iint F_1(x)F_2(y)h(x,y)\,dx\,dy = 0$, and since $f \ge h$ for $\theta \ge 1$,
\[
\big|\EE[F_1(\xi W)F_2((1-\xi)W)]\big| \le MM'\iint(1+x+y)^{24}\big(f(x,y) - h(x,y)\big)\,dx\,dy.
\]
In the coordinates $x = (1-v)w$, $y = vw$ (Jacobian $w$), $f - h = \frac{\theta^{\theta+1}}{\Gamma(\theta+1)}w^{\theta-1}e^{-\theta w}\big(1 - (1-v)^{\theta-1}\big)$, and $0 \le 1 - (1-v)^{\theta-1} \le \min\big(1,(\theta-1)(-\log(1-v))\big)$. As $\int_0^1(-\log(1-v))\,dv = 1$, the integral is at most $\EE[(1+W)^{24}]\min(1,\theta-1) \le 2\,\EE[(1+W)^{24}]\,\eta$, and $\EE[(1+W)^{24}]$ is bounded uniformly in $\theta \ge 1$.
\end{proof}

\begin{proposition}[Refined remainder]\label{prop:bulk}
Uniformly in $\theta > 1$ and $k, k' \ge 1$,
\[
\widetilde{J}_k = 1 + \frac{\alpha_1}{k} + \frac{\alpha_2}{k^2} + \eta\Big(-\frac{1}{6k'} + \frac{\beta_2}{k'^2} + \frac{\beta_{12}}{kk'}\Big) + O\Big(\frac{1}{k^3} + \eta\Big(\frac{1}{k^2k'} + \frac{1}{kk'^2} + \frac{1}{k'^3}\Big)\Big),
\]
where $\alpha_1 = \frac{2\theta+1}{6\theta}$, $\alpha_2 = -\frac{(2\theta+1)(11\theta^2+11\theta-2)}{120\theta^2\Theta}$, $\beta_2 = \frac{13\theta^2+5\theta-2}{120\theta\Theta}$ and $\beta_{12} = -\frac{9\theta^2+10\theta+4}{120\theta\Theta}$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:rem}, $\hat a_k(x) = 1 + A_1(x)/k + A_2(x)/k^2 + r_k(x)$ with $|r_k(x)| \le c_0(1+x)^{12}/k^3$; as $|A_1(x)| \le (1+x)^2$ and $|A_2(x)| \le c(1+x)^4$ for $\theta \ge 1$, we also have $\hat a_k = 1 + \varphi_k = 1 + A_1/k + \chi_k$ with $|\varphi_k(x)| \le c(1+x)^{12}/k$ and $|\chi_k(x)| \le c(1+x)^{12}/k^2$. For $Y \sim \mathrm{Exp}(\theta)$, the substitution $t = \Theta y$ gives
\[
\EE[\hat a_{k'}(Y)] = \frac{\theta}{\Theta}\int_0^\infty e^{-t}\,\frac{\EE[(C_0+t)^{k'}]}{\EE[C_0^{k'}]}\,dt = \frac{\theta}{\Theta}\cdot\frac{(k'\theta+1)_{k'}}{(k'\theta)_{k'}} = 1,
\]
and $\EE[Y^q] = q!/\theta^q$ gives $\EE[A_1(Y)] = \EE[A_2(Y)] = 0$; hence $\EE[r_{k'}(Y)] = 0$. Write $Y' \triangleq (1-\xi)W$ and split the numerator of~\eqref{eq:tilt-R} as
\[
\EE[\hat a_k(\xi W)] + \frac{1}{k'}\EE[\hat a_k(\xi W)A_1(Y')] + \frac{1}{k'^2}\EE[\hat a_k(\xi W)A_2(Y')] + \EE[\hat a_k(\xi W)\,r_{k'}(Y')].
\]
By Lemma~\ref{lem:subtract} (with $F_1 = \hat a_k$, $\varphi_k$ or $\chi_k$), the last term is $O(\eta/k'^3)$, the third is $\EE[A_2(Y')]/k'^2 + O(\eta/(kk'^2))$, and the second is $\big(\EE[A_1(Y')] + \EE[A_1(\xi W)A_1(Y')]/k\big)/k' + O(\eta/(k^2k'))$. By the moments used in Proposition~\ref{prop:exp-R}, $\EE[A_1(Y')] = -\eta/6$, $\EE[A_2(Y')] = \eta\beta_2$ and $\EE[A_1(\xi W)A_1(Y')] = \eta\frac{(\theta-2)(\theta+2)}{120\theta\Theta}$, while $\EE[\hat a_k(\xi W)]$ and the denominator $\EE[\hat a_k(W)] \ge \frac14$ have expansions in $1/k$ with remainder $O(1/k^3)$. Dividing, and noting that $\frac{(\theta-2)(\theta+2)}{120\theta\Theta} + \frac12\cdot\big(-\frac16\big) = \beta_{12}$, gives the claim; the terms without $\eta$ are those of Proposition~\ref{prop:exp-R}.
\end{proof}

\begin{proposition}[The bulk]\label{prop:bulk-loc}
There are absolute constants $R_0$, $\varepsilon_0 > 0$ and $n_1$ such that, for every $\theta > 1$ and $n \ge n_1$ with $R_0 \le \kappa' \le \varepsilon_0 n$, $\widetilde{J}_k > 1$ for $k = \lfloor\tilde\kappa\rfloor - 1$ and $\widetilde{J}_k < 1$ for $k = \lceil\tilde\kappa\rceil$.
\end{proposition}

\begin{proof}
Let $k = \tilde\kappa + \delta$ with $\delta \in [-2,1]$, so that $k' = \kappa' - 1 - \delta \in [\kappa'-2, \kappa'+1]$. Take $R_0 \ge 8$ and $\varepsilon_0 \le \frac1{12}$; then $k \ge n/2$ and $k' \ge 3\kappa'/4$ for $n \ge n_1$. Since $\alpha_1 = \tilde\kappa/(2n)$ and $\eta = 3\kappa'/n$, Proposition~\ref{prop:bulk} gives
\[
\widetilde{J}_k - 1 = \frac{1}{2n}\Big[\frac{\tilde\kappa}{k} - \frac{\kappa'}{k'} + \frac{6\kappa'\beta_2}{k'^2}\Big] + E,
\qquad |E| \le K_1\Big(\frac{1}{n^2} + \frac{1}{n{\kappa'}^2}\Big),
\]
with $K_1$ absolute: $\alpha_2$, $\beta_2$, $\beta_{12}$ are bounded for $\theta \ge 1$, $\eta/(kk') = O(1/n^2)$, $\eta/(kk'^2) = O(1/(n^2\kappa'))$ and $\eta/k'^3 = O(1/(n{\kappa'}^2))$. The bracket equals $-\frac{\delta}{k} - \frac{1+\delta}{k'} + \frac{6\kappa'\beta_2}{k'^2}$, and $\frac{1}{15} \le \beta_2 < \frac{13}{120}$ for $\theta \ge 1$ (the lower bound is $(5\theta+2)(\theta-1) \ge 0$).

For $k = \lfloor\tilde\kappa\rfloor - 1$ we have $\delta \in \ocinterval{-2}{-1}$; the first two terms are nonnegative, and $k' \le \kappa'+1$ gives a bracket at least $\frac{2\kappa'}{5(\kappa'+1)^2} \ge \frac{1}{5\kappa'}$. Hence $\widetilde{J}_k - 1 \ge \frac{1}{10n\kappa'} - K_1\big(\frac{1}{n^2} + \frac{1}{n{\kappa'}^2}\big) > 0$ as soon as $\kappa' > 30K_1$ and $\kappa' < n/(30K_1)$.

For $k = \lceil\tilde\kappa\rceil$ we have $\delta \in \cointerval{0}{1}$; the bracket is at most $\frac{1}{k'}\big(-1 + \frac{13}{20}\cdot\frac{\kappa'}{k'}\big) \le \frac{1}{k'}\big(-1 + \frac{13}{15}\big) \le -\frac{2}{15\kappa'}$, using $\kappa'/k' \le \frac43$ and $k' < \kappa'$. Hence $\widetilde{J}_k - 1 \le -\frac{1}{15n\kappa'} + K_1\big(\frac{1}{n^2} + \frac{1}{n{\kappa'}^2}\big) < 0$ under the same conditions. It suffices to take $R_0 > 30K_1 + 8$ and $\varepsilon_0 < 1/(30K_1 + 12)$.
\end{proof}

For an integer $r \ge 1$ let $M_\infty$, $\widetilde{M}_\infty$ be independent $\mathrm{Geom}(\frac12)$ variables and $\widetilde{M}_r \sim \mathrm{BB}(r;1,r)$, independent of $M_\infty$, and put
\[
S(r) \triangleq \EE\big[\psi(M_\infty + \widetilde{M}_\infty + 2)\big] - \EE\big[\psi(M_\infty + \widetilde{M}_r + 2)\big].
\]

\begin{lemma}[Bounds on $S(r)$]\label{lem:Sr}
For every integer $r \ge 1$, $\frac{1}{6(r+1)} < S(r) < \frac{1}{6r}$. We also have $\EE[\psi(M_\infty + \widetilde{M}_\infty + 2)] = \psi(2) + \log 2$.
\end{lemma}

\begin{proof}
From $\psi(m+2) = -\gamma + \int_0^1\frac{1-u^{m+1}}{1-u}\,du$ and $\EE[u^{M_\infty}] = \frac{1}{2-u}$, with $G_r(u) \triangleq \EE[u^{\widetilde{M}_r}]$,
\[
S(r) = \int_0^1\frac{u}{(1-u)(2-u)}\Big(G_r(u) - \frac{1}{2-u}\Big)\,du.
\]
(For the second claim, $\EE[u^{M_\infty + \widetilde{M}_\infty}] = (2-u)^{-2}$ and $\int_0^1\frac{1 - u(2-u)^{-2}}{1-u}\,du = \int_0^1\frac{4-u}{(2-u)^2}\,du = 1 + \log 2$, and $\psi(2) = 1 - \gamma$.) Since $\widetilde{M}_r$ is $\mathrm{Bin}(r,U)$ given $U \sim \mathrm{Beta}(1,r)$, with $p \triangleq 1-u$ we get $G_r(1-p) = \int_0^1 r(1-x)^{r-1}(1-px)^r\,dx$. From $\frac{d}{dx}\big[-(1-x)^r(1-px)^r\big] = r(1-x)^{r-1}(1-px)^{r-1}(1 + p - 2px)$ and $(1+p)(1-px) - (1+p-2px) = p(1-p)x$,
\[
(1+p)G_r(1-p) - 1 = p(1-p)\,I_r(p),
\]
where $I_r(p) \triangleq \int_0^1 rx(1-x)^{r-1}(1-px)^{r-1}\,dx$; hence
\[
S(r) = \int_0^1\Big(\frac{1-p}{1+p}\Big)^2 I_r(p)\,dp.
\]
Note that $\int_0^1\frac{(1-p)^2}{(1+p)^4}\,dp = \frac16$.

\emph{Lower bound.} As $(1-x)(1-px) > 1 - (1+p)x$ for $x, p \in \oointerval{0}{1}$, $I_r(p) > \int_0^{1/(1+p)}rx\big(1-(1+p)x\big)^{r-1}\,dx = \frac{1}{(r+1)(1+p)^2}$, and $S(r) > \frac{1}{6(r+1)}$.

\emph{Upper bound.} For $r = 1$, $I_1 = \frac12$ and $S(1) = \frac32 - 2\log 2 < \frac16$. Let $r \ge 2$. Writing $1 - px = (1-p) + p(1-x)$ and expanding, $I_r(p) = \EE[f(J)]$ with $J \sim \mathrm{Bin}(r-1,p)$ and $f(t) \triangleq \frac{r}{(r+t)(r+t+1)}$. Put $\mu \triangleq (r-1)p$. From $\frac{1}{a+j} - \frac{1}{a+\mu} + \frac{j-\mu}{(a+\mu)^2} = \frac{(j-\mu)^2}{(a+\mu)^2(a+j)}$ with $a = r$ and $a = r+1$,
\[
f(j) - f(\mu) - f'(\mu)(j-\mu) = r(j-\mu)^2\Big(\frac{1}{(r+\mu)^2(r+j)} - \frac{1}{(r+\mu+1)^2(r+j+1)}\Big),
\]
and the bracket is decreasing in $j \ge 0$, so it is at most its value at $j = 0$; one checks that $r$ times this value is $\frac{(r+\mu+1)^2 + r(2r+2\mu+1)}{(r+1)(r+\mu)^2(r+\mu+1)^2} \le \frac{3}{(r+1)(r+\mu)^2}$. Taking expectations, $I_r(p) \le f(\mu) + \frac{3(r-1)p(1-p)}{(r+1)(r+\mu)^2}$. Since $r + \mu = r(1+p) - p \ge (r-\frac12)(1+p)$ and $(r+1)(r-\frac12)^2 - (r-1)r^2 = r^2 - \frac34r + \frac14 > 0$, we get $I_r(p) \le f(\mu) + \frac{3p(1-p)}{r^2(1+p)^2}$. With $D_0 \triangleq (r+\mu)(r+\mu+1) = r^2(1+p)^2 + r(1+p)(1-2p) - p(1-p)$,
\[
\frac{1}{r(1+p)^2} - f(\mu) = \frac{r(1+p)(1-2p) - p(1-p)}{r(1+p)^2D_0},
\qquad
r\big(r - \tfrac12\big)(1+p)^2 \le D_0 \le r(r+1)(1+p)^2,
\]
the lower bound because $D_0 - r(r-\frac12)(1+p)^2 = (1-p)\big(\frac32r(1+p) - p\big) \ge 0$. Therefore
\[
r^2\Big(\frac{1}{6r} - S(r)\Big) \ge \frac{r}{r+1}I_+ - \frac{r}{r-\frac12}I_- - \frac{1}{r-\frac12}I_2 - I_3,
\]
with $I_+ \triangleq \int_0^{1/2}\frac{(1-p)^2(1-2p)}{(1+p)^5}\,dp = \frac{17}{162}$, $I_- \triangleq \int_{1/2}^1\frac{(1-p)^2(2p-1)}{(1+p)^5}\,dp = \frac{1}{1296}$, $I_2 \triangleq \int_0^1\frac{p(1-p)^3}{(1+p)^6}\,dp = \frac{1}{80}$ and $I_3 \triangleq \int_0^1\frac{3p(1-p)^3}{(1+p)^4}\,dp = 21\log 2 - \frac{29}{2}$. The right-hand side increases with $r$, and for $r = 2$ it equals $\frac{141529}{9720} - 21\log 2 > 0$, because $\log 2 < 0.69315 < \frac{141529}{204120}$.
\end{proof}

\begin{proposition}[The boundary layer]\label{prop:bl}
Let $r \ge 1$ be an integer and $C > 0$. As $n \to \infty$, uniformly in $\theta > 1$ with $\kappa' = n - \tilde\kappa \le C$,
\[
n\big(\widetilde{J}_{n-1-r} - 1\big) = \frac12 - 3\kappa'\,S(r) + o_{r,C}(1).
\]
\end{proposition}

\begin{proof}
Let $\varepsilon \triangleq \theta - 1 = \frac{3\kappa'}{n-3\kappa'}$, so that $n\varepsilon = 3\kappa' + O_C(1/n)$ and $1 < \theta < 2$ for $n > 6C$. Step~1 of the proof of Theorem~\ref{thm:R-real} with $m = 1$ and $\beta = \varepsilon$ (which holds verbatim for $\theta \in \oointerval{1}{2}$) gives, with $k = n-1-r$ and independent $M \triangleq M_{k,1}$, $M' \triangleq M_{r,1}$,
\[
\widetilde{J}_k = \frac{\Theta}{\theta\,\Gamma(\theta+1)}\,\rho_1(k)\,\EE\Big[\frac{\Gamma(M + M' + 2 + \varepsilon)}{\Gamma(M + M' + 2)}\Big],
\]
since $\Lambda_1(r) = \Theta/\theta$ and $X_{k,1} + Y_{r,1}$ has the distribution $\mathrm{Gamma}(M + M' + 2)$ given $(M,M')$. From $\log\Gamma(x+a) - \log\Gamma(x) = a\log x + \frac{a(a-1)}{2x} + O(x^{-2})$, uniformly for $a \in [1,2]$ and $x \ge 1$, applied with $a = \theta$ at $x = k\theta + 1$ and $x = k\Theta + 1$,
\[
\log\Big(\frac{\Theta}{\theta}\rho_1(k)\Big) = (\theta - 1)\log\frac{\theta}{\Theta} + \frac{1}{2k} + O(k^{-2}) = -\varepsilon\log 2 + \frac{1}{2n} + O_{r,C}(n^{-2}),
\]
and $\log\Gamma(2+\varepsilon) = \varepsilon\psi(2) + O(\varepsilon^2)$. For an integer $m \ge 0$ and $t \in [0,1]$, $F(t) \triangleq \log\frac{\Gamma(m+2+t)}{\Gamma(m+2)}$ satisfies $F'(0) = \psi(m+2)$, $0 \le F' \le \log(m+3)$, $0 \le F'' \le 1$ and $e^F \le m+3$, so $\big|e^{F(\varepsilon)} - 1 - \varepsilon\psi(m+2)\big| \le \varepsilon^2(m+3)^3$. By Lemma~\ref{lem:R}, $M_{k,1}$ is stochastically nondecreasing in $k$, and the computation in the proof of Theorem~\ref{thm:R-sub} shows that it converges in distribution to $\mathrm{Geom}(\theta/\Theta)$; hence $M$ is dominated by a geometric variable with parameter $\theta/\Theta \ge \frac12$, and $\EE[(M + M' + 3)^3] = O_r(1)$. Thus
\[
\widetilde{J}_k = 1 + \frac{1}{2n} - \varepsilon\Big(\log 2 + \psi(2) - \EE\big[\psi(M + M' + 2)\big]\Big) + O_{r,C}(n^{-2}).
\]
Finally, $\PP(M_{k,1} = l) = \binom kl\,l!\,\frac{k\theta\,\Gamma(k\Theta - l)}{\Gamma(k\Theta + 1)} \to 2^{-l-1}$ and the distribution of $M_{r,1} = \mathrm{BB}(r;1,r\theta)$ tends to that of $\widetilde{M}_r$ as $n \to \infty$, uniformly for $\kappa' \le C$; with the geometric domination and $\psi(m+2) \le m+2$, $\EE[\psi(M+M'+2)] \to \EE[\psi(M_\infty + \widetilde{M}_r + 2)]$. By Lemma~\ref{lem:Sr} the bracket tends to $S(r)$, and multiplying by $n$ gives the claim.
\end{proof}

\begin{theorem}[Weak reinforcement, large samples]\label{thm:R-large}
There is an absolute constant $n_0$ such that for every $0<\rho<1$
and $n\ge n_0$, every minimizer of $k\mapsto R_k^{(n,1/\rho)}$
lies at distance less than one from $\tilde\kappa$, with uniqueness at
an integer target.
\end{theorem}

\begin{proof}
Let $R_0$, $\varepsilon_0$, $n_1$ be as in Proposition~\ref{prop:bulk-loc}, where we may take $R_0$ to be an integer, $\theta_1 \triangleq 1/(1 - 3\varepsilon_0)$, and $n_0(\theta_1)$ as in Proposition~\ref{prop:R-theta1}. Since $k \mapsto \widetilde{J}_k$ is strictly decreasing for every $\theta > 1$ (Theorems~\ref{thm:R-int} and~\ref{thm:R-real}), it suffices, as in the proof of Proposition~\ref{prop:R-theta1}, to show that $\widetilde{J}_k > 1$ for $k = \lfloor\tilde\kappa\rfloor - 1$ and $\widetilde{J}_k < 1$ for $k = \lceil\tilde\kappa\rceil$ whenever $\lceil\tilde\kappa\rceil \le n - 1$; if $\lceil\tilde\kappa\rceil = n$ the second condition is void. If $\theta \ge \theta_1$, this is Proposition~\ref{prop:R-theta1}. If $1 < \theta < \theta_1$, then $\kappa' < \varepsilon_0 n$, and if moreover $\kappa' \ge R_0$ it is Proposition~\ref{prop:bulk-loc}. There remains $0 < \kappa' < R_0$.

\emph{Left index.} $\lfloor\tilde\kappa\rfloor - 1 = n - 1 - r$ with $r = \lceil \kappa'\rceil \in \{1,\dots,R_0\}$ and $\kappa' \le r$, so that $\frac12 - 3\kappa'S(r) \ge \frac12 - 3rS(r) > 0$ by Lemma~\ref{lem:Sr}.

\emph{Right index.} $\lceil\tilde\kappa\rceil = n - \lfloor \kappa'\rfloor$. If $\lfloor \kappa'\rfloor = 1$, then $\lceil\tilde\kappa\rceil = n-1$ and $\widetilde{J}_{n-1} < 1$ because $R_{n-1}^{(n,\theta)} < 1 = R_n^{(n,\theta)}$. If $\lfloor \kappa'\rfloor \ge 2$, then $\lceil\tilde\kappa\rceil = n - 1 - r$ with $r = \lfloor \kappa'\rfloor - 1 \in \{1,\dots,R_0-1\}$ and $\kappa' \ge r+1$, so that $\frac12 - 3\kappa'S(r) \le \frac12 - 3(r+1)S(r) < 0$.

Proposition~\ref{prop:bl}, applied with $C = R_0$ to the finitely many $r \le R_0$, gives $n_2$ such that both signs hold for $n \ge n_2$. The theorem follows with $n_0 \triangleq \max(n_0(\theta_1), n_1, n_2)$.
\end{proof}

\subsection{\texorpdfstring{Weak reinforcement with integer $1/\rho$}{Weak reinforcement with integer 1/rho}}\label{sec:R-int-all}

\begin{theorem}[Weak reinforcement, integer $1/\rho$]\label{thm:R-integer-loc}
Let $n\ge3$ and let $\theta=1/\rho\ge2$ be an integer. Every minimizer
of $k\mapsto R_k^{(n,\theta)}$ lies at distance less than one from
$\tilde\kappa$, with uniqueness at an integer target.
\end{theorem}

\begin{proof}
Here $\rho\le1/2$ and $\tilde\kappa=(2\theta+1)n/(3\theta)$.

\paragraph{Reduction.} For real $u, v > 0$ and $1 \le s \le \theta$ put
\[
\widetilde{P}_s(u,v) \triangleq \prod_{j=1}^{s}\frac{\theta u+\theta+1-j}{(\theta+1)u+\theta+1-j}\cdot\frac{(\theta+1)v+j-1}{\theta v+j-1},
\qquad
\widetilde{G}(u,v) \triangleq \sum_{s=1}^{\theta}\big(1 - \widetilde{P}_s(u,v)\big).
\]
By Theorem~\ref{thm:R-int}, $\widetilde{J}_k = 1 - \widetilde{G}(k, k')/\theta$ for $1 \le k' = n-1-k$. Each factor of $\widetilde{P}_s$ is positive, the first one is strictly decreasing in $u$ and the second one is nondecreasing in $v$; hence $u \mapsto \widetilde{G}(u, n-1-u)$ is strictly increasing on $\oointerval{0}{n-1}$. Since $R^{(n,\theta)}$ is unimodal with $R_{k+1} - R_k$ of the sign of $1 - \widetilde{J}_k$ (Lemma~\ref{lem:cell} with $\alpha = 0$), the localization follows from
\begin{equation}\label{eq:Rint-two}
\widetilde{G}(\tilde\kappa - 1, n - \tilde\kappa) < 0
\qquad\text{and}\qquad
\widetilde{G}(\tilde\kappa, n - 1 - \tilde\kappa) > 0 \ \text{ whenever } n - 1 - \tilde\kappa > 0 .
\end{equation}
Indeed the first inequality gives $\widetilde{J}_k > 1$ for every integer $k \le \tilde\kappa - 1$, and the second gives $\widetilde{J}_k < 1$ for every integer $k \in [\tilde\kappa, n-2]$. Moreover, since $R_{n-1} < R_n = 1$, every minimizer is at most $n-1$; so the right bound $m^\star < \tilde\kappa + 1$ is automatic when $\tilde\kappa + 1 > n-1$, and it follows from $R_{n-1} > R_{n-2}$ when $\tilde\kappa + 1 > n - 2$.

\paragraph{An integral representation.} From $\ln\frac{\theta u+t}{(\theta+1)u+t} = \int_\theta^{\theta+1}\frac{dw}{w}\big(\frac{t}{wu+t} - 1\big)$ and $\ln\frac{(\theta+1)v+q}{\theta v+q} = \int_\theta^{\theta+1}\frac{dw}{w}\big(1 - \frac{q}{wv+q}\big)$ we obtain, with $q = j-1$,
\begin{equation}\label{eq:Ltilde-int}
\widetilde{L}_s(u,v) \triangleq \ln\widetilde{P}_s(u,v) = \int_\theta^{\theta+1}\frac{dw}{w}\sum_{q=0}^{s-1}\Big(\frac{\theta-q}{wu+\theta-q} - \frac{q}{wv+q}\Big),
\end{equation}
and, summing over $s$ (the index $q$ occurs $\theta - q$ times),
\begin{equation}\label{eq:Ttilde-int}
\sum_{s=1}^{\theta}\widetilde{L}_s(u,v) = \int_\theta^{\theta+1}\frac{dw}{w}\,\widetilde{T}(w;u,v),
\qquad
\widetilde{T}(w;u,v) \triangleq \sum_{q=0}^{\theta-1}\Big(\frac{(\theta-q)^2}{wu+\theta-q} - \frac{q(\theta-q)}{wv+q}\Big).
\end{equation}
We use $\sum_{r=1}^{\theta} r^2 = \frac{\theta(\theta+1)(2\theta+1)}{6}$, $\sum_{r=1}^{\theta} r^3 = \frac{\theta^2(\theta+1)^2}{4}$, $\sum_{q=0}^{\theta-1}q(\theta-q) = \frac{(\theta-1)\theta(\theta+1)}{6}$ and $\sum_{q=0}^{\theta-1}q^2(\theta-q) = \frac{(\theta-1)\theta^2(\theta+1)}{12}$, and write $U \triangleq wu$, $V \triangleq wv$.

\paragraph{Left inequality.} For $n = 3$ one has $\lfloor\tilde\kappa\rfloor - 1 = 1$, and a direct evaluation of~\eqref{eq:R-intro} gives $R_2^{(3,\theta)} - R_1^{(3,\theta)} = -\frac{(\theta+1)(\theta+2)}{3(3\theta+1)(3\theta+2)} < 0$. Let $n \ge 4$, $u_L \triangleq \tilde\kappa - 1$, $v_L \triangleq n - \tilde\kappa = \frac{(\theta-1)n}{3\theta}$; then $(2\theta+1)v_L - (\theta-1)u_L = \theta - 1$. Insert $\frac{r}{U+r} \ge \frac rU - \frac{r^2}{U(U+1)}$ ($1 \le r \le \theta$) and $\frac{q}{V+q} \le \frac qV - \frac{q^2}{V(V+\theta-1)}$ ($0 \le q \le \theta-1$) into $\widetilde{T}$:
\[
\frac{12UV}{\theta(\theta+1)}\,\widetilde{T}(w;u_L,v_L) \ge 2(\theta-1)w + \frac{\theta(\theta-1)u_L}{v_L + (\theta-1)/w} - \frac{3\theta(\theta+1)v_L}{u_L + 1/w}.
\]
For $w > 1$ the first fraction is increasing and the second decreasing in $n$, so the right-hand side is at least its value at $n = 4$; using there $w \ge \theta$, $(\theta-1)/w \le (\theta-1)/\theta$ and $1/w \ge 1/(\theta+1)$, it is at least $\frac{\theta(11\theta^3+94\theta^2+40\theta+44)}{7(\theta+2)(5\theta+2)} > 0$. Hence $\widetilde{T}(w;u_L,v_L) > 0$ on $[\theta,\theta+1]$, and since $1 - e^x \le -x$,
$\widetilde{G}(u_L,v_L) \le -\int_\theta^{\theta+1}\widetilde{T}(w;u_L,v_L)\,\frac{dw}{w} < 0$.

\paragraph{Right inequality for $\theta \in \{2, 3\}$.} For $\theta = 2$ a direct computation gives $\widetilde{G}(u,v) = \frac{3u^2 - 15uv - 3u - 7v - 2}{(3u+1)(3u+2)(2v+1)}$, hence
\[
\widetilde{G}\Big(\frac{5n}{6}, \frac n6 - 1\Big) = \frac{2(53n+30)}{(n-3)(5n+2)(5n+4)} > 0 \qquad (n \ge 7),
\]
while for $3 \le n \le 6$ one has $\tilde\kappa + 1 = \frac{5n}{6} + 1 > n - 1$. For $\theta = 3$,
\[
\widetilde{G}\Big(\frac{7n}{9}, \frac{2n}{9} - 1\Big) = \frac{81(1372n^3 - 1443n^2 - 3438n - 1053)}{(n-3)(2n-3)(14n+9)(28n+9)(28n+27)} > 0 \qquad (n \ge 5),
\]
because the numerator equals $81(1372y^3 + 19137y^2 + 85032y + 117182)$ with $y = n - 5$; for $n \in \{3,4\}$, $\tilde\kappa + 1 = \frac{7n}{9} + 1 > n - 1$.

\paragraph{Right inequality for $\theta \ge 4$ and $n \le 8$.} For $3 \le n \le 6$, $\tilde\kappa + 1 > \frac{2n}{3} + 1 \ge n - 1$. For $n = 7$, $\tilde\kappa + 1 = \frac{17}{3} + \frac{7}{3\theta}$, which exceeds $6$ if $\theta \le 6$; for $\theta \ge 7$ it exceeds $5$, and
\[
R_6^{(7,\theta)} - R_5^{(7,\theta)} = \frac{(\theta+1)(16939\theta^5 - 12340\theta^4 - 57835\theta^3 - 41600\theta^2 - 10284\theta - 720)}{7\prod_{i=1}^{6}(7\theta+i)} > 0,
\]
since the numerator becomes a polynomial in $y = \theta - 7$ with positive coefficients. For $n = 8$, $\tilde\kappa + 1 = \frac{19}{3} + \frac{8}{3\theta} > 6$, and
\[
R_7^{(8,\theta)} - R_6^{(8,\theta)} = \frac{(\theta+1)\,\Psi_8(\theta)}{128(2\theta+1)(4\theta+1)(4\theta+3)(8\theta+1)(8\theta+3)(8\theta+5)(8\theta+7)},
\]
\[
\Psi_8(\theta) \triangleq 393791\theta^6 + 61629\theta^5 - 1148575\theta^4 - 1311225\theta^3 - 555976\theta^2 - 95724\theta - 5040,
\]
which is positive since $(\theta+1)\Psi_8(\theta)$ becomes a polynomial in $y = \theta - 4$ with positive coefficients.

\paragraph{Right inequality for $\theta \ge 4$ and $n \ge 9$.} Put $u_R \triangleq \tilde\kappa$, $v_R \triangleq n - 1 - \tilde\kappa = \frac{(\theta-1)n}{3\theta} - 1 > 0$, $\hat p \triangleq u_R/(n-1)$ and $\hat q \triangleq 1 - \hat p$. Since $\hat p = \frac{2\theta+1}{3\theta}\cdot\frac{n}{n-1}$ is decreasing in $\theta$ and $n$, $\hat p \in [\frac23, \frac{27}{32}]$ and $\hat q \in [\frac5{32}, \frac13]$.

\emph{Bounds on each $\widetilde{L}_s$.} The summand of~\eqref{eq:Ltilde-int} equals $\frac{w(\theta v_R - q(n-1))}{(wu_R+\theta-q)(wv_R+q)}$; its numerator vanishes at $q = x_0 \triangleq \theta\hat q$, and the denominator is at least $w^2u_Rv_R$. Dropping the negative (resp.\ positive) terms and comparing the sums of the linear function $q \mapsto (n-1)(x_0 - q)$ over integers with its integrals over $[-\frac12, x_0]$ and $[x_0, s - \frac12]$ (midpoint rule) gives $-L_s^- \le \widetilde{L}_s(u_R,v_R) \le L^+$, where, since $\int_\theta^{\theta+1}w^{-2}\,dw = \frac{1}{\theta(\theta+1)}$ and $u_Rv_R = (n-1)^2\hat p\hat q$,
\[
L^+ \triangleq \frac{(\theta\hat q + \frac12)^2}{2\theta(\theta+1)(n-1)\hat p\hat q},
\qquad
L_s^- \triangleq \frac{\big(s - \frac12 - \theta\hat q\big)_+^2}{2\theta(\theta+1)(n-1)\hat p\hat q}.
\]
Using $\frac{\theta}{\theta+1} < 1$, $\frac1{2\theta} \le \frac18$, $n - 1 \ge 8$, $\hat p \ge \frac23$ and the convexity of $q \mapsto (q+\frac18)^2/q$, $L^+ \le \frac{3}{32}\max\big(\frac{(9/32)^2}{5/32}, \frac{(11/24)^2}{1/3}\big) = \frac{121}{2048} < \frac1{16}$. For $0 \le z \le \frac1{16}$, $e^z - 1 - z \le z^2\big(\frac12 + \frac{z}{6(1-z)}\big) \le \frac{23}{45}z^2$, and $e^z - 1 - z \le \frac{z^2}{2}$ for $z \le 0$; hence
\[
1 - e^{\widetilde{L}_s} \ge -\widetilde{L}_s - \tfrac{23}{45}(L^+)^2 - \tfrac12(L_s^-)^2 .
\]
With $y_s \triangleq s - \frac12 - \theta\hat q$ one has $(y_s)_+^4 \le \int_{\max(0,y_s - 1/2)}^{y_s + 1/2}t^4\,dt$, the intervals are disjoint, and $y_\theta + \frac12 = \theta\hat p$; so $\sum_s (y_s)_+^4 \le \frac{(\theta\hat p)^5}{5}$, and
\begin{equation}\label{eq:mp-quad-ub}
\sum_{s=1}^{\theta}\Big(\tfrac{23}{45}(L^+)^2 + \tfrac12(L_s^-)^2\Big)
\le \frac{\theta^2}{(\theta+1)u_Rv_R}\cdot\frac{\theta}{\theta+1}\Big[\frac{23}{45}\cdot\frac{(\hat q + \frac1{2\theta})^4}{4\hat p\hat q} + \frac{\hat p^4}{40\hat q}\Big].
\end{equation}

\emph{The linear term.} Insert $\frac{q}{V+q} \ge \frac qV - \frac{q^2}{V(V+1)}$ and $\frac{r}{U+r} \le \frac rU - \frac{r^2}{U(U+\theta)}$ into $-\widetilde{T}$ and use $(\theta-1)u_R - (2\theta+1)v_R = 2\theta+1$:
\[
\frac{12UV}{\theta(\theta+1)}\big(-\widetilde{T}(w;u_R,v_R)\big) \ge 2(2\theta+1)w + \frac{3\theta(\theta+1)v_R}{u_R + \theta/w} - \frac{\theta(\theta-1)u_R}{v_R + 1/w}.
\]
The right-hand side is increasing in $n$ for $w > 1$; at $n = 9$, with $w \ge \theta$, $\theta/w \le 1$ and $1/w \ge 1/(\theta+1)$, it is at least $\frac32\theta^2 + \frac{\theta(10\theta^4 - 4\theta^3 - 87\theta^2 - 33\theta + 36)}{2(7\theta+3)(2\theta^2-3)} > \frac32\theta^2$, since $10\theta^4 - 4\theta^3 - 87\theta^2 - 33\theta + 36 = 10y^4 + 156y^3 + 825y^2 + 1639y + 816$ with $y = \theta - 4$. As $\int_\theta^{\theta+1}w^{-3}\,dw = \frac{2\theta+1}{2\theta^2(\theta+1)^2}$,
\begin{equation}\label{eq:mp-lin-lb}
-\sum_{s=1}^{\theta}\widetilde{L}_s(u_R,v_R) \ge \frac{\theta(\theta+1)}{12u_Rv_R}\cdot\frac32\theta^2\cdot\frac{2\theta+1}{2\theta^2(\theta+1)^2} = \frac{\theta^2}{(\theta+1)u_Rv_R}\cdot\frac{2\theta+1}{16\theta}.
\end{equation}

\emph{Conclusion.} The factor $\frac{2\theta+1}{16\theta}$ in~\eqref{eq:mp-lin-lb} exceeds $\frac18$. In~\eqref{eq:mp-quad-ub}, $\frac{\theta}{\theta+1} < 1$, $\frac1{2\theta} \le \frac18$, and by convexity of $q \mapsto (q+\frac18)^4/q$ and the ranges of $\hat p, \hat q$,
\[
\frac{23}{45}\cdot\frac{(\hat q + \frac18)^4}{4\hat p\hat q} + \frac{\hat p^4}{40\hat q}
\le \frac{23}{120}\max\Big(\frac{(9/32)^4}{5/32}, \frac{(11/24)^4}{1/3}\Big) + \frac{(27/32)^4}{40\cdot\frac{5}{32}}
= \frac{56516441}{530841600} < \frac18 .
\]
Therefore $\widetilde{G}(u_R,v_R) \ge -\sum_s\widetilde{L}_s(u_R,v_R) - \sum_s\big(\frac{23}{45}(L^+)^2 + \frac12(L_s^-)^2\big) > 0$, which completes the proof of~\eqref{eq:Rint-two}.
\end{proof}

\subsection{\texorpdfstring{Sampling without replacement with $n\mid N$}{Sampling without replacement with n | N}}\label{sec:a1}

Here $a=1$, $N=dg$ and $n=g$.

\begin{theorem}[Divisibility regime $n \mid N$]\label{thm:a1}
Let $d \ge 2$ and $g \ge 2$ be integers, and set $N = dg$, $n = g$. Then the sequence $q_j(dg, g) = \PP(\Hyp(dg, jd, g) \le j)$, $j \in \{0,1,\dots,g\}$, is strictly unimodal: it decreases strictly up to its minimizer(s) (at most two consecutive indices) and increases strictly thereafter.

Moreover, if $g \ge 4$, then with $\tau=\frac{(2d-1)g}{3d}$ every minimizer satisfies $|j^\star-\tau|<1$, that is $|K^\star-\frac{2N-n}{3}|<d$, and $\tau$ is the unique minimizer if it is an integer.
\end{theorem}

\begin{proof}
The case $d = 2$ ($N = 2n$) is Theorem~\ref{thm:sym}. Assume therefore that $d \ge 3$.

\paragraph{Step 1: Factorization and strict unimodality.}
For $u \ge 0$ and $0 \le r \le d - 1$, define
\[
A_r(u) \triangleq \prod_{t=1}^{r} \frac{ud + t}{(d-1)u + t} \qquad (A_0(u) \triangleq 1).
\]
For any integers $j \ge 0$ and $0 \le r \le d - 1$, direct cancellation of factorials yields
\[
\frac{\binom{jd+r}{j}}{\binom{jd}{j}} = A_r(j),
\qquad
\frac{\binom{(j+1)d}{j+1}}{\binom{jd}{j}} = d\, A_{d-1}(j).
\]
Applying Lemma~\ref{lem:diff} with $a = 1$ and setting $v \triangleq g - 1 - j$ gives
\[
\frac{\binom{dg}{g}\big(q_{j+1}(dg,g) - q_j(dg,g)\big)}{\binom{jd}{j}\binom{vd}{v}}
= d\,A_{d-1}(j) - \sum_{r=0}^{d-1} A_r(j)\,A_{d-1-r}(v).
\]
Dividing both sides by $A_{d-1}(j) > 0$ and changing the summation index to $s \triangleq d - 1 - r \in \{0,1,\dots,d-1\}$ yields
\begin{equation}\label{eq:G-def}
\frac{d\,\binom{dg}{g}\big(q_{j+1}(dg,g) - q_j(dg,g)\big)}{\binom{(j+1)d}{j+1}\binom{vd}{v}}
= G(j, g - 1 - j),
\qquad
G(u,v) \triangleq \sum_{s=1}^{d-1} \big(1 - P_s(u,v)\big),
\end{equation}
where, for real $u, v > 0$ and $1 \le s \le d - 1$,
\[
P_s(u,v) \triangleq \prod_{k=1}^{s} \frac{(d-1)u + d - k}{ud + d - k} \cdot \frac{vd + k}{(d-1)v + k}.
\]
Note that for any fixed $t > 0$, the function $u \mapsto \frac{(d-1)u + t}{ud + t}$ has derivative $\frac{-t}{(ud+t)^2} < 0$, so it is strictly positive and strictly decreasing on $\cointerval{0}{\infty}$; its reciprocal $v \mapsto \frac{vd+t}{(d-1)v+t}$ is strictly positive and strictly increasing on $[0,\infty)$. Hence, for every $s \in \{1,\dots,d-1\}$, the function $u \mapsto P_s(u, g-1-u)$ is strictly decreasing on $[0, g-1]$. Consequently, $u \mapsto G(u, g-1-u)$ is \emph{strictly increasing} on $[0, g-1]$. Since $\binom{(j+1)d}{j+1}\binom{(g-1-j)d}{g-1-j} > 0$, the difference $q_{j+1}(dg,g) - q_j(dg,g)$ has the same sign as $G(j, g-1-j)$, which changes sign at most once (from negative to positive). This proves strict discrete unimodality for all $d \ge 2$ and $g \ge 2$.

\paragraph{Step 2: Integral representation of $\ln P_s(u,v)$.}
For real $u, v > 0$ and $t > 0$,
\[
\ln\frac{(d-1)u + t}{ud + t} = -\int_{d-1}^{d} \frac{u}{wu + t}\,dw
= \int_{d-1}^{d} \frac{dw}{w}\left(\frac{t}{wu + t} - 1\right).
\]
Therefore, setting $L_s(u,v) \triangleq \ln P_s(u,v)$, we have the exact representation
\begin{equation}\label{eq:Ls-int}
L_s(u,v) = \int_{d-1}^{d} \frac{dw}{w} \sum_{k=1}^{s} \left(\frac{d-k}{wu + d - k} - \frac{k}{wv + k}\right),
\end{equation}
and summing over $s = 1,\dots,d-1$ (where index $k$ appears $d - k$ times) yields
\begin{equation}\label{eq:sum-Ls}
\sum_{s=1}^{d-1} L_s(u,v) = \int_{d-1}^{d} \frac{dw}{w}\, T(w; u, v),
\qquad
T(w; u, v) \triangleq \sum_{k=1}^{d-1} \left[\frac{(d-k)^2}{wu + d - k} - \frac{k(d-k)}{wv + k}\right].
\end{equation}
We will repeatedly use the four exact power sums:
\begin{align*}
\sum_{k=1}^{d-1}(d-k)^2 &= \frac{d(d-1)(2d-1)}{6}, &
\sum_{k=1}^{d-1} k(d-k) &= \frac{d(d-1)(d+1)}{6}, \\
\sum_{k=1}^{d-1}(d-k)^3 &= \frac{d^2(d-1)^2}{4}, &
\sum_{k=1}^{d-1} k^2(d-k) &= \frac{d^2(d-1)(d+1)}{12}.
\end{align*}

\paragraph{Step 3: Left bound $m^\star > \tau - 1$ for all $d \ge 3$ and $g \ge 4$.}
Here $\tau = \frac{(2d-1)g}{3d}$ is the value of~\eqref{eq:tau} for $a = 1$. Since $1 - e^z \le -z$ for all $z \in \mathbb{R}$, we have
\[
G(u,v) = \sum_{s=1}^{d-1}\big(1 - e^{L_s(u,v)}\big) \le -\sum_{s=1}^{d-1} L_s(u,v) = -\int_{d-1}^{d} \frac{dw}{w}\,T(w;u,v).
\]
Set $u_L \triangleq \tau - 1 = \frac{(2d-1)g}{3d} - 1$ and $v_L \triangleq g - 1 - u_L = \frac{(d+1)g}{3d}$, noting that $u_L \ge \frac{11}{9} > 0$ and $v_L > 0$ for all $d \ge 3$, $g \ge 4$. Write $U \triangleq wu_L$ and $V \triangleq wv_L$. For every $1 \le k \le d - 1$ and $w \in [d-1, d]$, we have the exact inequalities
\[
\frac{d-k}{U + d - k} = \frac{d-k}{U} - \frac{(d-k)^2}{U(U + d - k)} \ge \frac{d-k}{U} - \frac{(d-k)^2}{U(U+1)}
\]
and
\[
\frac{k}{V + k} = \frac{k}{V} - \frac{k^2}{V(V + k)} \le \frac{k}{V} - \frac{k^2}{V(V+d-1)}.
\]
Substituting these into $T(w; u_L, v_L)$ and evaluating the four power sums gives
\[
T(w; u_L, v_L) \ge \frac{d(d-1)}{6UV}\big((2d-1)V - (d+1)U\big)
+ \frac{d^2(d-1)(d+1)}{12V(V+d-1)} - \frac{d^2(d-1)^2}{4U(U+1)}.
\]
Since $(2d-1)v_L - (d+1)u_L = d + 1$, multiplying by $\frac{12UV}{d(d-1)} > 0$ gives
\[
\frac{12UV}{d(d-1)}\,T(w; u_L, v_L) \ge Q_L(w,g,d)
 \triangleq  2(d+1)w + \frac{d(d+1)u_L}{v_L + (d-1)/w} - \frac{3d(d-1)v_L}{u_L + 1/w}.
\]
For fixed $w \in [d-1, d]$ and $d \ge 3$, write $u_L(g) = \alpha g - 1$ and $v_L(g) = \beta g$ with $\alpha = \frac{2d-1}{3d} > 0$, $\beta = \frac{d+1}{3d} > 0$. Then
\[
\frac{\partial}{\partial g}\frac{u_L}{v_L + c} = \frac{\alpha c + \beta}{(\beta g + c)^2} > 0 \quad (c > 0),
\qquad
\frac{\partial}{\partial g}\left(-\frac{v_L}{u_L + 1/w}\right) = \frac{\beta(1 - 1/w)}{(u_L + 1/w)^2} > 0,
\]
since $w \ge d - 1 \ge 2 > 1$. Hence $Q_L(w,g,d) \ge Q_L(w,4,d)$ for all $g \ge 4$. At $g = 4$, we have $u_4 = \frac{5d-4}{3d}$ and $v_4 = \frac{4(d+1)}{3d}$; bounding $w \ge d-1$ in the first term, $(d-1)/w \le 1$ in the second, and $1/w \ge 1/d$ in the third yields
\begin{align*}
Q_L(w,g,d)
&\ge 2(d-1)(d+1) + \frac{d(d+1)(5d-4)}{7d+4} - \frac{12d(d-1)(d+1)}{5d-1} \\
&= \frac{(d+1)\big(11d^3 - 33d^2 + 18d + 8\big)}{(7d+4)(5d-1)} > 0,
\end{align*}
because $11d^3 - 33d^2 + 18d + 8 = 11d^2(d-3) + 18d + 8 > 0$ for all $d \ge 3$. Thus $T(w; u_L, v_L) > 0$ on $[d-1, d]$, which implies $G(u_L, v_L) < 0$. By strict monotonicity of $G(u, g-1-u)$, every integer $j \le \tau - 1$ satisfies $G(j, g-1-j) < 0$, i.e., $q_{j+1}(dg,g) < q_j(dg,g)$, so every global minimizer obeys $m^\star > \tau - 1$.

\paragraph{Step 4: Right bound $m^\star < \tau + 1$ for all $d \ge 3$ and $g \ge 4$.}
We first dispose of the small values $g \in \{4,5,6\}$ and $(g,d) = (7,3)$, and then give a uniform analytic argument for all remaining pairs.

\smallskip
\emph{Small cases ($g = 4, 5, 6$ and $(g,d) = (7,3)$).}
\begin{itemize}
\item For $g = 4$, $d \ge 3$: $\tau + 1 = \frac{8}{3} - \frac{4}{3d} + 1 > 3$, and $q_4 = 1 > q_3$ implies $m^\star \le 3 < \tau + 1$.
\item For $g = 5$, $d \ge 6$: $\tau + 1 = \frac{13}{3} - \frac{5}{3d} > 4$, and $q_5 = 1 > q_4$ implies $m^\star \le 4 < \tau + 1$. For $(g,d) = (5,3)$ ($\tau + 1 = 34/9 > 3$), direct evaluation gives $\binom{15}{5}(q_4 - q_3) = 90 > 0$, so $m^\star \le 3 < \tau + 1$. For $(g,d) = (5,4)$ ($\tau + 1 = 47/12 > 3$), $\binom{20}{5}(q_4 - q_3) = 384 > 0$, so $m^\star \le 3 < \tau + 1$. For $(g,d) = (5,5)$ ($\tau = 3$), $\binom{25}{5}(q_4 - q_3) = 37626 - 36477 = 1149 > 0$, so $m^\star \le 3 = \tau < \tau + 1$.
\item For $(g,d) = (7,3)$: $\tau + 1 = 44/9 > 4$, and direct evaluation gives $\binom{21}{7}(q_5 - q_4) = 1155 > 0$, so $m^\star \le 4 < \tau + 1$.
\item For $g = 6$, $d \ge 3$: $\tau + 1 = 5 - \frac{2}{d} > 4$, so it suffices to show $G(4,1) > 0$ (i.e., $q_5 > q_4$). For $d = 3, 4, 5$, direct evaluation gives $\binom{6d}{6}(q_5 - q_4) = 671$, $4192$, and $16700$, all strictly positive. For $d \ge 6$, the product $P_s(4,1)$ telescopes exactly:
\[
P_s(4,1) = \prod_{k=1}^{s} \frac{(5d-k-4)(d+k)}{(5d-k)(d+k-1)}
= \frac{d+s}{d} \prod_{i=1}^{4} \frac{5d-s-i}{5d-i}
\le \frac{d+s}{d}\left(\frac{5d-s}{5d}\right)^4 = \varphi\!\left(\frac{s}{d}\right),
\]
where $\varphi(t) \triangleq (1+t)(1-t/5)^4$ (using $\frac{5d-s-i}{5d-i} = 1 - \frac{s}{5d-i} \le 1 - \frac{s}{5d}$ for $i \ge 1$). Since $\varphi'(t) = (1-t/5)^3(\frac{1}{5} - t)$, the function $\varphi$ is strictly increasing on $[0,1/5]$ and strictly decreasing on $[1/5,1]$, with maximum $\varphi(1/5) = \frac{6}{5}(\frac{24}{25})^4$, endpoints $\varphi(0) = 1$ and $\varphi(1) = 2(\frac{4}{5})^4$, and exact integral
\[
I \triangleq \int_0^1 (1+t)\!\left(1-\frac{t}{5}\right)^4 dt = 5\int_{4/5}^{1}(6u^4 - 5u^5)\,du = \left[6u^5 - \frac{25}{6}u^6\right]_{4/5}^{1} = \frac{5997}{6250}.
\]
Setting $k_0 \triangleq \lfloor d/5 \rfloor \ge 1$ and noting that $(k_0+1)/d \le 1/5 + 1/d \le 11/30 < 2/5$ for $d \ge 6$, we have $\varphi(t) \ge \min(\varphi(0), \varphi(2/5)) = 1$ on $[k_0/d, (k_0+1)/d]$ (since $\varphi(2/5) = \frac{7}{5}(\frac{23}{25})^4 > 1$). Bounding the increasing terms $s \le k_0-1$ on $[s/d,(s+1)/d]$, the two peak-adjacent terms $s = k_0, k_0+1$ by $\varphi(1/5)$, and the decreasing terms $s \ge k_0+2$ on $[(s-1)/d, s/d]$ yields
\begin{align*}
\sum_{s=1}^{d-1} P_s(4,1)
&\le d\int_{1/d}^{(d-1)/d}\varphi(t)\,dt - d\int_{k_0/d}^{(k_0+1)/d}\varphi(t)\,dt + 2\varphi\!\left(\frac{1}{5}\right) \\
&\le dI - \varphi(0) - \varphi(1) - 1 + 2\varphi\!\left(\frac{1}{5}\right)
= dI + 2\varphi\!\left(\frac{1}{5}\right) - \varphi(1) - 2.
\end{align*}
Since $1 - I = \frac{253}{6250} = 0.04048$ and $2\varphi(1/5) - \varphi(1) - 1 = \frac{428187}{1953125} < 0.21924$, for all $d \ge 6$ we have $d(1 - I) > 0.24288 > 2\varphi(1/5) - \varphi(1) - 1$, hence $\sum_{s=1}^{d-1} P_s(4,1) < d - 1$, i.e., $G(4,1) > 0$.
\end{itemize}

\smallskip
\emph{General case ($d \ge 4$, $g \ge 7$, and $d = 3$, $g \ge 8$).}
Set $u_R \triangleq \tau = \frac{(2d-1)g}{3d}$ and $v_R \triangleq g - 1 - \tau = \frac{(d+1)g}{3d} - 1 > 0$. Write $U \triangleq wu_R$, $V \triangleq wv_R$, $\hat p \triangleq \frac{u_R}{g-1}$, and $\hat q \triangleq \frac{v_R}{g-1} = 1 - \hat p$.

First, we bound $L_s(u_R, v_R)$ from above and $|L_s(u_R, v_R)|$ using~\eqref{eq:Ls-int}. Rewrite each summand as
\[
\frac{d-k}{U + d - k} - \frac{k}{V + k} = \frac{w\big((d-k)v_R - k u_R\big)}{(U + d - k)(V + k)}.
\]
The numerator vanishes at $x_0 \triangleq \frac{d v_R}{u_R + v_R} = d\hat q$; it is positive for $k < x_0$ and negative for $k > x_0$. For any $1 \le s \le d - 1$, separating positive and negative terms and bounding $(U+d-k)(V+k) \ge w^2 u_R v_R$ yields
\begin{align*}
L_s(u_R,v_R) &\le \frac{1}{u_R v_R}\int_{d-1}^{d}\frac{dw}{w^2}\sum_{k=1}^{s}\max\!\big(0, (d-k)v_R - k u_R\big)\\
&\le \frac{1}{d(d-1)\,u_R v_R}\int_{0}^{x_0} (dv_R - (g-1)x)\,dx
= \frac{d^2 v_R^2}{2d(d-1)(g-1)\,u_R v_R}
\end{align*}
(since for any decreasing linear function $h$ with $h(x_0) = 0$, $h(k) = \int_{k-1/2}^{k+1/2} h(x)\,dx$, so summing over $1 \le k \le \lfloor x_0 \rfloor$ is at most $\int_0^{x_0} h(x)\,dx$), and similarly for the negative part (with $h(x) = (g-1)x - dv_R$ increasing and $k_0 = \lfloor x_0 \rfloor$),
\[
\sum_{k=k_0+1}^{s}\big((g-1)k - dv_R\big)
= \int_{k_0+1/2}^{s+1/2} h(x)\,dx
\le \int_{x_0}^{s+1/2} h(x)\,dx
= \frac{\big((g-1)(s+1/2) - dv_R\big)_+^2}{2(g-1)}.
\]
Setting
\[
L_s^+ \triangleq \frac{d v_R}{2(d-1)u_R(g-1)} = \frac{d}{2(d-1)}\cdot\frac{\hat q}{\hat p(g-1)},
\qquad
L_s^- \triangleq \frac{\big((g-1)(s+1/2) - dv_R\big)_+^2}{2d(d-1)(g-1)u_R v_R},
\]
we have $-L_s^- \le L_s(u_R, v_R) \le L_s^+$ for every $1 \le s \le d - 1$. In both regimes $(d \ge 4, g \ge 7)$ and $(d = 3, g \ge 8)$, we have $\hat p \ge \frac{2d-1}{3d}$, $\hat q \le \frac{d+1}{3d}$, so
\[
L_s^+ \le \frac{d}{2(d-1)}\cdot\frac{d+1}{(2d-1)(g-1)}
\le \max\!\left(\frac{4}{6}\cdot\frac{5}{7\cdot 6},\; \frac{3}{4}\cdot\frac{4}{5\cdot 7}\right)
= \frac{3}{35} < \frac{1}{6}.
\]
For $0 < z \le 1/6$, we have $e^z - 1 - z = z^2\sum_{m=0}^{\infty}\frac{z^m}{(m+2)!} \le z^2\left(\frac{1}{2} + \frac{z}{6(1-z)}\right) \le \frac{8}{15}z^2 < \frac{11}{20}z^2$, while for $z \le 0$, $e^z - 1 - z \le \frac{1}{2}z^2$. Therefore, for every $1 \le s \le d - 1$,
\[
1 - e^{L_s(u_R,v_R)} \ge -L_s(u_R,v_R) - \frac{11}{20}(L_s^+)^2 - \frac{1}{2}(L_s^-)^2.
\]
Summing over $s = 1,\dots,d-1$ and applying the inequality $y^4 \le \int_{\max(0,y-1/2)}^{y+1/2} t^4\,dt$, valid for $y>0$, to the positive values $y = s + \frac{1}{2} - d\hat q$ (the largest one, for $s = d-1$, is $d\hat p - \frac{1}{2}$) yields
\[
\sum_{s=1}^{d-1}\big((g-1)(s+1/2) - dv_R\big)_+^4
\le (g-1)^4 \int_{0}^{d\hat p} t^4\,dt
= \frac{(g-1)^4 d^5 \hat p^5}{5},
\]
and hence
\begin{equation}\label{eq:quad-ub}
\sum_{s=1}^{d-1}\left(\frac{11}{20}(L_s^+)^2 + \frac{1}{2}(L_s^-)^2\right)
\le \frac{d}{(d-1)u_R v_R}\left[\frac{11}{80}\,d\,\frac{\hat q^3}{\hat p} + \frac{1}{40}\,\frac{d^2}{d-1}\,\frac{\hat p^4}{\hat q}\right].
\end{equation}

Next, we lower-bound $-\sum_{s=1}^{d-1} L_s(u_R, v_R) = \int_{d-1}^{d}\frac{dw}{w}\big(-T(w; u_R, v_R)\big)$. Using $\frac{k}{V+k} \ge \frac{k}{V} - \frac{k^2}{V(V+1)}$ and $\frac{d-k}{U+d-k} \le \frac{d-k}{U} - \frac{(d-k)^2}{U(U+d-1)}$ together with $(d+1)u_R - (2d-1)v_R = 2d - 1$, we obtain
\[
\frac{12UV}{d(d-1)}\big(-T(w; u_R, v_R)\big) \ge Q_R(w,g,d)
 \triangleq  2(2d-1)w + \frac{3d(d-1)v_R}{u_R + (d-1)/w} - \frac{d(d+1)u_R}{v_R + 1/w}.
\]
Again, $\frac{v_R}{u_R + c}$ and $-\frac{u_R}{v_R + 1/w}$ are strictly increasing in $g$ (for fixed $w \in [d-1, d]$ and $c > 0$). Bounding $w \ge d-1$, $(d-1)/w \le 1$, and $1/w \ge 1/d$ gives, for all $g \ge g_0$,
\[
Q_R(w,g,d) \ge 2(2d-1)(d-1) + \frac{3d(d-1)v_R(g_0)}{u_R(g_0) + 1} - \frac{d(d+1)u_R(g_0)}{v_R(g_0) + 1/d}.
\]
We claim $Q_R(w,g,d) \ge d^2$ in both regimes:
\begin{itemize}
\item For $d \ge 4$ and $g_0 = 7$, substituting $u_R(7) = \frac{7(2d-1)}{3d}$ and $v_R(7) = \frac{4d+7}{3d}$ and subtracting $d^2$ gives
\[
Q_R(w,g,d) - d^2 \ge \frac{14d^4 + 153d^3 - 752d^2 + 445d - 140}{2(17d-7)(2d+5)}.
\]
Writing $d = y + 4$ ($y \ge 0$), the numerator equals $14y^4 + 377y^3 + 2428y^2 + 5357y + 2984 > 0$.
\item For $d = 3$ and $g_0 = 8$, substituting $u_R(8) = \frac{40}{9}$ and $v_R(8) = \frac{23}{9}$ gives $Q_R(w,g,3) \ge \frac{6362}{637} > 9 = 3^2$.
\end{itemize}
Using $\int_{d-1}^{d}\frac{dw}{w^3} = \frac{2d-1}{2d^2(d-1)^2}$, we conclude that
\begin{equation}\label{eq:lin-lb}
-\sum_{s=1}^{d-1} L_s(u_R, v_R)
\ge \frac{d(d-1)}{12u_R v_R}\cdot d^2 \cdot \frac{2d-1}{2d^2(d-1)^2}
= \frac{d}{(d-1)u_R v_R}\cdot \frac{2d-1}{24}.
\end{equation}

Comparing~\eqref{eq:lin-lb} and~\eqref{eq:quad-ub}, it remains to verify that
\[
\frac{2d-1}{24d} > \frac{11}{80}\,\frac{\hat q^3}{\hat p} + \frac{1}{40}\,\frac{d}{d-1}\,\frac{\hat p^4}{\hat q}.
\]
In both regimes we have $\hat p_{\min} \le \hat p \le \hat p_{\max}$ and $\hat q_{\min} \le \hat q \le \hat q_{\max}$ with $\hat q_{\min} = 1 - \hat p_{\max}$ and $\hat q_{\max} = 1 - \hat p_{\min}$:
\begin{itemize}
\item For $d \ge 4$ and $g \ge 7$: $\hat p_{\min} = \frac{7}{12}$, $\hat p_{\max} = \frac{2}{3}\cdot\frac{7}{6} = \frac{7}{9}$, $\hat q_{\min} = \frac{2}{9}$, $\hat q_{\max} = \frac{5}{12}$, and $\frac{d}{d-1} \le \frac{4}{3}$. Hence
\[
\frac{2d-1}{24d} \ge \frac{7}{96} > 0.07291,
\qquad
\frac{11}{80}\cdot\frac{(5/12)^3}{7/12} + \frac{1}{40}\cdot\frac{4}{3}\cdot\frac{(7/9)^4}{2/9} < 0.07195.
\]
\item For $d = 3$ and $g \ge 8$: $\hat p_{\min} = \frac{5}{9}$, $\hat p_{\max} = \frac{5}{9}\cdot\frac{8}{7} = \frac{40}{63}$, $\hat q_{\min} = \frac{23}{63}$, $\hat q_{\max} = \frac{4}{9}$, and $\frac{d}{d-1} = \frac{3}{2}$. Hence
\[
\frac{2d-1}{24d} = \frac{5}{72} > 0.06944,
\qquad
\frac{11}{80}\cdot\frac{(4/9)^3}{5/9} + \frac{1}{40}\cdot\frac{3}{2}\cdot\frac{(40/63)^4}{23/63} < 0.03843.
\]
\end{itemize}
Therefore $G(u_R, v_R) > 0$ in both regimes. By strict monotonicity of $G(u, g-1-u)$, every integer $j \ge \tau$ satisfies $q_{j+1}(dg,g) > q_j(dg,g)$, so every global minimizer obeys $m^\star < \tau + 1$. In the small cases above we also obtained $m^\star < \tau + 1$. Combining Steps~3 and~4 gives $\tau - 1 < m^\star < \tau + 1$ for all $d \ge 3$ and $g \ge 4$. If $\tau$ is an integer, it is the only integer in this interval.
\end{proof}

\section*{Declarations}

\paragraph{Code and data availability.}
The manuscript source, the three certificates in plain-text compressed JSON Lines format, their generators, and their independent checkers are available at \url{https://github.com/AdrienPortier/chvatal-markov-polya} and permanently archived on Zenodo (\href{https://doi.org/10.5281/zenodo.25458191}{doi:10.5281/zenodo.25458191}).

\paragraph{Funding.}
This work received no external funding.

\paragraph{Use of AI tools.}
Large language models, mainly Claude Opus 5.5 (Anthropic), with an independent check by ChatGPT (OpenAI, GPT-6.2 Sol), assisted in exploring proof strategies, writing and testing the verification programs, and editing the text. The author checked the mathematical arguments and takes full responsibility for the content.

\end{document}

%% file: figures/proof_structure.tex
\begin{tikzpicture}[
  font=\fontsize{8.3}{10.1}\selectfont,
  execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000},
  box/.style={draw=black!50, rounded corners=3pt, align=center, inner sep=3.5pt, minimum height=10mm, text width=40mm},
  analytic/.style={box, fill=green!12!white},
  certified/.style={box, draw=orange!70!black, fill=orange!13},
  literature/.style={box, fill=black!13},
  result/.style={box, draw=black, very thick, fill=green!7!white},
  open/.style={box, draw=red!55!black, dashed, fill=red!4},
  dependency/.style={-{Stealth[length=2mm]}, black!65, thick, rounded corners=3pt},
  heading/.style={font=\bfseries\fontsize{8.5}{10}\selectfont, text=black!65},
  panel/.style={draw=black!40, rounded corners=4pt, inner sep=6pt, fill=black!2}
]
\def\xa{0}
\def\xb{4.8}
\def\xc{9.6}
\def\xd{14.4}
\node[heading] at (\xa,1.0) {Common representation};
\node[heading] at (\xb,1.0) {Reduction};
\node[heading] at (\xc,1.0) {Key steps};
\node[heading] at (\xd,1.0) {Results};

\node[analytic] (cell) at (\xa,-4.35) {\textbf{Cell identity}\\
  $\Delta_k=D_k(1-J_k)$\\
  for $Q$ and $R$ (Lemma~\ref*{lem:cell})};
\node[analytic] (uni) at (\xb,-4.35) {\textbf{Unimodality}\\
  Monotone factors (Sec.~\ref*{sec:unimodal})\\ Two sign tests (Sec.~\ref*{sec:large-n})};

\node[literature] (bin) at (\xc,0) {\textbf{Binomial case}\\
  Janson, Barabesi, Pratelli,\\
  Rigo and Sun};
\node[result] (binres) at (\xd,0) {\textbf{Binomial minimizer}\\
  Nearest integer to $2n/3$\\
  Theorem~\ref*{thm:binomial-known}};

\node[certified] (hyp) at (\xc,-1.45) {\textbf{Bernstein inequalities}\\
  Exact checks for all $n\ge3$\\
  Section~\ref*{sec:explicit} and Appendix~\ref*{app:small-n}};
\node[result] (hypres) at (\xd,-1.45) {\textbf{Without replacement}\\
  At most two admissible $K$\\
  Corollary~\ref*{cor:hyp}};

\node[analytic] (asymptotic) at (\xc,-2.90) {\textbf{Second-order expansion}\\
  Central difference sign\\
  Theorem~\ref*{thm:large-n}};
\node[result] (rounding) at (\xd,-2.90) {\textbf{Exact rounding for $K$}\\
  Fixed $n/N<1/2$, large $g$\\
  Theorem~\ref*{thm:exact-min}};

\node[certified] (weak) at (\xc,-4.35) {\textbf{Interval certificate}\\
  All $n\ge3$, $0<\rho<1$\\
  Lemma~\ref*{lem:weak-certified-all}};
\node[result] (weakres) at (\xd,-4.35) {\textbf{Weak reinforcement}\\
  At most two integer means\\
  Theorem~\ref*{thm:main}(ii)};

\node[analytic] (weakalt) at (\xc,-5.80) {\textbf{Analytical sign tests}\\
  Large $n$ or integer $1/\rho$\\
  Appendix~\ref*{app:analytic}};
\node[result] (weakaltres) at (\xd,-5.80) {\textbf{Weak reinforcement}\\
  Large $n$ or integer $1/\rho$\\
  Theorems~\ref*{thm:R-large} and~\ref*{thm:R-integer-loc}};

\node[analytic] (strong) at (\xc,-7.25) {\textbf{Endpoint sign}\\
  $\rho\ge1$, $n\ge2$ (Sec.~\ref*{sec:unimodal})};
\node[result] (strongres) at (\xd,-7.25) {\textbf{Strong reinforcement}\\
  Unique $m^\star=n-1$\\
  Theorem~\ref*{thm:main}(iii)};

\node[analytic] (interpolating) at (\xc,-8.70) {\textbf{Crossing expansion}\\
  Third-order sign at a tie\\
  Section~\ref*{sec:other}};
\node[result] (interpolatingres) at (\xd,-8.70) {\textbf{Exact rounding for $Q$}\\
  Rational $\theta>0$, $\theta\ne1$\\
  Large $n$ (Theorem~\ref*{thm:exact-Q})};

\node[open] at (\xb,-8.70) {\textbf{Open in general}\\
  Which admissible $K$ wins?\\
  Section~\ref*{sec:open}};

\begin{scope}[on background layer]
  \node[panel, fit=(binres)(hypres)(rounding)(weakres)(weakaltres)(strongres)(interpolatingres)] {};
  \draw[dependency] (cell) -- (uni);
  \coordinate (fork) at ($(uni.east)!0.5!(weak.west)$);
  \foreach \target in {hyp,asymptotic,weakalt,strong,interpolating} {
    \draw[dependency] (uni.east) -- (fork) |- (\target.west);
  }
  \draw[dependency] (uni) -- (weak);
  \draw[dependency] (bin) -- (binres);
  \draw[dependency] (hyp) -- (hypres);
  \draw[dependency] (asymptotic) -- (rounding);
  \draw[dependency] (weak) -- (weakres);
  \draw[dependency] (weakalt) -- (weakaltres);
  \draw[dependency] (strong) -- (strongres);
  \draw[dependency] (interpolating) -- (interpolatingres);
\end{scope}

\begin{scope}[shift={(-1.9,-8.94)}, every node/.style={font=\fontsize{8}{9.5}\selectfont, anchor=west}]
  \draw[draw=black, very thick, fill=green!7!white, rounded corners=1pt] (0,2.0) rectangle ++(0.28,0.24);
  \node at (0.4,2.12) {Result of the paper};
  \draw[draw=black!50, fill=green!12!white, rounded corners=1pt] (0,1.58) rectangle ++(0.28,0.24);
  \node at (0.4,1.70) {Analytical step};
  \draw[draw=orange!70!black, fill=orange!13, rounded corners=1pt] (0,1.16) rectangle ++(0.28,0.24);
  \node at (0.4,1.28) {Exact computer check};
  \draw[draw=black!50, fill=black!13, rounded corners=1pt] (0,0.74) rectangle ++(0.28,0.24);
  \node at (0.4,0.86) {Literature};
  \draw[dependency] (0,0.43) -- ++(0.56,0);
  \node at (0.65,0.43) {Used in the proof};
\end{scope}
\end{tikzpicture}